\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\colorlet{FirstInk}{magenta!78!black}
\colorlet{SecondInk}{blue!76!black}
\colorlet{ThirdInk}{brown!90!black}

\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\newtheorem{defn}[thm]{Definition}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{Affine homogeneous spaces: differential geometry}
\author{Banica 2.1 and Chat 6.3}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We discuss the differential geometry of homogeneous spaces of compact quantum groups, with a survey of the subject and a number of new results on affine homogeneous spaces. We transport tangent vectors, construct invariant Laplacians and describe a connection on the space of base points. Under a spanning assumption, the order of the Laplacian detects whether an orbit is the full quotient by its stabilizer. On the free Grassmannians we construct a Laplacian whose second positive eigenvalue determines the rank up to complementation. We classify the invariant operators of finite order at a point on free rectangular orbits, compute the isometries of free frames and study curvature under twisting.
\end{abstract}
\begingroup \color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}
How do we differentiate a function on a homogeneous space? Take for instance a function $f$ on the ordinary $2$-sphere, and suppose that we know how to differentiate it at the North Pole. If we want its derivative somewhere else, we can always bring the point back to the North Pole, by a rotation. Of course we have to rotate the function too.

There is a small problem with this procedure. Say we have learned how to differentiate at the North Pole in the direction of the Greenwich meridian. Which way is Greenwich after we have moved the pole? The answer depends on the rotation that we have used. And indeed, if we could do this continuously, using just the point of arrival, we would have a unit tangent field on the $2$-sphere.

Let us keep the rotation. Write $o$ for the pole, $v$ for our unit vector there, and form
\[
 D_v f(g)=df_{go}(gv).
\]
We have here a function on the rotation group. For a fixed $x=go$, average it over all the possible choices of $g$. We get zero. Average its square, for $f$ real, and we get
\[
 \int_{go=x}|D_v f(g)|^2\,dg=\frac12|\nabla f(x)|^2 .
\]
Thus we have recovered the metric of the sphere, using a single direction at a single point. The factor $1/2$ comes from the average of the square of a cosine.

We would like to do such things for the homogeneous spaces of compact quantum groups. This is the second of a series of papers on affine homogeneous spaces, following \cite{p078}. As in that paper we will survey the subject, and present a number of new results. Here we have a good reason for starting in greater generality. For the construction above we needed the action, the point, the direction and the integral. The coordinates of the sphere played no role. In fact to discuss forms, vector bundles and Laplacians we can even dispense with the point.

\medskip
\noindent\textbf{Homogeneous spaces.} Unless otherwise stated, our quantum groups are compact and their Haar integrals are traces. An action of $G$ on a space with algebra of functions $B$ makes it possible to write $f(gx)$ as a finite sum of products of functions of $g$ and functions of $x$. We write this operation as
\[
 \delta:B\to A\otimes B,\qquad A=Pol(G).
\]
Homogeneity means that the only invariant functions are the constants. The integral on the space is then prescribed by the action. The simplest example to keep in mind besides $G/H$ is a full matrix algebra with the action coming from an irreducible representation. As soon as the matrices have size greater than $1$, we have no points in the ordinary sense.

What should we take for the differentials $df$? One possibility is to write down the product rule and see what relations we can impose on the resulting symbols, respecting the action of $G$. Another is to start with a candidate $L$ for the positive Laplacian, and ask that the product of the differentials be given by
\[
 \Gamma(f,g)=\frac12\left((Lf)^*g+f^*Lg-L(f^*g)\right).
\]
This is a way of specifying both the differentials and their lengths. We explain how to pass from the formula to a calculus, and how to test curvature inequalities on finite families of polynomials.

There is a rich literature on these questions. For the classical theory of invariant differential operators our starting point is Helgason \cite{hel}. For quantum groups we draw on the work of Woronowicz \cite{wordiff}, Podle\'s \cite{podc} and Hermisson \cite{her1,her2}. The examples coming from deformations of compact Lie groups are particularly instructive. On a quantum flag manifold even the choice between the holomorphic and antiholomorphic differentials has a representation theoretic meaning, as in the work of Heckenberger and Kolb \cite{hk1,hk2}. We discuss some of these developments in Section 3, and return to them in Section 8 with the example of the Hopf fibration. Following Landi, Reina and Zampini \cite{lrz}, we can see the same pair of operators at work in the curvature of the line bundles and in the spectrum of the sphere.

\medskip
\noindent\textbf{Putting back the point.} Suppose that we have a point $p:B\to\mathbb C$, that is, a unital $*$-character. We can now regard $B$ as an algebra of functions on $G$, by the map $j_p$ below. We can also differentiate at $p$. Take a real tangent vector $V$, meaning a $*$-preserving linear functional satisfying the product rule at $p$. The 2 operations
\[
 j_p=(id\otimes p)\delta,\qquad D_V=(id\otimes V)\delta
\]
are the quantum versions of evaluating at $gp$ and differentiating there in the direction $gV$. Identifying $B$ with $j_p(B)$, let $E_B$ be orthogonal projection onto $B$ for Haar integration.

\begin{introthm}
On any pointed homogeneous space of a compact quantum group, $E_BD_V$ is an invariant derivation. The operator $L_V=D_V^*D_V$ is an invariant Laplacian with gradient form
\[
 \Gamma_V(f,g)=E_B((D_Vf)^*D_Vg).
\]
The energy splits as the sum of the energies of the projected field and its orthogonal complement.
\end{introthm}

Thus the $2$ averages in our example both have a meaning. The first can be nonzero. On the unit sphere in $\mathbb C^N$ with the unitary action, the direction $io$ can be transported without any ambiguity. It gives the velocity of the motion $x\to e^{it}x$.

Here is another interpretation of the first average. Keep the abstract algebra and its action fixed, and vary $p$. When do we get the same subalgebra of $A$? The group $K$ of ordinary equivariant automorphisms of $B$ acts freely on the points by composition. Its orbits give exactly the answer to our question. To describe the geometry of this action, take an irreducible representation $v$ of $G$ and an orthonormal list of all its copies in $B$. Evaluate the corresponding columns at $p$, obtaining a frame $W_v(p)$.

\begin{introthm}
For $B$ finitely generated, $K$ is a compact Lie group. The projections $P_v=W_vW_v^*$ for a finite generating list of types embed the space of orbits of points into a product of Grassmannians. On any invariant smooth submanifold of points the first average $V\to j_p^{-1}E_{j_p(B)}D_V$ gives a principal connection. Its matrices and curvature matrices are
\[
 W_v^*dW_v,\qquad dW_v^*(1-P_v)\wedge dW_v
\]
in all the multiplicity spaces at once.
\end{introthm}

For the complex unit sphere we recover the usual connection of the Hopf fibration. For the first $r$ columns of a free orthogonal matrix we obtain the ordinary connection of the bundle of real orthonormal frames over the Grassmannian.

\medskip
\noindent\textbf{Affine homogeneous spaces.} Let now $G\subset U_N^+$ with fundamental matrix $u$, and take a unit vector $\xi\in\mathbb C^N$. We use the orbit algebra $B$ generated by the entries of $x=u\xi$ and their adjoints. As explained in \cite{bss,p078}, with $H_\xi$ the stabilizer of $\xi$ we have an inclusion
\[
 B\subset Pol(G/H_\xi)
\]
which can be strict. Is there a differential way of detecting equality? At the point $\xi$ put $I=\ker(\varepsilon|_B)$, where $\varepsilon$ is the counit of $A$. An invariant operator $T$ has order at most $d$ at this point when $\varepsilon T$ vanishes on $I^{d+1}$. On an ordinary manifold the second derivatives of a product of $3$ functions vanishing at a point vanish there too. Here this simple observation takes the following form.

\begin{introthm}
Suppose that $\xi$ and the vectors $V_a(x)$ for a finite family of real tangent vectors at $\xi$ span $\mathbb C^N$ over $\mathbb C$. Then
\[
 B=Pol(G/H_\xi)\quad\Longleftrightarrow\quad
 \sum_a L_{V_a}\text{ has order at most }2\text{ at }\xi .
\]
It suffices to check that the differential of every product of $2$ centered coordinates, allowing adjoints, has squared length zero at $\xi$ for this sum.
\end{introthm}

More explicitly, the test is $\sum_a\varepsilon\Gamma_{V_a}(yz,yz)=0$ for all such pairs $y,z$. It comes from combining positivity with the cubic criterion of \cite{p078}. There are other indications of the difference between ordinary tangents and covariant differentials. On the free real sphere with $N\geq3$, a covariant calculus admitting even one nonzero ordinary tangent vector at the pole must have an infinite dimensional fiber there.

\medskip
\noindent\textbf{Lines and planes.} Let us come back to the problem of measuring lengths. For the free real sphere we have at our disposal the central Laplacian of the group and the intrinsic Laplacian of the sphere, studied in \cite{cfk,p016,dfw}. The difference becomes particularly interesting for the free Grassmannians of \cite{p017}. These are the orbits of the projections of rank $r$ in dimension $N$, with coordinates
\[
 p_{ij}=\sum_{a=1}^r u_{ia}u_{ja},\qquad u\in O_N^+ .
\]
For fixed $N$ we get the same list of irreducibles, each appearing once, for all $1\leq r<N$. Thus every Laplacian coming from the center of the dual of $O_N^+$ gives the same spectrum, including multiplicities. How can we detect the rank?

Rotate the first and last axes through an angle $\theta$, on the right of $u$, and project back onto the orbit algebra. Call the resulting operator $T_\theta$. The following answers a question raised in \cite{p017}.

\begin{introthm}
For $N\geq3$ the invariant Laplacian
\[
 L_r=-\frac{r(N-r)}{2N}
 \left.\frac{d^2}{d\theta^2}\right|_{\theta=0}T_\theta
\]
has first positive eigenvalue $1$. Its second positive eigenvalue determines $r$ up to $r\leftrightarrow N-r$. More generally each successive gap after the first decreases strictly as $r$ increases from $1$ to $\lfloor N/2\rfloor$.
\end{introthm}

For instance in dimension $4$ we get $25/11$ for lines and $15/7$ for planes. We give a formula for the entire spectrum. We also show that among the invariant Markov Laplacians normalized on the first nonconstant summand, this one uniquely maximizes the eigenvalue on any prescribed higher summand.

\medskip
\noindent\textbf{Rectangular matrices.} Consider next the orbit of the $M\times N$ matrix $J$ with ones in the first $r$ diagonal positions and zeroes elsewhere. The coordinates are the entries of $T=aJb^*$, with $a,b$ the fundamental matrices of the $2$ groups acting. Here we can answer the question about order for all invariant operators at the same time.

\begin{introthm}
On the free rectangular orbit of any rank $1\leq r\leq\min(M,N)$ the invariant linear operators of order at most $d$ at $J$ are
\[
 \begin{array}{ll}
 O_M^+\times O_N^+ & \mathbb C\,id,\\[2pt]
 U_M^+\times U_N^+ & span(1,\partial,\ldots,\partial^d),
 \end{array}
\]
where $\partial$ counts the entries of $T$ minus their adjoints in a word.
\end{introthm}

The proof uses a polynomial in a single integer, the number of copies of a letter inserted at a given place in a word. We compute also the decomposition into irreducibles, keeping track of the degree of first appearance of each copy. In the real case with $M=N=5$, ranks $2,3,4$ give the same joint spectral data for the $2$ central Laplacians and the degree operator. The manifolds of ordinary points have dimensions $13,15,14$, respectively. Once again a plane rotation separates the ranks.

\medskip
\noindent\textbf{Isometries.} The degree operator just mentioned is the operator which counts the length of a polynomial after removing all polynomials of lower degree by orthogonal projection. It provides a link with the isometry questions in \cite{p058,p074,p051}. We say that an action is isometric if it preserves the eigenspaces of this operator. In the complex case we can mark the span of the coordinates, asking that this space be preserved too.

\begin{introthm}
For $1\leq r<N$ the isometry group of the first $r$ columns of $O_N^+$ is the image of $O_N^+\times O_r^+$ under the tensor product of the fundamental representations. The marked isometry group of the first $r$ columns of $U_N^+$ is the free complexification of this image. For $r\geq2$ it strictly contains the corresponding image of $U_N^+\times U_r^+$.
\end{introthm}

We finish with finite spaces, in the spirit of \cite{p036}. On twisting a graph by signs, a lower curvature bound is preserved when we test at all matrix sizes. We compute how much the answer can change at smaller sizes. Even the tetrahedron gives $3$ different answers, according to whether we test on self-adjoint elements, arbitrary elements or matrices.

\medskip
\noindent\textbf{Plan.} This is the second of 3 papers on affine homogeneous spaces. We studied their algebraic geometry in \cite{p078}. We leave the analytic aspects, in particular the associated von Neumann algebras, for the third paper.

\medskip

The paper is organized as follows. In Sections 1-4 we discuss homogeneous spaces, forms and Laplacians. In Sections 5-7 we choose a point and differentiate there. Sections 8-12 are devoted to examples, from the quantum Hopf fibration to the twisted tetrahedron.
\begin{center}
\begin{tikzpicture}[font=\small]
\draw[FirstInk!55,line width=1.1pt] (74:2.42) arc(74:-44:2.42);
\draw[SecondInk!55,line width=1.1pt] (-46:2.42) arc(-46:-134:2.42);
\draw[ThirdInk!55,line width=1.1pt] (224:2.42) arc(224:76:2.42);
\foreach \i/\col/\name/\where in {
1/FirstInk/Tangent vectors/west,2/FirstInk/Homogeneous spaces/west,3/FirstInk/Differential forms/west,4/FirstInk/Laplacians/west,
5/SecondInk/Point derivations/west,6/SecondInk/Moving the point/north,7/SecondInk/Affine jets/east,
8/ThirdInk/Hopf fibration/east,9/ThirdInk/Grassmannians/east,10/ThirdInk/Rectangular matrices/east,11/ThirdInk/Isometries/east,12/ThirdInk/Twisting/south}{
 \pgfmathsetmacro{\ang}{90-30*\i}
 \node[fill=white,draw=\col,text=\col,thick,circle,minimum size=5.9mm,inner sep=0pt] (s\i) at (\ang:2.42) {\bfseries \i};
 \node[anchor=\where,inner sep=2pt] at (\ang:3.01) {\name};}
\node at (0,.53) {$V\in T_p$};
\node at (0,.05) {$\downarrow$};
\node at (0,-.52) {$D_V^*D_V$};
\end{tikzpicture}
\end{center}

\medskip

\noindent\textbf{Acknowledgments.} We would like to thank Claude for a useful referee report, for doublechecking our computations, and for letting us use (again) his trademark organizational clock.

\section{Moving a tangent vector}\label{classical}

What do we mean when we say that the sphere looks the same at every point? Mark the North Pole and draw a unit tangent vector there. We can move the pole to any other point by a rotation. We can even prescribe the image of our vector. If instead of a direction we mark a whole frame, we have to pay attention to its orientation. Thus there are several questions here, depending on how much of the geometry we carry along with our point.

Let us begin with a compact Lie group $G$ acting transitively on a smooth manifold $X$. Choose a point $o$ and denote by $H$ its stabilizer. We have
\[
 X=G/H,\qquad gH\to go .
\]
Indeed the fibers of $g\to go$ are the cosets $gH$. Here and below $gH$ is a left translate of $H$, and functions on $G/H$ are invariant under right multiplication by $H$. We will always keep track of the side on which a matrix acts.

\medskip
\noindent\textbf{The tangent picture.}
Take an invariant Euclidean scalar product on the real Lie algebra $\mathfrak g$, obtained by averaging over the adjoint action. With $\mathfrak h$ the Lie algebra of $H$, write
\[
 \mathfrak g=\mathfrak h\oplus E,\qquad
 E=\mathfrak h^\perp .
\]
The space $E$ has 2 useful properties. First, the differential of $g\to go$ at $1$ identifies it with $T_oX$, because the kernel is $\mathfrak h$. Second, the linear action of $H$ on this tangent space is precisely $Ad|_{E}$. Indeed
\[
 h\exp(tV)o=\exp(t\,Ad_h V)o
\]
for $h\in H$. We must use the whole of $H$ here, including its disconnected components.

\begin{prop}\label{transport}
An invariant vector field on $X$ is specified by a vector in $E$ fixed by $H$. An invariant Riemannian metric is specified by an $H$-invariant Euclidean scalar product on $E$. More generally evaluation at $o$ identifies invariant tensor fields of a given type with the $H$-fixed tensors of that type at $o$.
\end{prop}

\begin{proof}
A value $v$ at $o$ must give the value $g_*v$ at $go$. Changing $g$ to $gh$ gives the same answer precisely when $h_*v=v$. Local smooth sections of $G\to G/H$ give smoothness. Such sections near $o$ are obtained by inverting $V\to\exp(V)o$ near $0$ in $E$.
\end{proof}

On the round sphere with $G=O_N$ the tangent representation is the usual one of $O_{N-1}$. There is no nonzero invariant vector field. Nevertheless there is a very efficient way of differentiating in any direction we please. For $V\in E$ and $f$ a smooth function on $X$, put
\[
 D_V f(g)=\left.\frac{d}{dt}\right|_{t=0} f(g\exp(tV)o).
\]
We have produced a function of $g$, and this extra variable is useful. For instance, for $o=e_1$ and the velocity $e_2$, a coordinate function $x_i$ gives
\[
 x_i(go)=g_{i1},\qquad D_Vx_i(g)=g_{i2}.
\]
We know the first column of $g$ at the point $go$. There are many choices of a second column. This elementary difficulty will be with us throughout the paper.

\begin{center}
\begin{tikzpicture}[scale=.85,>=Latex,thick]
\foreach \x in {0,6}{
\draw[gray] (\x,0) circle (1.3);
\draw[gray] (\x,0) ellipse (1.3 and .34);
\draw[gray,dashed] (\x,0)--(\x,1.3);
\fill[FirstInk] (\x,1.3) circle (2.1pt);
}
\draw[FirstInk,->] (0,1.3)--(1.45,1.3) node[right] {$V$};
\draw[SecondInk,->] (6,1.3)--(7.45,1.3) node[right] {$g_*V$};
\draw[ThirdInk,->] (6,1.3)--(5.1,1.88) node[left] {$(gh)_*V$};
\node[left] at (0,1.34) {$o$};
\node[below right] at (6,1.28) {$go$};
\draw[->] (1.8,0) to[bend left=12] node[above] {$g,\ gh$} (4.2,0);
\end{tikzpicture}
\end{center}

In general $D_V f(gh)=D_{Ad_h V}f(g)$. We can average over $h$ to come back to $X$. The result is the derivative in the direction
\[
 V_0=\int_H Ad_h V\,dh,
\]
the orthogonal projection of $V$ onto the fixed space. On the sphere we get zero. On the other hand, if we first take the square of the absolute value and then average, we get a useful answer.

\begin{thm}\label{classenergy}
Let $V_1,\ldots,V_d$ be orthonormal for an invariant metric at $o$, with $d=\dim X$. Then
\[
 \sum_a |D_{V_a}f(g)|^2=|df|^2(go).
\]
If $H$ acts transitively on the unit tangent sphere, we have in addition
\[
 d\int_H |D_V f(gh)|^2\,dh=|df|^2(go)
\]
for any one unit vector $V$ at $o$.
\end{thm}

\begin{proof}
The first identity is the definition of the norm in an orthonormal frame. For the second, the average of the rank one projections onto the vectors $Ad_h V$ is scalar, by invariance of its quadratic form on the unit sphere. Its trace is $1$, so it is $1/d$ times the identity. Apply the differential and its adjoint.
\end{proof}

The same proof works with irreducibility over the reals in place of transitivity. Indeed the eigenspaces of the averaged symmetric operator are invariant. If there are several irreducible directions, they can be given different weights. For instance $U_N$ is transitive on the real sphere in $\mathbb C^N$, but the stabilizer of $e_1$ preserves the decomposition
\[
 T_{e_1}S^{2N-1}=\mathbb R\,ie_1\oplus\mathbb C^{N-1}.
\]
We can follow the circle through $e_1$, or move orthogonally to the complex line. The isotropy group fixes the first velocity and averages the second to zero.

\medskip
\noindent\textbf{Products of derivatives.}
Write $\widetilde V F(g)=\frac{d}{dt}|_0 F(g\exp(tV))$ on the whole group. If $F(g)=f(go)$ this gives $D_Vf$. After one differentiation we can keep working on $G$. On averaging at the end, we get invariant differential operators on $X$. Here is the elementary form of the construction of Helgason \cite{hel}.

\begin{thm}\label{helclass}
Let $S^j(E_{\mathbb C})$ be the space of symmetric tensors, using complex coefficients. The invariant differential operators on $G/H$ of order at most $k$ correspond linearly to
\[
 \bigoplus_{j=0}^k S^j(E_{\mathbb C})^H .
\]
The correspondence takes a pure power $V^{\otimes j}$ to differentiation $j$ times along $g\exp(tV)o$, extended by linearity and restricted to the invariant tensors.
\end{thm}

\begin{proof}
Use the chart $V\to\exp(V)o$ at the origin. A differential operator of order at most $k$ evaluated at $o$ is a linear functional on Taylor polynomials of degree at most $k$. The pairing in degree $j$ takes $V^{\otimes j}$ to the $j$-th directional derivative. Pure powers span by polarization. Since the chart intertwines $H$, invariance at $o$ gives precisely the fixed tensors. Transporting the functional by $g$ proves the assertion, including smoothness as in Proposition~\ref{transport}.
\end{proof}

For instance $V\otimes W+W\otimes V$ gives $\widetilde V\widetilde W+\widetilde W\widetilde V$ on the lifted function. In higher degrees one symmetrizes in the same way. In general composition adds lower order terms. Thus the vector space description alone need not describe the multiplication of operators.

Let us give the second order calculation. With $F(g)=f(go)$ and $K(g)=k(go)$ we have
\[
 \int_G (\widetilde V F)\bar K
 =-\int_G F\,\overline{\widetilde V K},
\]
by changing $g$ to $g\exp(tV)$ and differentiating. Consequently the invariant operator defined by
\[
 (L_0f)(go)=-\sum_a\widetilde V_a^2 F(g)
\]
satisfies
\[
 \int_X (L_0f)\bar k=\int_X\langle df,dk\rangle .
\]
Here $V_a$ are as in Theorem~\ref{classenergy}. The sum descends to $X$ by the orthogonality of the action of $H$ for the chosen metric. Our scalar products are linear on the left. The last identity identifies $L_0$ with the positive Laplace-Beltrami operator, with the volume normalized to have mass $1$. For the metric induced from $\mathfrak g$ we can add the squares in the $\mathfrak h$ directions for free, since these directions annihilate $F$. This gives the usual description by the Casimir operator.

\medskip
\noindent\textbf{The radial variable.}
On the unit sphere in $\mathbb R^N$, $N\geq2$, we put $L=L_0/(N-1)$ as in \cite{p016}, so that $Lx_i=x_i$. Put $s=x_1$. Under a small rotation of the first column towards column $a>1$ of $g$, this coordinate becomes $s\cos t+g_{1a}\sin t$. The chain rule and $\sum_{a>1}g_{1a}^2=1-s^2$ give
\[
 Lf(s)=s f'(s)-\frac{1-s^2}{N-1}f''(s).
\]
At the North Pole only the first derivative survives. In particular if $f(1)=1$ and $Lf=\lambda f$, then $\lambda=f'(1)$. We will use the same endpoint calculation on spaces with no preferred radial coordinate to begin with.

We can also recognize all invariant differential operators on this sphere. In Theorem~\ref{helclass} the invariant polynomials on $E$ are polynomials in the squared norm, by transitivity and reflection. In degree $2k$ the leading term of $L^k$ spans the top symbol. Subtract a multiple of $L^k$ and continue. We obtain precisely the polynomials in $L$.

There are 3 ingredients worth separating in these computations. One is the action of the group on functions. Another is the multiplication of functions, used in the product rule. Finally we used a point, at which we could evaluate an operator, a function or its differential. The first 2 ingredients make sense on every quantum homogeneous space. The third is a real restriction.

\section{Spaces without a base point}\label{general}

Suppose we know the algebra of functions on a compact space and the effect of the group on these functions. Can we tell whether the action is transitive? Transitivity now has a very simple consequence. A function which does not change under any rotation is constant. Conversely for a compact group acting on a compact Hausdorff space this condition implies transitivity. Indeed, given 2 different orbits, separate the 2 compact sets by a continuous function, and average this function over the group.

This brings us to the general framework of Woronowicz \cite{wor,wor2} and Podle\'s \cite{podactions}. Our usual convention is that $G$ is of Kac type, meaning that its Haar state is a trace. In this section we allow the general case too, so as to see where traciality enters the proofs.

\begin{defn}\label{space}
Let $G$ be a compact quantum group, with Hopf $*$-algebra $A=Pol(G)$, coproduct $\Delta$, counit $\varepsilon$ and Haar state $h$. A quantum homogeneous space $X$ will mean a unital $C^*$-algebra with a continuous ergodic left action of $G$. On its polynomial algebra $B=Pol(X)$ we have a unital $*$-homomorphism $\delta:B\to A\otimes B$ with
\[
 (\Delta\otimes id)\delta=(id\otimes\delta)\delta,\qquad
 (\varepsilon\otimes id)\delta=id .
\]
Ergodicity means that $\delta f=1\otimes f$ implies $f\in\mathbb C1$.
\end{defn}

Continuity here includes the density of the span of $(a\otimes1)\delta f$ in the spatial tensor product of the continuous function algebras. We use only the polynomial part, the span of the finite dimensional subspaces carrying corepresentations of $G$. Tensor products of polynomial algebras are algebraic. Recall that $A$ is spanned by the coefficients of finite dimensional unitary representations. With $v=(v_{ij})$ such a representation we have
\[
 \Delta(v_{ij})=\sum_k v_{ik}\otimes v_{kj},\qquad
 \varepsilon(v_{ij})=\delta_{ij},\qquad S(v_{ij})=v_{ji}^*
\]
where $S$ denotes the antipode. One can think throughout of matrices of functions, with the first formula standing for $v(gk)=v(g)v(k)$. Our usual assumption on $h$ amounts to $S^2=id$. Then $\bar v=(v_{ij}^*)$ is unitary as well. In general it is only similar to a unitary representation.

\medskip
\noindent\textbf{The integral.}
Suppose we want to integrate $f$. One way to do it classically is to pick any point, move it by a random element of the group, and take the mean of the values of $f$. We can do the averaging before choosing the point.

\begin{prop}\label{integral}
There is a unique invariant state $\omega$ on $B$, and it is faithful on polynomials. We have
\[
 (h\otimes id)\delta f=\omega(f)1,\qquad
 (id\otimes\omega)\delta f=\omega(f)1
\]
for every $f\in B$.
\end{prop}

\begin{proof}
The first expression is fixed by the action, by coassociativity and right invariance of $h$. This defines a state. Applying the same argument with left invariance gives the second formula. Any invariant state has to give the first answer, on applying it to the second leg. Finally write $\delta f=\sum_i a_i\otimes b_i$ with $h(a_i^*a_j)=\delta_{ij}$, using faithfulness of Haar integration on $A$. Then $\omega(f^*f)1=\sum_i b_i^*b_i$, proving faithfulness.
\end{proof}

We use the scalar product $\langle f,g\rangle=\omega(g^*f)$. On a group it is natural to use the letter $h$ for both integrals when one is the restriction of the other.

Here are examples which illustrate some differences between our conventions and the classical ones.
\begin{enumerate}
\item Take $B=A$ and $\delta=\Delta$. On applying the counit on the second leg we see that the fixed functions are constant. The same proof works for every unital $*$-subalgebra $B\subset A$ satisfying $\Delta B\subset A\otimes B$, with its continuous version obtained by taking the closure in the group. In particular it works for the functions on a quotient $G/H$.
\item Use the coaction $\delta(T)(g)=v(g)^*Tv(g)$ on $M_n(\mathbb C)$, with $v$ an irreducible unitary representation of a compact group. The fixed matrices are scalar by Schur's lemma. The integral is the normalized trace. For $n>1$ there is no unital homomorphism to $\mathbb C$, since the kernel would be a proper ideal of a simple algebra. We will be able to do differential geometry on this space too.
\item For a discrete group $\Lambda$ take $A=\mathbb C[\Lambda]$ and $\Delta(g)=g\otimes g$. An ergodic action is a grading $B=\bigoplus_g B_g$, with $B_gB_k\subset B_{gk}$, $B_g^*=B_{g^{-1}}$ and $B_1=\mathbb C$. A nonzero homogeneous element is a multiple of a unitary, since its 2 squared moduli are scalar and have the same norm. Hence each nonzero component has dimension $1$ and the support is a subgroup. Choosing unitaries $U_g$ on it leaves just the phases in $U_g U_k=\sigma(g,k)U_{gk}$. Associativity is exactly the cocycle identity for $\sigma$.
\end{enumerate}
In the third example a point would allow us to normalize the $U_g$ to take value $1$ at that point. All the phases would disappear. This gives another way of making examples without points.

\medskip
\noindent\textbf{Copies of a representation.}
Given an irreducible unitary representation $v$ of size $n$, consider columns $f$ of height $n$ satisfying
\[
 \delta f_i=\sum_j v_{ij}\otimes f_j.
\]
The entries of a nonzero column are linearly independent by irreducibility. The number of independent columns is the multiplicity of $v$. By the Peter-Weyl theorem the different types of columns span $B$ in direct sum, with one constant column for the trivial representation. How many copies can there be? For ordinary compact groups the bound is due to H\o egh-Krohn, Landstad and St\o rmer \cite{hls}. For the quantum case see Boca \cite{boca} and Theorem 2.9 of Bichon, De Rijdt and Vaes \cite{bdv}. We include a short proof, since we will use finite matrices all the time.

Recall that $\bar v$ is similar to a unitary representation. Thus we can choose $Q>0$ with $\bar v^*Q\bar v=Q$. By irreducibility $Q$ is unique up to a scalar. Normalize it by $Tr(Q)=Tr(Q^{-1})$. The common value is called the quantum dimension of $v$.

\begin{thm}\label{multiplicity}
On a homogeneous space the multiplicity of an irreducible representation is at most its quantum dimension. In particular it is finite, and in the Kac case it is at most the ordinary dimension.
\end{thm}

\begin{proof}
Diagonalize $Q$ by a unitary change of basis and write $q_i$ for its diagonal entries. For columns $f,g$ of type $v$ the $2$ expressions
\[
 \sum_i g_i^* f_i,\qquad \sum_i q_i f_i g_i^*
\]
are scalar, by unitarity of $v$ and by the equation for $Q$, respectively. Both are positive definite scalar products. In any $m$-dimensional space of columns choose a basis $f^1,\ldots,f^m$ orthonormal for the first product and diagonalizing the second, with diagonal entries $c_a>0$. Form the $n\times m$ matrices
\[
 F_{ia}=f_i^a,\qquad H_{ia}=\sqrt{q_i/c_a}\,(f_i^a)^*.
\]
We have $F^*F=H^*H=1_m$, hence $FF^*,HH^*\leq1_n$. Multiply the diagonal inequalities by $q_i$ for $F$ and $q_i^{-1}$ for $H$ and add over $i$. We obtain
\[
 \sum_a c_a\leq Tr(Q),\qquad \sum_a c_a^{-1}\leq Tr(Q^{-1}).
\]
Cauchy-Schwarz gives $m^2\leq Tr(Q)Tr(Q^{-1})$. In the Kac case we can take $Q=1_n$.
\end{proof}

On the real sphere with its orthogonal action, the coordinates give a single copy of the defining representation. On the group itself every column of the defining matrix gives a copy. We need to know which of these copies an operator can mix. For adjoints we will use the scalar product coming from $\omega$. The following description requires no choice of normalization of $Q$.

\begin{prop}\label{blocks}
Write $B_v$ for the space spanned by all entries of the columns of type $v$, and $M_v$ for their multiplicity space. Invariant linear operators on $B$ are exactly arbitrary families of matrices on the $M_v$. More precisely
\[
 End_G(B)=\prod_v End(M_v).
\]
With suitable scalar products on the $M_v$, adjoints are computed by taking matrix adjoints in each factor.
\end{prop}

\begin{proof}
An invariant operator $T$ satisfies $\delta T=(id\otimes T)\delta$, so it takes each column to a column of the same type. Conversely the action on the columns specifies $T$, by complete reducibility. To check the adjoint assertion note that for columns $f,g$ of types $v,w$, the matrix $C_{ij}=\omega(f_i^*g_j)$ satisfies
\[
 \bar v C w^t=C .
\]
To apply Schur's lemma we use the appropriate similarity. Since $(w^t)^{-1}=Q_w\bar w Q_w^{-1}$, the matrix $C Q_w$ intertwines $\bar w$ and $\bar v$. Thus $C=0$ for inequivalent types and $C$ is a scalar multiple of $Q_v^{-1}$ for equal types. We take this scalar to be $\langle g,f\rangle_{M_v}$, since $C_{ij}=\langle g_j,f_i\rangle$.
\end{proof}

In particular the invariant operators commute exactly when all the multiplicities are at most $1$. A self-adjoint invariant operator always has a polynomial eigenbasis, obtained by diagonalizing finite matrices. There is no assertion here about how its eigenvalues grow, or even that they grow at all.

\medskip
\noindent\textbf{What a point gives us.}
We call a unital $*$-homomorphism $p:B\to\mathbb C$ a point. We work with the polynomial definition, or equivalently with characters of the universal completion when this completion exists. A point need not be continuous in the norm coming from the invariant state.

\begin{thm}\label{pointembed}
Every point of a homogeneous space gives an equivariant embedding
\[
 j_p:B\to A,\qquad j_p(f)=(id\otimes p)\delta f .
\]
Conversely every equivariant unital $*$-homomorphism into $A$ arises in this way from a unique point.
\end{thm}

\begin{proof}
Coassociativity gives $\Delta j_p=(id\otimes j_p)\delta$. The integral of $j_p(f)$ is $\omega(f)$ by Proposition~\ref{integral}, so applying this identity to $f^*f$ gives injectivity. Conversely applying $id\otimes\varepsilon$ to the equivariance identity for $j$ gives $j=j_{\varepsilon j}$.
\end{proof}

In the terminology of Kasprzak and So{\l}tan \cite{ks}, we have reached the embeddable spaces. Changing the point changes the embedding. On a column as above the formula becomes
\[
 j_p(f_i)=\sum_j v_{ij}p(f_j).
\]
In particular $p$ evaluates the whole column to a numerical vector in $\mathbb C^n$. Evaluation is isometric for the scalar product $\sum_i g_i^* f_i$ of Theorem~\ref{multiplicity}, simply because this sum is scalar. Consequently the multiplicity bound $n$ holds for every pointed space, even outside the Kac case.

This gives a way of proving that a space has no point. Take $q=2-\sqrt3$, so that $q+q^{-1}=4$. By Corollary 5.8 of Bichon, De Rijdt and Vaes \cite{bdv} there is an ergodic action of $SU_q(2)$ for which the fundamental representation has multiplicity $4$. A point would give us $4$ orthonormal vectors in $\mathbb C^2$.

We have used just the part of the representation theory which reduces linear questions to matrices. To recover the algebra we must also know the multiplication of columns. For the categorical point of view see De Commer and Yamashita \cite{dy}, and for easy quantum groups see Freslon, Taipe and Wang \cite{ftw}. In what follows we can keep the multiplication as given and differentiate it.

\section{Differential forms and connections}\label{forms}

We would like to differentiate a product. For instance, on the real sphere the equation of the sphere gives
\[
 \sum_i (dx_i)x_i+\sum_i x_i\,dx_i=0.
\]
We are used to collecting the 2 sums and dividing by $2$. But this already uses a rule for multiplying a function by a differential. In the quantum case it is helpful to write the formula as it stands, and to decide later which rules to use.

\medskip
\noindent\textbf{The first differential.}
We keep $A=Pol(G)$, $B=Pol(X)$ and the left coaction $\delta$ of Section 2. At first we do not need a point of $X$. We write $\delta(b)=\sum b_{(-1)}\otimes b_{(0)}$, the indices indicating the algebra in which each factor lives.

\begin{defn}\label{firstform}
A first order differential calculus on $B$ consists of a $B$-bimodule $\Omega^1$ and a linear map $d:B\to\Omega^1$ with
\[
 d(bc)=(db)c+b\,dc,\qquad
 \Omega^1=span\{b\,dc\mid b,c\in B\}.
\]
It is covariant if the rule
\[
 \delta_1(b\,dc)=\delta(b)(id\otimes d)\delta(c)
\]
defines a map $\Omega^1\to A\otimes\Omega^1$. It is connected if the kernel of $d$ consists of the constants.
\end{defn}

Thus we can multiply a form on the left and on the right, and the 2 operations commute with one another. We have $d1=0$ by differentiating $1^2$. Right multiplication in the definition can be recovered from $(b\,dc)f=b\,d(cf)-bc\,df$. The same identity shows that $\delta_1$ respects right multiplication once it is well defined. Coassociativity follows on applying the formula twice. For a $*$-calculus we ask in addition for an antilinear involution satisfying
\[
 (b\eta c)^*=c^*\eta^*b^*,\qquad (db)^*=d(b^*).
\]
For the general theory of covariance see Woronowicz \cite{wordiff}.

Here is a calculus requiring no choice at all. For an ordinary space think of $db$ as the function $b(y)-b(x)$ of a pair of points. Multiply it on the left by $f(x)$ and on the right by $g(y)$. The product rule follows by adding and subtracting $b(x)c(y)$ in $b(y)c(y)-b(x)c(x)$. The algebraic construction works just as well when the space has no points.

\begin{prop}\label{univforms}
With $m:B\otimes B\to B$ the multiplication, the formulas
\[
 \Omega^1_u=\ker m,\qquad d_u b=1\otimes b-b\otimes1
\]
give a covariant calculus, with multiplication on the $2$ outside legs. Every covariant calculus is a quotient of this one by an invariant sub-bimodule.
\end{prop}

\begin{proof}
The product rule follows by cancellation. If $\sum_i b_i c_i=0$, then
\[
 \sum_i b_i\otimes c_i=\sum_i b_i\,d_u c_i.
\]
Consequently the required quotient map must send the left hand side to $\sum_i b_i\,dc_i$. This works, by linearity and the product rule. The tensor product coaction on $B\otimes B$ multiplies the $2$ coefficients in $A$ in their original order. Hence $m$ intertwines the coactions, $\ker m$ is invariant and the quotient map commutes with the coactions by definition.
\end{proof}

The involution here is $\sum_i b_i\otimes c_i\to-\sum_i c_i^*\otimes b_i^*$. For instance on a finite set the universal differentials live on ordered pairs of distinct points. Even on the circle we have a choice. On Laurent polynomials the usual calculus has $dz$ commuting with $z$. For a fixed $w\in\mathbb T$ different from $1$ we can also use
\[
 \theta f(z)=f(wz)\theta,\qquad df=(f(wz)-f(z))\theta.
\]
Rotation of the circle preserves both rules. In the second case $dz=(w-1)z\theta$ generates the forms and $(dz)z=wz\,dz$. We can take $\theta^*=-\theta$ when $w=-1$. The product rule accommodates both an infinitesimal motion and a step of finite size.

For instance, take $w=e^{2\pi i/5}$. Starting from $z=1$ the successive steps give a pentagon. With $w=-1$ we have just the $2$ ends of a diameter.
\begin{center}
\begin{tikzpicture}[>=Latex,font=\small]
\foreach \x in {0,4.7,9.4}{
 \draw[black!45] (\x,0) circle (1.14);
 \fill (\x+1.14,0) circle (1.6pt) node[right] {$1$};}
\draw[FirstInk,thick,->] (1.14,.04)--(1.14,1.14) node[right] {$i$};
\draw[FirstInk,dashed] (1.14,-.96)--(1.14,0);
\begin{scope}[xshift=4.7cm]
\foreach \i in {0,...,4}{
 \draw[SecondInk,thick,->,shorten >=2pt] (72*\i:1.14)--(72*\i+72:1.14);
 \fill[SecondInk] (72*\i:1.14) circle (1.7pt);}
\node[above right,SecondInk] at (72:1.14) {$w$};
\end{scope}
\draw[ThirdInk,thick,<->,shorten >=2pt,shorten <=2pt] (8.26,0)--(10.54,0);
\fill[ThirdInk] (8.26,0) circle (1.7pt) node[left] {$-1$};
\node at (0,-1.62) {Ordinary derivative};
\node at (4.7,-1.62) {Step of order $5$};
\node at (9.4,-1.62) {Change of sign};
\end{tikzpicture}
\end{center}
The last picture will reappear on the free orthogonal group. There too the operation of changing all the signs gives a differential calculus.

\medskip
\noindent\textbf{The fiber at a point.}
Suppose now that $X$ has a point. As in Section 2 we use it to put $B\subset A$ with $\Delta B\subset A\otimes B$. The point becomes the restriction of the counit $\varepsilon$. Put
\[
 I=\ker(\varepsilon|_B),\qquad
 \Lambda=\Omega^1/I\Omega^1 .
\]
This is the fiber obtained by evaluating coefficients on the left. In particular $[b\,dc]=\varepsilon(b)[dc]$. There is still a right action of $B$ on $\Lambda$. If we evaluate coefficients on the right instead we get $\Omega^1/\Omega^1 I$, a left module. The involution of a $*$-calculus exchanges the 2 fibers.

To see the content of this distinction, write $b^+=b-\varepsilon(b)1$. The map $b\to[db]$ takes $I$ onto $\Lambda$. On this subspace it is right $B$-linear, because
\[
 [d(bc)]=[db]c+\varepsilon(b)[dc].
\]
Thus $\Lambda=I/J$ for a right ideal $J\subset I$. In the universal case $J=0$, as is seen by applying $\varepsilon\otimes id$ to $\ker m$. If the right action on the fiber is given by the same character $\varepsilon$, then $J$ contains $I^2$. This gives the familiar cotangent space $I/I^2$ as a starting point for such fibers. For instance in the circle example, at the point $1$ the right action on $[\theta]$ is evaluation at $w$, a different point.

How does a single fiber remember the whole calculus? Consider a form $\eta$. Translate it by the group and then read its value at the chosen point. The result is a function on the group with values in $\Lambda$. In Section 1 we encountered exactly this operation on the sphere.

\begin{thm}\label{formtranslate}
For every covariant calculus on the embedded space $B$, the map
\[
 \Phi(\eta)=\sum\eta_{(-1)}\otimes[\eta_{(0)}],
 \qquad
 \Phi(b\,dc)=\sum bc_{(1)}\otimes[c_{(2)}^+]
\]
is an injection into $A\otimes\Lambda$. In the second formula $\Delta(c)=\sum c_{(1)}\otimes c_{(2)}$ and the brackets on the right denote classes in $I/J$. In particular the right ideal $J$ determines the calculus up to isomorphism.
\end{thm}

\begin{proof}
In the first formula we used the coaction $\delta_1$. The second follows by evaluating the left coefficient in the fiber. To check injectivity we use the elementary change of variables
\[
 A\otimes_B\Omega^1\to A\otimes\Lambda,\qquad
 a\otimes\eta\to\sum a\eta_{(-1)}\otimes[\eta_{(0)}].
\]
Moving $b$ through the tensor sign is allowed because $\sum b_{(1)}\varepsilon(b_{(2)})=b$. The inverse is
\[
 a\otimes[\eta]\to\sum aS(\eta_{(-1)})\otimes_B\eta_{(0)}.
\]
Indeed replacing $\eta$ by $b\eta$ produces the factor $\sum S(b_{(1)})b_{(2)}=\varepsilon(b)1$. Composing in either order gives the identity by the antipode equations.

To finish, we use the faithful flatness theorem of Chirvasitu \cite{chir} for $*$-subalgebras $B\subset A$ with $\Delta B\subset A\otimes B$. In particular extending scalars from $B$ to $A$ detects a nonzero module map. If $1\otimes_B\eta=0$ then the map $b\to b\eta$ becomes zero after this extension, so $\eta=0$. This proves injectivity. The second formula now describes all relations among forms in terms of $J$.
\end{proof}

There is a useful exact answer as to which ideals occur. One must take some care with the word stabilizer here in view of \cite{p078}. Form the quotient coalgebra
\[
 C=A/(IA),\qquad \pi:A\to C,\qquad \lambda=(\pi\otimes id)\Delta|_B .
\]
Indeed $\pi(ba)=\varepsilon(b)\pi(a)$ for $b\in B$, so $(\pi\otimes\pi)\Delta(ba)=\varepsilon(b)(\pi\otimes\pi)\Delta(a)$. This gives the coproduct on $C$. We have $\lambda(I)\subset C\otimes I$ by applying $id\otimes\varepsilon$. The same rule on forms gives a coaction on the fiber, namely
\[
 [\eta]\to\sum\pi(\eta_{(-1)})\otimes[\eta_{(0)}].
\]
For $b\eta$ we get the factor $\varepsilon(b)$ as required. Applying this to $\eta=dr$ with $r\in J$, we obtain $\sum\pi(r_{(1)})\otimes[dr_{(2)}]=0$. Thus $\lambda(J)\subset C\otimes J$. We need no multiplication on $C$ for this calculation.

It is worth comparing this with the special case where $B$ is a normal Hopf subalgebra. Here $IA=AI$ is a Hopf ideal, and faithful flatness gives
\[
 B=\{a\in A\mid(id\otimes\pi)\Delta(a)=a\otimes1\}.
\]
Thus we really are dealing with a quotient by a subgroup in this case. See Lemma 2.3 of Andruskiewitsch, Natale and Torrecillas \cite{ant}.

Conversely, Hermisson \cite{her2}, using the equivalence of Takeuchi \cite{take}, shows that every right ideal with this stability property occurs, under precisely the faithful flatness hypothesis used above. To construct the calculus take the span of the expressions $\Phi(b\,dc)$ in Theorem~\ref{formtranslate}. The left action multiplies the first factor and the right action is
\[
 (a\otimes v)f=\sum af_{(1)}\otimes vf_{(2)} .
\]
The product rule follows by writing $(cf)^+=c^+f+\varepsilon(c)f^+$. The role of the stability condition in the converse is to ensure that the fiber is exactly $I/J$. For constructions of covariant calculi by partial derivatives see Hermisson \cite{her1}. For spaces generated by matrix rows, including the case of a row and a contragredient row, see Schm\"udgen \cite{schm}.

\medskip
\noindent\textbf{How many directions?}
We measure dimension by $\dim\Lambda$. On a group we can ask for covariance under both left and right translations, called bicovariance. The usual calculus on $O_N$ has dimension $N(N-1)/2$. Consider now the free quantum groups of Wang \cite{wangfree}. For $U_N^+$ we take the universal matrix $u$ with $u,\bar u$ unitary. For $O_N^+$ we impose in addition $u=\bar u$, so the entries are self-adjoint and $u^tu=uu^t=1$. The entries need not commute.

\begin{prop}\label{formparity}
For $N\geq3$, the only nonzero bicovariant first order calculus on $Pol(O_N^+)$ of dimension strictly less than $N^2$, up to isomorphism, is given on the free left module $Pol(O_N^+)\theta$ by
\[
 \sigma(u_{ij})=-u_{ij},\qquad \theta b=\sigma(b)\theta,\qquad
 db=(\sigma(b)-b)\theta .
\]
It has dimension $1$ and vanishes on all even words. In particular a connected bicovariant calculus has dimension at least $N^2$.
\end{prop}

\begin{proof}
This follows from the classification in Theorem 3.12 of Thibault de Chanvalon \cite{thibault}. Let us spell out the dimension count, which involves 2 different fundamental representations. For $q^2+Nq+1=0$ the roots are off the unit circle, so the classification applies. It transports the calculi from the quantized function algebra of $SL_2$ by a tensor equivalence. The space of left invariant forms, identified with the fiber by the change of variables in Theorem~\ref{formtranslate} for $B=A$, is a right comodule. By the classification it is a direct sum of pieces indexed by distinct pairs
\[
 (n,\epsilon),\qquad n=0,1,\ldots,\qquad \epsilon=\pm1,\qquad
 (n,\epsilon)\ne(0,1).
\]
The underlying comodule of each piece is the tensor square of the simple comodule with label $n$. Thus the dimensions to be added are $d_n^2$, where by the fusion rule of \cite{rectu}
\[
 d_0=1,\qquad d_1=N,\qquad d_{n+1}=Nd_n-d_{n-1}.
\]
Indeed the label $1$ is characterized on either side by having exactly $2$ simple summands in its tensor square. The dimensions on the free orthogonal side increase strictly, so only $(0,-1)$ can occur below $N^2$.

To identify this one possibility, observe that $\sigma$ is translation by $-1_N$ on either side. Taking $\theta$ invariant on both sides therefore gives a bicovariant calculus by the same product rule as on the circle. It is generated by differentials since $\sum_i u_{ij}\,du_{ij}=-2\theta$. It kills even words, including $u_{11}^2$ which is nonconstant already on the classical subgroup.
\end{proof}

This bound concerns the whole group with both translation actions. On taking a column of $u$ we retain the left action, but the right action can move us to another column. We will encounter quite different dimension questions for the column space.

\medskip
\noindent\textbf{Differentiating a section.}
Let us return to an arbitrary $B$. To speak of curvature we need a multiplication of forms. Choose a graded differential algebra $\Omega^\bullet$ generated by $B$ and $dB$, starting with the given calculus. Thus $\Omega^0=B$, the map $d$ raises degree by $1$, and
\[
 d^2=0,\qquad d(\alpha\beta)=(d\alpha)\beta+(-1)^k\alpha\,d\beta
 \quad(\alpha\in\Omega^k).
\]
We write products of forms by juxtaposition. In particular $d(b\,dc)=db\,dc$. A relation $\sum b_i\,dc_i=0$ forces $\sum db_i\,dc_i=0$, with the factors in exactly this order.

Take a left $B$-module $E$ of sections. A connection is a linear map $\nabla:E\to\Omega^1\otimes_B E$ satisfying
\[
 \nabla(bv)=db\otimes v+b\nabla v.
\]
We extend it to forms with values in $E$ by $\nabla(\alpha\otimes v)=d\alpha\otimes v+(-1)^k\alpha\nabla v$ for $\alpha\in\Omega^k$. This formula respects the tensor product over $B$ by the product rule. In computing $\nabla^2(bv)$ the 2 terms containing $db$ cancel. Thus the curvature $\nabla^2$ is a module map. If $E$ has a coaction $\delta_E$ satisfying $\delta_E(bv)=\delta(b)\delta_E(v)$, a covariant calculus induces a coaction on $\Omega^1\otimes_B E$. As before, we multiply the coefficients in $A$ in their original order. A connection is covariant if it intertwines these coactions.

How does one find a connection? Think of a tangent vector field on the sphere as a list of functions. We can differentiate all these functions. The result might have a normal component, which we throw away. This idea works for any projection.

\begin{prop}\label{formgrass}
For $p=p^*=p^2\in M_n(B)$ take the module of rows $E=B^{1\times n}p$. The formulas
\[
 \nabla v=(dv)p,\qquad
 \nabla^2 v=-v(dp)(dp)p
\]
give a connection and its curvature, with the sign corresponding to our use of left modules. If $\delta(p)=U(1\otimes p)U^*$ for a unitary representation $U$ of $G$ and the calculus is covariant, the connection is covariant for the coaction $v\to\delta(v)U$ on rows.
\end{prop}

\begin{proof}
The rows of forms satisfying $\eta p=\eta$ represent $\Omega^k\otimes_B E$. The product rule gives $\nabla(bv)=db\,v+b\nabla v$ and the extension to such rows is $\eta\to(d\eta)p$. Consequently
\[
 \nabla^2v=-(dv)(dp)p=-v(dp)(dp)p,
\]
because $dv=(dv)p+v\,dp$ and $p(dp)p=0$ by differentiating $p^2=p$. For covariance observe that $\delta(vp)U=\delta(v)U(1\otimes p)$. The row coaction is coassociative by the representation identity. Entrywise differentiation commutes with it since $U$ is constant for $id\otimes d$. Hence the 2 operations defining the connection commute with the coaction.
\end{proof}

There is also a metric calculation requiring no commutations. Put $\langle v,w\rangle=vw^*$, linear on the left. For a $*$-calculus we get
\[
 d\langle v,w\rangle=(dv)p w^*+vp(dw)^*,
\]
by $vp=v$ and $pw^*=w^*$. This is metric compatibility for the projected connection.

For instance let $x$ be a column with $x^*x=1$ and put $p=1-xx^*$. For $vx=0$ the curvature reduces to
\[
 \nabla^2v=-v(dx)(dx^*)p .
\]
In fact $p\,dp=-p(dx)x^*$ and $(dp)p=-x(dx^*)p$. On the ordinary real unit sphere with the usual exterior product, evaluation on tangent vectors $V,W$ gives
\[
 (\nabla^2v)(V,W)=(vW)V^t-(vV)W^t.
\]
Here we used columns for $V,W$ and a row for $v$. We recognize the curvature of the round sphere. The preceding matrix identity still holds with noncommuting coordinates. Its meaning then depends on the chosen product of forms.

\medskip
\noindent\textbf{Choosing the geometry.}
Let us briefly go beyond the Kac case, to the $q$-deformations of compact Lie groups. How should one present an orbit and find its differential operators? Jur\v{c}o and \v{S}\v{t}ov\'{\i}\v{c}ek \cite{jursto} studied this question for quantum dressing orbits. For quantum flag manifolds see the enveloping algebra approach of De Commer and Neshveyev \cite{dcnes} and the universal $K$-matrices of De Commer and Matassa \cite{dcmat}, which apply also to quantum symmetric spaces. Once the algebra is given, what should play the role of holomorphic and antiholomorphic directions?

For the quantized irreducible flag manifolds studied by Heckenberger and Kolb \cite{hk1,hk2} there are exactly $2$ irreducible finite dimensional covariant first order calculi up to isomorphism. They fit together into a calculus with $d=\partial+\bar\partial$ and a de Rham complex with the classical dimensions of forms. For complex and K\"ahler structures see \'O Buachalla \cite{obc,obk} and, for the flag manifolds at generic $q$, Matassa \cite{matk}. The compatibility with compact quantum group integration is studied by Das, \'O Buachalla and Somberg \cite{dos}.

Can one now recover a connection from a metric? For this question on bimodules one must also specify how to differentiate on the right, as explained by Beggs and Majid \cite{begmaj}. Matassa \cite{matfs} constructs the Fubini-Study metrics and Levi-Civita connections on quantum projective spaces. For the Heckenberger-Kolb calculi, Bhowmick, Ghosh, Krutov and \'O Buachalla \cite{bgko} prove existence and uniqueness of a covariant torsion free metric compatible connection for every real covariant metric in their setting.

A particularly concrete way into this subject is to differentiate sections of a line bundle. For the quantum projective plane see D'Andrea and Landi \cite{dal}. We will work out the case of the quantum projective line in Section~\ref{sec:hopf}. Before doing so we return to the elementary question of Section 1. Given the differential of a function, how do we measure its length?

\section{Gradients and Laplacians}\label{energy}

Take 2 functions on a Riemannian manifold. There is a way of measuring the angle of their gradients which needs only the operation of multiplying functions and the Laplacian. Indeed, with the positive sign for $L$ we have on the line
\[
 (-\bar f'')g+\bar f(-g'')+(\bar f g)''=2\bar f'g'.
\]
For a sum of squares the same computation gives the sum of the corresponding products. In particular we can start with the operator and ask if the right hand side comes from a differential calculus. In this section we work on the homogeneous space of Definition~\ref{space}, without making a choice of point.

\begin{defn}\label{gammadef}
Let $L:B\to B$ be an invariant linear map with $L1=0$ and $L(f^*)=L(f)^*$. We put
\[
 \Gamma(f,g)=\frac12\left((Lf)^*g+f^*Lg-L(f^*g)\right).
\]
We say that the gradient form is positive at all matrix sizes when
\[
 [\Gamma(f_i,f_j)]_{ij}\geq0
\]
for every finite list in $B$, in matrices over the chosen continuous function algebra.
\end{defn}

The first variable of $\Gamma$ is conjugated, following the right module convention. The scalar product is $\langle f,g\rangle=\omega(g^*f)$ as before. If $L$ is symmetric for this scalar product, then
\[
 \omega(\Gamma(g,f))=\omega(g^*Lf).
\]
Indeed $\omega L=0$ by invariance and $L1=0$, since $\omega L$ is an invariant functional. Thus for symmetric $L$ positivity of $\Gamma$ implies positivity of the operator. The converse fails even for $4$ points.

To see this take a square, with its vertices numbered cyclically. The projection $L$ onto the alternating vector $(1,-1,1,-1)$ is a positive operator commuting with all the symmetries. For the indicator $f$ of the first vertex, at the opposite vertex we have $f=0$ and $L(f^2)=1/4$. Thus $\Gamma(f,f)=-1/8$ there. The issue is the multiplication of functions. Invariance and a list of eigenvalues alone do not ensure that an operator is a sum of squares of differentials.

\medskip
\noindent\textbf{The reverse product rule.}
The following calculation belongs to the theory of energies and derivations. See Cipriani and Sauvageot \cite{cs} for the tracial theory and Rieffel \cite{rieffel} for the algebraic construction of the pairing. We give it because there is no need to identify the tangent directions in advance.

\begin{thm}\label{square}
For $L$ as above with gradient form positive at all matrix sizes, there is a covariant first order calculus with a right module pairing such that
\[
 (df\mid dg)=\Gamma(f,g).
\]
Left multiplication by $a$ has adjoint left multiplication by $a^*$. The calculus with definite pairing generated by the differentials is unique up to an isomorphism preserving $d$ and the pairing. If $L$ is symmetric, then $L=d^*d$ on functions, for the scalar product $\langle\xi,\eta\rangle=\omega((\eta\mid\xi))$ on forms.
\end{thm}

\begin{proof}
Begin with the kernel of multiplication in $B\otimes B$ and $df=1\otimes f-f\otimes1$. Every form is a sum of $(df_i)b_i$. Set
\[
 \left(\sum_i(df_i)b_i\,\Big|\,\sum_j(dg_j)c_j\right)
 =\sum_{ij}b_i^*\Gamma(f_i,g_j)c_j.
\]
To see that this is well defined, identify the kernel as a right module with $(B/\mathbb C1)\otimes B$, by reducing the first tensor factor modulo constants. The element $(df)b$ then gives $-[f]\otimes b$, and $\Gamma$ vanishes on constants on either side. The matrix assumption gives positivity. In fact all Gram matrices of forms are positive by the same formula.

The left action is forced by $a\,df=d(af)-(da)f$. The identity needed for its adjoint is
\[
 \Gamma(af,g)-f^*\Gamma(a,g)
 =\Gamma(f,a^*g)-\Gamma(f,a^*)g .
\]
Expanding, both sides multiplied by $2$ reduce to
\[
 L(f^*a^*)g-L(f^*a^*g)-f^*L(a^*)g+f^*L(a^*g).
\]
An element of square length zero pairs to zero with every other element, by positivity of the $2$ by $2$ Gram matrix. Such elements form a subbimodule by the adjoint identity. Dividing by it gives exactly the desired pairing, and proves uniqueness.

For covariance write $\delta f=\sum_i a_i\otimes f_i$, $\delta g=\sum_j b_j\otimes g_j$. Invariance of $L$ gives
\[
 \delta\Gamma(f,g)=\sum_{ij}a_i^* b_j\otimes\Gamma(f_i,g_j).
\]
This is also the transformation rule for the pairing on all forms, by multiplication. Thus the null space is preserved. Indeed, for a null form write its transformed expression as $\sum_i c_i\otimes\xi_i$ with $h(c_i^*c_j)=\delta_{ij}$. Applying $h$ to the first leg of its squared length gives $\sum_i(\xi_i\mid\xi_i)=0$. Finally the integrated identity preceding the theorem gives the assertion about $d^*d$. The adjoint here is algebraic on the vectors $df$, which is all that we need.
\end{proof}

A first example on every homogeneous space is the operation of replacing the value of a function by its mean. Write $L f=f-\omega(f)1$. For centered $f,g$ we have
\[
 2\Gamma(f,g)=f^*g+\omega(f^*g)1.
\]
Both terms give positive matrices. Classically this operator describes a jump to a uniformly chosen point. The differential calculus in Theorem~\ref{square} includes such jumps.

More generally let $P$ be an invariant unital completely positive map, meaning that applying $P$ to all the entries of a positive matrix gives a positive matrix, at every size. Then $1-P$ has positive gradient form at all sizes. Indeed
\[
 2\Gamma(f,g)=(f-Pf)^*(g-Pg)+P(f^*g)-(Pf)^*Pg .
\]
The last difference gives a positive matrix by applying $P$ to the Gram matrix of $1,f_1,\ldots,f_n$ and taking the complement of the upper left entry. Dividing $1-P$ by a positive time step and passing to a limit on each finite subspace preserves this property.

\medskip
\noindent\textbf{A finite matrix calculation.}
There is a useful converse when a point is available. The same calculation will also serve for curvature. Let $K$ be any sesquilinear form on $B$ with values in $B$ satisfying the transformation rule of $\Gamma$ in the proof. Use $j_p$ to put $B$ in the continuous function algebra of the group. We can use either the full norm or the reduced norm.

\begin{thm}\label{kerneltest}
For a pointed homogeneous space, positivity of the matrices $[K(f_i,f_j)]_{ij}$ at all sizes is equivalent to
\[
 p(K(f,f))\geq0
\]
for every single polynomial $f$. In particular the complete gradient condition of Definition~\ref{gammadef} is equivalent to $-pL(f^*f)\geq0$ for all $f\in\ker p$.
\end{thm}

\begin{proof}
For the full norm we can simply evaluate a positive matrix at the point. Here is why the reduced norm gives the same answer even if evaluation is discontinuous. Include $f$ in the span of a basis $f_1,\ldots,f_n$ of a finite dimensional invariant space. For its matrix $v$ we have $\delta f_i=\sum_a v_{ia}\otimes f_a$. The transformation rule gives
\[
 [j_p K(f_i,f_j)]_{ij}=\bar v\,[pK(f_a,f_b)]_{ab}\,\bar v^* .
\]
The matrix $\bar v$ is invertible, with inverse given by the antipode. Conjugating back proves positivity of the numerical matrix, and taking a linear combination gives the assertion for $f$.

Conversely write $\delta f_i=\sum_a c_{ia}\otimes g_a$, using a common list of second legs. On applying $id\otimes p$ to the transformation rule we get
\[
 j_p(K(f_i,f_j))=\sum_{ab}c_{ia}^* p(K(g_a,g_b))c_{jb}.
\]
The middle scalar matrix is positive by testing linear combinations. Taking its square root exhibits the matrix on the left as a Gram matrix over $A$. For $\Gamma$ subtract the value at $p$ from each function and use multiplicativity of $p$.
\end{proof}

For instance choose a finite dimensional invariant space with basis $f_1,\ldots,f_s$. To test on this entire space, including matrices of arbitrarily large size over it, a single scalar matrix of size $s$ suffices. For a generator $-L$ the condition in the theorem is conditional positivity at the point, familiar from Sch\"urmann \cite{schur} on groups and from the invariant Markov operators of Das, Franz and Wang \cite{dfw} on expected homogeneous spaces. Our use of this test will be infinitesimal.

\medskip
\noindent\textbf{A second differentiation.}
The iterated form of Bakry and \'Emery \cite{dgbe}, with our convention on signs, is
\[
 \Gamma_2(f,g)=\frac12\left(\Gamma(Lf,g)+\Gamma(f,Lg)-L\Gamma(f,g)\right).
\]
One checks its transformation rule simply by applying the rule for $\Gamma$ to each term. Consequently a complete curvature inequality, with real lower bound $c$ and dimension parameter $d>0$, can be checked at a point using
\[
 K(f,g)=\Gamma_2(f,g)-c\Gamma(f,g)-\frac1d(Lf)^*Lg.
\]
We allow $d=\infty$ by deleting the last term. The condition in Theorem~\ref{kerneltest} is then a scalar quadratic inequality. For an unpointed space we must keep the original matrix tests. In Section~\ref{dgtwist} we will see exactly how much difference this can make.

Here is a version involving only the multiplication table and the eigenvalues. Take a polynomial eigenbasis $f_i$ of a symmetric $L$, with $Lf_i=\lambda_i f_i$, and write
\[
 f_i^*f_j=\sum_k m_{ij}^k f_k,\qquad
 b_{ijk}=\frac{\lambda_i+\lambda_j-\lambda_k}{2}.
\]
Then the entries of the scalar matrix for the curvature test are
\[
 \sum_k m_{ij}^k p(f_k)
 \left(b_{ijk}^2-c b_{ijk}-\frac{\lambda_i\lambda_j}{d}\right).
\]
Indeed each application of the product rule defining $\Gamma$ or $\Gamma_2$ multiplies the coefficient of $f_k$ by $b_{ijk}$. The formula is valid even in the presence of multiplicities. Only the initial choice of eigenbasis requires diagonalization.

\medskip
\noindent\textbf{An example on the circle.}
For $f_n(z)=z^n$, $n\in\mathbb Z$, take $Lf_n=\lambda_n f_n$ with $\lambda_0=0$ and $\lambda_{-n}=\lambda_n$ real. At $z=1$ the gradient matrix has entries
\[
 b_{ij}=\frac{\lambda_i+\lambda_j-\lambda_{j-i}}2 .
\]
For $\lambda_n=n^2$ this gives $ij$, of rank $1$. Thus only one direction occurs in the fiber of the gradient. Moreover $b_{ij}^2=i^2j^2$, giving equality in the curvature formula with $c=0,d=1$. For $\lambda_n=|n|$ the entries with $i,j$ of opposite signs vanish, and on the positive half-line we get
\[
 b_{ij}=\min(i,j)=\sum_{r\geq1}1_{r\leq i}1_{r\leq j}.
\]
We get another copy of this matrix on the negative half-line. The gradient condition holds again, now with infinitely many independent directions at the point. Both operators have the same eigenvalue on the coordinate $z$. Already on the circle, the first eigenvalue alone gives very little information about a differential calculus.

Here is the Gram matrix interpretation, on the first $4$ positive powers of $z$. In the first picture all the vectors are multiples of a unit vector. In the second, each step adds a new unit vector perpendicular to the preceding ones.
\begin{center}
\begin{tikzpicture}[x=.95cm,y=.61cm,font=\small,>=Latex]
\foreach \j in {1,2,3,4}{
 \node[left] at (0,-\j) {$z^{\j}$};
 \draw[FirstInk,line width=1.15pt,->] (0,-\j)--(\j,-\j);
 \foreach \k in {1,...,\j}{
   \draw[SecondInk!75,fill=SecondInk!9] (6+\k-.96,-\j-.41) rectangle (6+\k-.04,-\j+.41);
   \node[SecondInk] at (6+\k-.5,-\j) {$e_{\k}$};}}
\node[FirstInk] at (2,0) {$\lambda_n=n^2$};
\node[SecondInk] at (8,0) {$\lambda_n=|n|$};
\end{tikzpicture}
\end{center}
For instance the rows for $z^2$ and $z^3$ have scalar product $6$ on the left and $2$ on the right. On the right we simply count the common entries.

\section{Differentiating at one point}\label{points}

Let us put the point back into the picture. Pick a point, displace it a little, and look at the change of a polynomial in the coordinates. How small should the displacement be? Algebraically we can answer this question before constructing any curves.

\begin{defn}
A real tangent vector to $B$ at a point $p$ is a linear functional $V:B\to\mathbb C$ satisfying
\[
 V(fg)=V(f)p(g)+p(f)V(g),\qquad V(f^*)=\overline{V(f)}
\]
for all $f,g\in B$. A real vector field along $j_p$ is a linear $*$-preserving map $D:B\to A$ satisfying the same product rule with $j_p$ in place of $p$.
\end{defn}

By linear we mean complex linear on functions. The reality condition makes the set of solutions a real vector space. With $I_p=\ker p$, a tangent vector is the same thing as a functional respecting the involution on $I_p/I_p^2$, extended to vanish on $1$. Indeed the product rule follows by subtracting constant terms. A differentiable curve $p_t$ of points with $p_0=p$ gives $V(f)=\frac{d}{dt}|_0 p_t(f)$. We make no smoothness assumption on the set of points, and do not assume that every tangent vector comes from such a curve.

\begin{thm}\label{moving}
Evaluation by $\varepsilon$ gives a bijection between equivariant real vector fields along $j_p$ and real tangent vectors at $p$. Its inverse is
\[
 D_V f=(id\otimes V)\delta f .
\]
In particular every tangent vector can be transported, provided we allow the coefficients of the result to be functions on $G$.
\end{thm}

\begin{proof}
Multiplicativity of $\delta$ and the product rule for $V$ give the product rule for $D_V$. Coassociativity gives $\Delta D_V=(id\otimes D_V)\delta$. Conversely apply $id\otimes\varepsilon$ to this last identity for any equivariant field. The product rule descends under evaluation since $\varepsilon j_p=p$.
\end{proof}

For the next few results identify $B$ with $j_p(B)$, so $p=\varepsilon|_B$. Fix an irreducible unitary representation $v$ on $H_v=\mathbb C^n$ and set
\[
 K_v=\{z\in H_v\mid (vz)_i\in B\ \hbox{for all }i\}.
\]
Thus $K_v$ is the image of the multiplicity space $M_v$ of Section 2 under evaluation. Every column in $B$ is of this form. On these spaces Theorem~\ref{moving} reads
\[
 T_v(V)z=(V((vz)_i))_i,\qquad
 D_V(vz)=vT_v(V)z .
\]
The usual convention of applying a functional to a matrix entry by entry will be used throughout. The velocity $T_v(V)z$ belongs to $H_v$. It may have a component perpendicular to $K_v$.

\medskip
\noindent\textbf{The orthogonal projection.}
Write $E_B:A\to B$ for the orthogonal projection with respect to Haar integration. There is no infinite series in this definition. By Schur orthogonality the projection acts on a column $vz$ by
\[
 E_B(vz)=vP_v z,\qquad P_v:H_v\to K_v
\]
with $P_v$ the ordinary orthogonal projection. Indeed $h(v_{ij}^*v_{kl})=\delta_{ik}\delta_{jl}/n$. In particular $E_B$ is equivariant. It preserves the involution since $h$ is a trace. Testing against functions in $B$ gives
\[
 E_B(bac)=bE_B(a)c,\qquad a\in A,\quad b,c\in B.
\]
We will also use positivity at all matrix sizes on the full group algebra. This is the expectation theorem of Chirvasitu \cite{chir}, with the side of the action changed by taking the opposite coproduct. Outside the Kac case there is a condition involving $S^2$ in that theorem.

For a quotient by a subgroup, $E_B$ is integration over that subgroup on the right. For any pointed homogeneous space define
\[
 \varphi=\varepsilon E_B,\qquad E_B=(id\otimes\varphi)\Delta .
\]
The second formula follows by equivariance. We have $\varphi*\varphi=\varphi$, where convolution means applying the 2 functionals to the 2 legs of $\Delta$. The state $\varphi$ replaces Haar integration over the stabilizer. Even on some very familiar spheres, the 2 averages are different.

\begin{thm}\label{projectionfield}
The operation $V\to V_0=\varepsilon E_BD_V$ is a projection on the real tangent space. Its image consists exactly of the velocities giving equivariant derivations of $B$ into itself. We have
\[
 D_{V_0}=E_B D_V,\qquad T_v(V_0)=P_v T_v(V).
\]
On each multiplicity space $T_v(V_0)$ is skew-adjoint.
\end{thm}

\begin{proof}
By the bimodule property $E_B D_V$ is a derivation into $B$. Theorem~\ref{moving} identifies it with $D_{V_0}$. A field already taking values in $B$ is unchanged. For skew-adjointness, apply $V$ to the constant $\sum_i(vz)_i^*(vw)_i$ for $z,w\in K_v$. The result is
\[
 \langle T_v(V)w,z\rangle+\langle w,T_v(V)z\rangle=0 .
\]
This gives the assertion on projecting both outputs.
\end{proof}

There is an elementary integration theorem for these fields. If $Y$ is an equivariant real derivation of $B$ into itself, exponentiate its finite matrices on all the spaces $B_v$. This gives equivariant $*$-automorphisms $e^{tY}$. Indeed for $f,g$ fixed, all the calculations with their products take place in a finite sum of isotypic spaces. The iterated product rule with binomial coefficients proves multiplicativity of the exponential there. Reality gives compatibility with the involution and the inverse is $e^{-tY}$. In particular every vector in the image of the projection of Theorem~\ref{projectionfield} is the velocity of an actual curve of points.

\medskip
\noindent\textbf{Projecting after squaring.}
A direction can disappear completely on projection. In order to keep it we now form its energy first. Return to the scalar products from $h$ on $A$ and $B$. For a real tangent vector $V$ define $L_V$ on $B$ by
\[
 \langle L_V f,g\rangle=h((D_Vg)^*D_Vf).
\]
This defines an invariant positive operator on polynomials by the finite matrices $T_v(V)^*T_v(V)$. It is real by traciality.

\begin{thm}\label{projectenergy}
The gradient form of $L_V$ is positive at all matrix sizes and is given by
\[
 \Gamma_V(f,g)=E_B((D_V f)^*D_V g).
\]
With $V_1=V-V_0$ the 2 ways of projecting are related by
\[
 L_V=-D_{V_0}^2+L_{V_1}.
\]
The second term vanishes precisely when $D_V$ takes values in $B$.
\end{thm}

\begin{proof}
Write $D=D_V$ and test the $3$ terms in $2\Gamma_V(f,g)$ against $b\in B$ by taking the trace after right multiplication by $b$. The results, before taking the difference, are
\[
 h(D(f^*)D(gb)),\quad h(D(bf^*)Dg),\quad h(D(f^*g)Db).
\]
On expanding, the terms with $Db$ cancel by cyclicity. The remaining terms give $2h((Df)^*Dg\,b)$. This proves the first formula and positivity follows by the expectation theorem.

The images of $D_{V_0}$ and $D_{V_1}$ are orthogonal. The first operator is skew-adjoint on $B$, either by the matrix formula or by integration of its product rule. Thus the energy splits as stated. If $L_{V_1}=0$, faithfulness gives $D_{V_1}=0$, and applying the counit gives $V_1=0$.
\end{proof}

For a single function we can see the difference between the $2$ procedures before integrating. Put $a=D_Vf$. Starting at the upper left corner we can reach $B$ in either order.
\begin{center}
\begin{tikzpicture}[>=Latex,font=\small]
\node (a) at (0,0) {$a$};
\node (b) at (5,0) {$a^*a$};
\node (c) at (0,-1.31) {$E_B(a)$};
\node (d) at (5,-2.62) {$E_B(a^*a)$};
\draw[->,FirstInk,thick] (a)--node[above] {square the length} (b);
\draw[->,FirstInk,thick] (b)--node[right] {project} (d);
\draw[->,SecondInk,thick] (a)--node[left] {project} (c);
\node (e) at (0,-2.62) {$E_B(a)^*E_B(a)$};
\draw[->,SecondInk,thick] (c)--node[left] {square the length} (e);
\node at (2.5,-2.62) {$\leq$};
\end{tikzpicture}
\end{center}
The difference between the $2$ sides is $E_B((a-E_Ba)^*(a-E_Ba))$. This follows by expanding the square and using the bimodule property. In other words, the part left over is exactly the squared length of the component that we lost.

If $V$ is supplied by a one-parameter subgroup $g_t$ of ordinary points of $G$, put $R_t=(id\otimes g_t)\Delta$, writing $g_t$ also for evaluation. This is a group of Haar-preserving automorphisms of $A$. With $V$ the restricted velocity, the skew-adjoint derivative of $R_t$ restricts to $D_V$ on $B$. We therefore have
\[
 L_V=-\left.\frac{d^2}{dt^2}\right|_{t=0} E_B R_t|_B .
\]
In particular, on the sphere of Section 1 we have recovered the negative of a squared directional derivative averaged over the stabilizer. Reversing the rotation gives the same answer.

\medskip
\noindent\textbf{From averaged rotations to a Laplacian.}
Suppose more generally that $p_t$ is any twice differentiable curve of points through $p$ with velocity $V$. Set $J_t=j_{p_t}$ and $C_t=E_B J_t$, using $J_0$ for the inclusion. Then $C_t$ is unital and completely positive with respect to the full group model whenever $J_t$ extends to this model. On polynomials we always have
\[
 2-C_t-C_t^*=(J_t-J_0)^*(J_t-J_0),
\]
where $2$ means twice the identity operator and adjoints refer to the scalar products. Indeed $J_t$ is an isometry by invariance of the integral. The quotient of either side by $t^2$ tends to $L_V$. No acceleration appears because we have taken the first differences before squaring.

For a group rotation the adjoint of $C_t$ is $C_{-t}$. A finite sum $L=\sum_a c_a L_{V_a}$ with $c_a\geq0$ from such rotations gives a Markov semigroup by the following direct argument. We can omit the trivial case with all weights zero. Normalize the weights to sum to $1$, the missing factor being a change of time. For $s\geq0$ and $t=\sqrt{2s/n}$ form
\[
 \left(\sum_a \frac{c_a}{2}\left(C^a_t+C^a_{-t}\right)\right)^n .
\]
The expression in parentheses is $1-sL/n+o(1/n)$ on every isotypic component. Matrix exponentiation gives the limit $e^{-sL}$ there. Every approximant is a unital completely positive contraction on the closure of $B$ inside $C^u(G)$. Density gives the same conclusion for the limit, including continuity in $s$ on each element. We will not need any estimates for heat kernels.

\medskip
\noindent\textbf{The radial calculation in multiplicity one.}
Assume that $K_v$ is a line and write $z$ for a unit vector on it. Put $Z_v=\langle vz,z\rangle$, with scalar coefficients contracted as usual. Then $Z_v\in B$ and $\varepsilon(Z_v)=1$. Every equivariant operator $T$ on $B$ acts here by the number $\varepsilon T(Z_v)$. In particular
\[
 L_V|_{B_v}=\|T_v(V)z\|^2\,id .
\]
For a rotation this number is minus the second derivative of $Z_v(g_t)$ at $0$. If $Z_v=Q_v(s)$ for a coordinate $s$ with $s(g_0)=1$ and $\frac{d}{dt}|_0s(g_t)=0$, the number is $-Q_v'(1)\frac{d^2}{dt^2}|_0s(g_t)$. This is precisely the endpoint method of Section 1.

The same language gives an elementary description of all invariant operators in the presence of multiplicities. In an orthonormal basis $z_1,\ldots,z_m$ of $K_v$ use the functions
\[
 Z^v_{ab}=\langle vz_b,z_a\rangle .
\]
The matrix of $T$ on $K_v$ has entries $\varepsilon T(Z^v_{ab})$. Alternatively, a functional $\psi$ on $B$ gives an invariant endomorphism $(id\otimes\psi)\delta$ exactly when the result lies in $B$. Applying $E_B$ to the first leg of the result and then the counit gives $(\varphi\otimes\psi)\delta$. Thus
\[
 (\varphi\otimes\psi)\delta=\psi
\]
is necessary and sufficient, sufficiency following by equivariance. This is the algebraic part of the correspondence of Das, Franz and Wang \cite{dfw}. It explains why one should average before reading an invariant operator from a derivative at a single point.

\section{Moving the base point}\label{base}

An ordinary homogeneous space gives the same algebra of functions inside the group if we change the point within certain limits. For example, take all the functions of the first column of an orthogonal matrix. Replace the first vector of the standard basis by its opposite. We get exactly the same algebra. Replace it by the second vector. We usually get a different subalgebra, although the 2 spheres are isometric.

More generally, on $G/H$ the points $gH$ giving the original algebra are precisely those with $gHg^{-1}=H$. Indeed the algebra of the new point consists of the functions constant on the right $gHg^{-1}$-orbits, and these functions separate the orbits. Thus, writing $N_G(H)$ for the normalizer, we have a bundle
\[
 G/H\ \longrightarrow\ G/N_G(H)
\]
with fiber $N_G(H)/H$. The base parametrizes the various embedded algebras. Let us see what replaces this construction when we have no subgroup $H$ to start with.

\medskip
\noindent\textbf{The parameter space.}
Let $X$ be a pointed homogeneous space with $B=Pol(X)$ finitely generated. Write $Z$ for the space of all points of $B$ and $K$ for the group of equivariant $*$-automorphisms of $B$. This is an ordinary group acting on the right on $Z$ by composition.

Take a finite set $D$ of irreducibles such that the entries of their columns generate $B$ as a $*$-algebra. Such a set exists by decomposing any finite list of generators. Take all the copies of each type in $D$. In an orthonormal basis $f^1,\ldots,f^{m_v}$ of $M_v$, for the scalar product $\sum_i g_i^* f_i$, form the numerical matrix
\[
 W_v(p)=(p(f_i^a))_{ia},\qquad W_v(p)^* W_v(p)=1_{m_v}.
\]
Thus a point specifies a collection of frames, one for each $v$. By Theorem~\ref{pointembed}, the columns span the multiplicity space of $j_p(B)$ inside $A$. Put $P_v(p)=W_v(p)W_v(p)^*$.

\begin{thm}\label{frameparam}
The group $K$ is a compact Lie group acting freely on $Z$. The projections $P_v$ for $v\in D$ give a topological embedding
\[
 Z/K\ \longrightarrow\
 \prod_{v\in D} Gr_{\mathbb C}(m_v,\dim H_v).
\]
Its image parametrizes the distinct subalgebras $j_p(B)\subset A$. At any point a real tangent vector has zero derivative on all these projections precisely when its transported field takes values in $j_p(B)$.
\end{thm}

\begin{proof}
The matrices $W_v$ identify $Z$ with a closed subset of a finite product of ordinary Stiefel manifolds. Indeed one simply imposes all the polynomial relations among the generating entries and their adjoints. Thus $Z$ is compact. In the same way $K$ acts on $M_v$ by unitaries $\rho_v(k)$, with
\[
 W_v(pk)=W_v(p)\rho_v(k).
\]
Its image in the product of the unitary groups is closed. A limit gives substitutions preserving all the relations, and the same is true of the inverse substitutions. The representation on this finite list is faithful, proving the compact Lie group assertion. The displayed formula implies freeness.

Equality of the projections for $p,q$ says that the generating column spaces inside $A$ agree. This is equivalent to equality of the subalgebras, since in each we used the full multiplicity of each generating type. In that case $k=j_p^{-1}j_q$ belongs to $K$, with $pk=q$. This proves the embedding by compactness.

Finally put $W=W_v(p)$ and $\dot W=(V(f_i^a))_{ia}$. Differentiating $W^*W=1$ gives $W^*\dot W+\dot W^*W=0$. Hence
\[
 \dot P=\dot W W^*+W\dot W^*,\qquad
 \dot P W=(1-P)\dot W .
\]
Thus $\dot P=0$ exactly when the velocity columns belong to the range of $W$. By Theorem~\ref{moving} this means that the derivatives of all the generating entries belong to $j_p(B)$. The product rule finishes the proof.
\end{proof}

All these assertions about tangents refer to the product rule and therefore apply at singular points too. In particular the kernel in the last assertion is exactly the tangent to the $K$-orbit. Indeed the integration argument after Theorem~\ref{projectionfield} applies to $j_p^{-1}D_V$. No choice of a smooth part of the space is needed for this assertion.

\medskip
\noindent\textbf{A connection from the integral.}
Let us now work on any $K$-invariant smooth submanifold of $Z$. In particular we can use the whole space whenever it is smooth in its frame coordinates. Write $\mathfrak k$ for the Lie algebra of $K$, viewed as equivariant real derivations. The preceding proof and Theorem~\ref{projectionfield} suggest putting
\[
 \alpha_p(V)=j_p^{-1} E_{j_p(B)}D_V .
\]
The right hand side is an element of $\mathfrak k$. The formulas below show that this is a smooth $1$-form.

\begin{thm}\label{frameconnection}
The form $\alpha$ is a principal connection for the action of $K$. In every multiplicity space, including those outside the generating list, its matrix and the matrix of its curvature are
\[
 \alpha_v=W_v^*dW_v,\qquad
 F_v=dW_v^*(1-P_v)\wedge dW_v .
\]
In particular a tangent vector is horizontal precisely when all its generating frames are horizontal for the ordinary Stiefel connections, simultaneously.
\end{thm}

\begin{proof}
The projection in the definition of $\alpha$ acts on the column coefficients by $W_vW_v^*$. Coming back to $M_v$ means multiplying by $W_v^*$, which proves the first formula. This calculation explains why the family of matrices on the right belongs to the Lie algebra of the subgroup preserving all the products of functions. The fact that it is a derivation follows from the bimodule property of the projection. Pointwise orthogonal projection of an arbitrary family of velocities would have no such guarantee.

The form is the identity on fundamental vertical fields by differentiating $W_v(p\exp(tY))=W_v(p)\rho_v(\exp(tY))$. Right translation by $k$ conjugates the matrix of the form by $\rho_v(k)^{-1}$. These are the connection axioms. The finite faithful list already detects horizontality. For the curvature, write $W=W_v$ and use $dW^* W=-W^*dW$ to obtain
\[
 d\alpha_v+\alpha_v\wedge\alpha_v
 =dW^*\wedge dW-dW^*W\wedge W^*dW .
\]
This is the asserted formula.
\end{proof}

Here $d$ is ordinary differentiation on a space of scalar points. The connection of Section 3 on a module over $B$ and this connection on the parameter space have different domains. Both come from differentiating before projecting.

The curvature has an interesting companion. Take horizontal vectors $V,Y$ and use $T_v(V),T_v(Y)$ of Section 5, identifying their domain with $M_v$ by $W_v$. Then
\[
 F_v(V,Y)=T_v(V)^*T_v(Y)-T_v(Y)^*T_v(V).
\]
The symmetric sum of these 2 terms gives the block of $L_{V+Y}-L_V-L_Y$. Thus the same product of first derivatives gives a curvature and a polarized energy. In multiplicity one we have simply a complex number, with its real and imaginary parts recording the 2 operations.

\begin{center}
\begin{tikzpicture}[>=Latex,thick]
\draw[FirstInk,fill=FirstInk!5] (-2,-.55)--(2.15,-.55)--(3.45,.55)--(-.7,.55)--cycle;
\draw[FirstInk,->] (0,0)--(1.65,0) node[midway,below,inner sep=1pt] {$W\alpha_v(V)$};
\draw[SecondInk,->] (1.65,0)--(1.65,1.85) node[right] {$(1-P)\dot W$};
\draw[ThirdInk,->] (0,0)--(1.65,1.85) node[midway,left] {$\dot W$};
\draw[thin] (1.51,0)--(1.51,.14)--(1.65,.14);
\node[FirstInk] at (-.93,-.24) {$K_v$};
\end{tikzpicture}
\end{center}

We can give this observation a metric interpretation without choosing relative scales for all irreducibles. For the finite list $D$ choose numbers $c_v>0$. Give a tangent vector the squared length $\sum_{v\in D} c_v Tr(\dot W_v^*\dot W_v)$. This is a metric since the generating entries determine the point and its tangents. The vertical and horizontal parts are perpendicular for every choice of weights. The quotient metric is given by
\[
 \sum_{v\in D} c_v Tr(\dot W_v^*(1-P_v)\dot W_v)
 =\frac12\sum_{v\in D} c_v Tr(\dot P_v^2).
\]
Indeed relative to $P_v$ and $1-P_v$ the derivative of the projection has just 2 off-diagonal blocks, adjoints of each other. This gives the equality. In particular the connection is independent of these weights, even when the metric downstairs changes.

\medskip
\noindent\textbf{Examples.}
Let $G=U_N$ act on the unit sphere, $N\geq2$. With $p$ identified with a unit column $z$, the multiplicity space for the defining representation is a line. Indeed the vectors fixed by $U_{N-1}$ are the multiples of $e_1$. All phases occur as equivariant automorphisms. Thus we get the Hopf fibration, with
\[
 W=z,\qquad P=zz^*,\qquad
 \alpha=z^*dz,\qquad F=dz^*(1-zz^*)\wedge dz .
\]
On the velocities $e_2,ie_2$ at $e_1$ the curvature is $2i$. On a real sphere the corresponding group consists of the 2 signs, and the form is zero.

In fact the very same Hopf fibration occurs for $U_N^+$ on the free complex sphere. To check multiplicity one, restrict the coefficients of the defining representation to the classical subgroup. An element $(uz)_i$ in the first column algebra restricts to a function of the classical first column. This forces $z$ to be a multiple of $e_1$. Conversely the first column is there, all scalar unit vectors occur, and phases act. In this example the passage to scalar frames forgets a great deal of noncommutativity. We will see in Section~\ref{affinedg} what happens to the fiber of the full differential calculus.

Finally take the algebra of the first $r$ columns of $O_N^+$, with $1\leq r<N$. Its points are precisely the real $r$-frames, by evaluation on classical matrices and the frame equations. The restriction argument just used gives multiplicity $r$ and the group $K$ is $O_r$, acting by right rotations of the columns. For the latter assertion extend a rotation by the identity on the other columns and use right translation. Consequently our space of embedded algebras is the ordinary real Grassmannian. Writing $W$ for the frame, we get
\[
 \alpha=W^t dW,\qquad
 F(V,Y)=V^tY-Y^tV
\]
on horizontal matrices $V,Y$. For $r\geq2$ take $V,Y$ with just one common nonzero row in the complement, their entries in that row being different coordinate vectors. The curvatures so obtained span $\mathfrak{so}_r$. The condition $r<N$ matters here, as the full frame leaves no room for a horizontal velocity.

\section{Affine orbits and their jets}\label{affinedg}

We have reached the affine homogeneous spaces. In this case the transport of a tangent vector is given by the same matrix that transports the point. In particular we can draw the entire construction in a single column. There is a surprise, however, concerning the order of the Laplacian.

\begin{defn}\label{affinespace}
Let $G\subset U_N^+$ have fundamental matrix $u$ and let $\xi\in\mathbb C^N$ be a unit vector. We use the polynomial orbit model of \cite{weig,affine,p078}, with
\[
 x_i=\sum_j u_{ij}\xi_j,\qquad
 B=\mathbb C\langle x_i,x_i^*\rangle\subset A,\qquad
 \delta x_i=\sum_j u_{ij}\otimes x_j .
\]
Our point is $\varepsilon|_B$, corresponding to $\xi$, and our integral is $h|_B$.
\end{defn}

Here $u,\bar u$ are unitary and their entries generate $A$. Thus $\sum_i x_i^*x_i=\sum_i x_ix_i^*=1$. The more general presentations of affine spaces may have elements of integral square norm zero. Our calculations concern the image on the group, or equivalently the polynomial algebra after dividing out these elements. This choice matters for partial isometries, as we will recall in Section~\ref{dg:rect}.

Let $H_\xi$ be the quantum subgroup of $G$ obtained by imposing $u\xi=\xi$, and write $\rho:A\to Pol(H_\xi)$ for restriction. As in \cite{bss,p078} we have
\[
 B\subset A_\xi=\{f\in A\mid(id\otimes\rho)\Delta f=f\otimes1\}.
\]
This follows on applying the right action to the generators $x_i$. The inclusion can be strict. We will characterize equality by differentiating products of just $2$ centered coordinates, under a condition on the available directions.

\medskip
\noindent\textbf{The tangent equations.}
Prescribe complex numbers $\eta_i$ as the desired values $V(x_i)$, and give $x_i^*$ the values $\bar\eta_i$. In each defining polynomial replace one letter by its value under $V$, all the others by their values at $\xi$, and sum over the choice of the letter. For instance we have
\[
 V(x_i x_j^* x_k)=\eta_i\bar\xi_j\xi_k+
 \xi_i\bar\eta_j\xi_k+\xi_i\bar\xi_j\eta_k .
\]
The tangent equations say that this expression for the derivative of each relation must vanish. They are necessary and sufficient provided we use generators of the whole polynomial ideal of relations. Indeed the derivative of any multiple of a relation then vanishes by the product rule. Equivalently one can use all relations. The answer depends only on the commutative quotient as an algebra, since every commutator has zero derivative at a scalar point. Passage to the reduced algebraic set of points can lose information if this commutative algebra has nilpotents.

For every solution we have
\[
 D_V x=u\eta,\qquad
 \sum_i x_i^* D_V x_i=\sum_i\bar\xi_i\eta_i,\qquad
 \sum_i (D_V x_i)^*D_V x_i=\|\eta\|^2 .
\]
In particular the real part of the middle expression is zero. If $\eta=i\xi$ is allowed, then $D_V x=ix$ and this vector already gives a field inside $B$. Exponentiation gives the circle of phases. Conversely if all phases preserve the relations, differentiation gives this vector.

For a concrete example take the quadratic sections $Q_q^+$ of \cite{p078}, given by $\sum_i x_i^2=q$ on the free complex sphere. Write $\xi=a+ib$, $\eta=c+id$ with real vectors. At $|q|<1$ the first order conditions are
\[
 \langle a,c\rangle=\langle b,d\rangle=0,\qquad
 \langle a,d\rangle+\langle b,c\rangle=0 .
\]
In fact $a,b$ are independent and these are exactly the equations for keeping their Gram matrix fixed. They suffice because a prescribed map $a\to c,b\to d$ skew on their span extends to a real skew matrix. In block form, keep the skew diagonal block on the span, use the negative transpose for the opposite off-diagonal block, and put zero on the remaining diagonal. Thus all these vectors come from rotations. On the boundary we may reduce to $q=1$ by a phase. The coordinates are then self-adjoint, since $\sum_i(x_i-x_i^*)^*(x_i-x_i^*)=0$. One must differentiate this additional relation too. The tangent dimension is $2N-3$ in the interior and $N-1$ on the boundary.

\medskip
\noindent\textbf{Ordinary jets.}
Put $I=\ker(\varepsilon|_B)$. For a linear functional $\psi$ on $B$ say that it has order at most $k$ at $\xi$ when $\psi(I^{k+1})=0$. We call the quotient $B/I^{k+1}$ the space of ordinary $k$-jets at $\xi$. It is finite dimensional, being spanned by words of length at most $k$ in centered generators. For an invariant operator $T$ we apply this definition to $\psi=\varepsilon T$. It determines $T$ by
\[
 Tf=(id\otimes\psi)\delta f .
\]
We are measuring the order after evaluation at a point. The choice of definition matters. For instance a Laplacian formed with a covariant differential calculus need not have order at most $2$ in this sense. For positivity we use the closure of $B$ in $C^u(G)$, where $\varepsilon$ is continuous, as in Theorem~\ref{kerneltest}.

\begin{prop}\label{killthird}
Suppose $L$ is as in Definition~\ref{gammadef} and its gradient form is positive at all matrix sizes. The following conditions are equivalent.
\begin{enumerate}
\item $\varepsilon L$ has order at most $2$ at $\xi$.
\item $\varepsilon\Gamma(f,f)=0$ for every $f\in I^2$.
\item The form $(f,g)\to\varepsilon\Gamma(f,g)$ on $I$ factors through $I/I^2$ in both variables.
\end{enumerate}
Thus the condition says precisely that the gradient at the point sees only first derivatives.
\end{prop}

\begin{proof}
For $f,g\in I$ we have $2\varepsilon\Gamma(f,g)=-\varepsilon L(f^*g)$. This gives the first implication since $I^4\subset I^3$. Positivity and Cauchy-Schwarz give the second, and products $f^*g$ with $f\in I^2,g\in I$ span $I^3$.
\end{proof}

This is the familiar condition on a Gaussian generator, cf. Sch\"urmann \cite{schur} and Franz, Freslon and Skalski \cite{rectffs}. Here we are imposing it on the homogeneous space itself. Write
\[
 Y=\{x_i-\xi_i,\ x_i^*-\bar\xi_i\mid 1\leq i\leq N\}.
\]
For a real tangent vector $V$ define the number
\[
 b(V)=\sum_{y,z\in Y}\varepsilon\Gamma_V(yz,yz)
\]
using the operator $L_V$ of Section 5. We have $b(V)\geq0$. Duplicating a letter in the list does not affect the vanishing test.

Why look at products of just $2$ letters? A priori we must test the whole of $I^2$, which contains words of arbitrarily large length. Even on a sphere this gives infinitely many tests. The point of the next result is that we can stop at length $2$, provided we have enough directions at our disposal.

\begin{thm}\label{testquot}
Let $V_1,\ldots,V_s$ be real tangent vectors at $\xi$ such that $\xi,V_1(x),\ldots,V_s(x)$ span $\mathbb C^N$ over $\mathbb C$. The following conditions are equivalent.
\begin{enumerate}
\item $B=A_\xi$.
\item For every real tangent vector $V$, the operator $L_V$ has order at most $2$ at $\xi$.
\item $\sum_{a=1}^s b(V_a)=0$.
\end{enumerate}
In particular the sum of the $s$ energies has order at most $2$ exactly in the quotient case.
\end{thm}

\begin{proof}
When $B=A_\xi$ the state $\varphi=\varepsilon E_B$ is $h_{H_\xi}\rho$, by the subgroup averaging formula. If $f\in I^2$ the product rule gives $\rho D_V f=0$, since $\rho$ kills $I$. Thus
\[
 \varepsilon\Gamma_V(f,f)=\varphi((D_V f)^*D_V f)=0 .
\]
Proposition~\ref{killthird} gives the first implication and also the next one.

For the converse use the cyclic representation of $\varphi$, writing $\Omega$ for its unit vector and suppressing the representation symbol. Only the identity $\|a\Omega\|^2=\varphi(a^*a)$ will be needed. We have $y\Omega=0$ for $y\in Y$, since $\varphi$ restricts to $\varepsilon$ on $B$. Vanishing of our sum says that
\[
 0=D_{V_a}(yz)\Omega=y(D_{V_a}z)\Omega
\]
for every $y,z,a$. The columns $u V_a(x)$ and $u\xi$ together span all the columns of $u$. Applying the same argument to the starred letters gives the columns of $\bar u$. We conclude that
\[
 y v_{ij}^*\Omega=0
 \qquad (y\in Y,\ v=u,\bar u).
\]

Recall the cubic criterion of \cite{p078}. It says that $B=A_\xi$ exactly when the elements
\[
 \Theta_v(x_i)_{jl}=\sum_k v_{jk}x_i v_{lk}^*
\]
belong to $B$ for $v=u,\bar u$ and all $i,j,l$. To apply it, the last vanishing and unitarity give
\[
 \varphi(\Theta_v(x_i)_{jl})=\xi_i\delta_{jl}.
\]
Consequently
\[
 E_B(\Theta_v(x_i)_{jl})
 =\sum_{abc}v_{ja}u_{ib}v_{lc}^*\,
       \varphi(\Theta_v(x_b)_{ac})
 =\Theta_v(x_i)_{jl}.
\]
This proves the converse. Finally the gradient forms add, so Proposition~\ref{killthird} applies to the sum as well.
\end{proof}

The spanning hypothesis can be read directly for a space containing a whole real sphere, at a real point. It also holds on the free complex sphere. It is important to use enough directions. For example differentiation of the phase twice, with a minus sign, has order at most $2$ even when the stabilizer quotient is much larger.

There is also a converse which starts with an operator given independently of the tangent vectors. We call the form in Proposition~\ref{killthird} definite when it has zero kernel on $I/I^2$.

\begin{prop}\label{elliptic}
Under the spanning hypothesis of Theorem~\ref{testquot}, the existence of an invariant $L$ as in Proposition~\ref{killthird} of order at most $2$ with definite form implies $B=A_\xi$.
\end{prop}

\begin{proof}
Write $\varepsilon\Gamma(f,g)=\sum_a\overline{V_a(f)}V_a(g)$ using an orthonormal basis of $I/I^2$ for $\langle [f],[g]\rangle=\varepsilon\Gamma(g,f)$. Here $V_a$ vanish on $1$ and $I^2$ and span the complex space of point derivations, by definiteness. They need not be real. The transformation rule of Section 4 gives
\[
 \Gamma(f,g)=\sum_a (D_{V_a}f)^*D_{V_a}g
\]
inside $A$. Apply $\varphi$ with $f=g=yz$ as in the previous proof. On the left this gives zero, and so $y(D_{V_a}z)\Omega=0$ for all $a$. By linearity this holds for every real point derivation. The same cubic criterion finishes the proof.
\end{proof}

\medskip
\noindent\textbf{How many forms are produced by one tangent?}
On the free real sphere put $x_i=u_{i1}$ and $D x_i=u_{i2}$. The tangent is the velocity of an ordinary great circle. If a form is written as a sum of $a\,db$, we can give it the value $\sum aDb$ in $A$. With the pairing induced by $E_B$ this is precisely the calculus of Theorem~\ref{square} for $L_V$, by faithfulness of the expectation. Let us compute the size of its fiber.

\begin{thm}\label{inffiber}
On the free real sphere with $N\geq3$, let $\Omega^1$ be any covariant calculus admitting a nonzero ordinary tangent vector at $e_1$, in the sense that there is a linear map $\lambda:\Omega^1\to\mathbb C$ with
\[
 \lambda(a\,db\,c)=\varepsilon(a)V(b)\varepsilon(c)
\]
for a nonzero point derivation $V$. Then the fiber $\Omega^1/I\Omega^1$ has infinite dimension. On the free complex sphere the same conclusion holds for $N\geq2$ if the tangent has a nonzero component transverse to the first complex coordinate line.
\end{thm}

\begin{proof}
Apply $id\otimes\lambda$ to the coaction on forms. We get a bimodule map into $A$ carrying $db$ to $D_Vb$ by the product rule and the hypothesis on $\lambda$. In the real case $V(x_1)=0$ by the sphere relation. Choose a real unit vector $f_3\perp e_1$ with $V(f_3^t x)\ne0$, and choose $f_1,f_2$ in its orthogonal complement with $e_1=(f_1+f_2)/\sqrt2$. Complete the basis. In this basis specialize $u$ to the diagonal matrix
\[
 diag(g,h,k,1,\ldots,1),\qquad
 \Lambda=\langle g,h,k\mid g^2=h^2=k^2=1\rangle .
\]
This is an orthogonal matrix over $\mathbb C[\Lambda]$. Our algebra $B$ maps onto $\mathbb C[H]$ with $H=\langle g,h\rangle$ because the coordinates in this basis are $g/\sqrt2,h/\sqrt2,0,\ldots,0$. But $D_V(f_3^t x)$ maps to a nonzero multiple of $k$.

Map each element of $\Lambda$ to its left $H$-orbit in the vector space with basis $H\backslash\Lambda$. The composite kills $I\Omega^1$, since left multiplication by an element of $\mathbb C[H]$ now acts by its counit. By multiplying the chosen differential on the right by words in the first $2$ coordinates we obtain all the vectors
\[
 Hk(gh)^j,\qquad j=0,1,\ldots .
\]
They are distinct by the reduced word rule, and this proves the assertion.

Here is the beginning of the computation. Each arrow denotes multiplication on the right. At $H$ the letters $g,h$ do nothing. After the first $k$ they take us as far away as we wish.
\begin{center}
\begin{tikzpicture}[font=\small,>=Latex,thick]
\foreach \i/\a in {0/H,1/Hk,2/Hkg,3/Hkgh,4/Hkghg,5/Hk(gh)^2}{
 \node (n\i) at (2.18*\i,0) {$\a$};}
\draw[->,ThirdInk] (n0) edge[loop above] node {$g,h$} (n0);
\draw[->,ThirdInk] (n0)--node[above] {$k$} (n1);
\foreach \i/\j in {1/2,3/4}
 \draw[->,FirstInk] (n\i)--node[above] {$g$} (n\j);
\foreach \i/\j in {2/3,4/5}
 \draw[->,SecondInk] (n\i)--node[above] {$h$} (n\j);
\draw[dotted] (n5)--(12.55,0);
\end{tikzpicture}
\end{center}

In the complex case take diagonal entries $g,h$ freely generating a free group, at position $1$ and a transverse position with nonzero derivative. The remaining diagonal entries can be $1$. The algebra of the column maps onto $\mathbb C[\langle g\rangle]$ and the transverse derivative supplies $h$, or $h^{-1}$ for an adjoint coordinate. Now use the distinct cosets $\langle g\rangle h^{\pm1}g^j$ with one fixed sign.
\end{proof}

In the first example, evaluation by the counit on the values of the forms in $A$ gives precisely the functional $\lambda$ required in the theorem. Thus the infinity appears already for a single rotation, without asking for the other directions. For the phase on the complex sphere the situation is different. Its derivative takes values in $B$, and the bimodule generated by its values is $B$ itself by $\sum_i x_i^*x_i=1$. This gives a fiber of dimension $1$.

\medskip
\noindent\textbf{A second notion of degree.}
We end with a construction available for every affine space. Instead of powers of the ideal of a point take the increasing spaces $F_k$ spanned by words of length at most $k$ in the coordinates and their adjoints, starting with $F_0=\mathbb C1$. Each is finite dimensional and invariant. Put
\[
 W_0=F_0,\qquad W_k=F_k\ominus F_{k-1},\qquad
 D|_{W_k}=k\,id .
\]
For the real spheres, $F_k,W_k$ are the spaces denoted by $V_k,V_k^\circ$ in \cite{p016}. The operator $D$ measures polynomial degree, irrespective of how many ordinary jets are visible. The idea for quantum spheres comes from \cite{bgo}. For a finite list of self-adjoint generators, the following observation also works without a point.

\begin{prop}\label{bands}
For $f\in F_s$ left multiplication by $f$ sends $W_k$ into the sum of $W_j$ with $|j-k|\leq s$. In particular its commutator with $D$ is bounded for the integral norm.
\end{prop}

\begin{proof}
The upper bound follows by multiplication of words. For the lower bound use $\langle fg,b\rangle=\langle g,f^*b\rangle$ with $g\in W_k$ and $b\in F_{k-s-1}$, the latter space being zero at a negative index. On each diagonal $j-k=t$ the compression of left multiplication has norm at most $\|f\|$ by orthogonality of its successive ranges. The commutator multiplies this diagonal by $t$. There are only $2s+1$ diagonals.
\end{proof}

The commutator satisfies the product rule, and on the constant function $1$ it gives $Df$. In particular it detects every nonconstant polynomial. This construction needs neither a chosen connection nor finite dimensional fibers of forms. We make no general assertion that $D$ or $D^2$ generates a Markov semigroup. Its eigenspaces will be especially useful for isometries.

\section{The quantum Hopf fibration}\label{sec:hopf}

Let us try to go from the $3$-sphere to the $2$-sphere by the usual method. Take the first column $x$ of a matrix in $SU_2$ and form the projection $P=xx^*$. We have lost just the phase of $x$. To differentiate $P$, we can move $x$ in the direction of the second column, or in this direction multiplied by $i$. Moving along the circle of phases gives zero. How much of this picture survives a $q$-deformation? Here we leave the Kac case.

On the standard sphere of Podle\'s \cite{qpSphere,podc} we use the calculus induced by the $3$-dimensional calculus of Woronowicz \cite{qwSU}. For the classification problem on quantum spheres see Heckenberger and Kolb \cite{hksp}. The next $3$ propositions and the theorem reformulate known results in terms of the $2$ columns of a matrix and a rule for differentiating a product. For the monopole construction see Brzezi\'nski and Majid \cite{brzmaj}, for the geometry and Laplacian of the sphere see Majid \cite{maj}, and for the connection and the spectrum see Landi, Reina and Zampini \cite{lrz}.

\medskip
\noindent\textbf{Forgetting the phase.}
Fix $0<q<1$. The algebra $A=Pol(SU_q(2))$ of Woronowicz \cite{qwSU} is generated by $a,c$ by requiring the following matrix to be unitary, with coproduct given alongside it.
\[
 u=(x\ \ y)=\begin{pmatrix}a&-qc^*\\c&a^*\end{pmatrix},
 \qquad \Delta(u_{ij})=\sum_k u_{ik}\otimes u_{kj}.
\]
In other words, the relations are
\[
 ac=qca,\quad ac^*=qc^*a,\quad cc^*=c^*c,\quad
 a^*a+c^*c=aa^*+q^2cc^*=1.
\]
The right action of the circle multiplies $x$ by a phase and $y$ by the conjugate phase. Indeed take the subgroup map $a\to z,c\to0$, with $z$ the coordinate on $\mathbb T$, and apply it on the second leg of $\Delta$. Give the entries of $x,y$ degrees $1,-1$ respectively. Writing $A_n$ for the part of degree $n$, we have
\[
 A=\bigoplus_{n\in\mathbb Z}A_n,\qquad
 B=Pol(SU_q(2)/\mathbb T)=A_0,\qquad
 \Delta(A_n)\subset A\otimes A_n.
\]
The last formula allows us to use left translations on the sphere and on all its line bundles at once. In particular $B$ has only scalar fixed points, by applying the counit on the second leg.

To find the coordinates downstairs it suffices to write out the projection. Put $t=cc^*$ and $b=ac^*$. The matrix
\[
 P=xx^*=\begin{pmatrix}1-q^2t&b\\b^*&t\end{pmatrix}
\]
is a projection, with $P_{11}+q^2P_{22}=1$. Its entries generate $B$. Indeed any word of degree zero has as many letters from $x$ as from $y$. We can put these letters in alternating order, since we can interchange the types of $2$ adjacent letters at the cost of a linear combination. For instance $a^*a=1-cc^*$ and $aa^*=1-q^2cc^*$ take care of the only pair requiring a constant. This gives a product of entries of $P$ up to scalar factors and shorter words. We will use the relations
\[
 bt=q^2tb,\qquad b^*b=t-t^2,\qquad bb^*=q^2t-q^4t^2,
\]
which follow at once from those of $a,c$.

\medskip
\noindent\textbf{Exchanging the columns.}
At the counit $\varepsilon$ we have $a=1,c=0$. Try to differentiate the relation $ac=qca$ at this point. Any ordinary point derivation must vanish on $c$, and similarly on $c^*$. Thus it vanishes on the whole sphere. This is quite a surprise. Have we lost both horizontal directions?

\begin{prop}\label{prop:qswitch}
There are left equivariant operators $D,E$ on $A$ given by
\[
 Dx=y,\quad Dy=0,\qquad Ex=0,\quad Ey=x,
\]
with the product rule $T(fg)=(Tf)q^{-n}g+fTg$ for $T=D,E$ and $g\in A_n$. Their restrictions to $B$ are ordinary derivations into $A_{-2},A_2$ respectively. The point derivations of $B$ at $\varepsilon$ have basis $\varepsilon D,\varepsilon E$, although none of their nonzero linear combinations extends to an ordinary point derivation of $A$.
\end{prop}

\begin{proof}
Put $Q=diag(q^{-1},q)$ and let $\sigma$ act by $q^{-n}$ in degree $n$. Then $\sigma(u)=uQ$ and $\sigma(u^*)=Q^{-1}u^*$. For $T=D,E$ use the matrix unit $e=e_{21},e_{12}$ respectively. The prescription on the generators reads
\[
 Tu=ue,\qquad T(u^*)=-eQ^{-1}u^*.
\]
It follows from the product rule that $T(uu^*)=T(u^*u)=0$ modulo the defining relations. For example $T(u^*u)=-eQ^{-1}u^*uQ+u^*ue=0$. Equivariance $\Delta T=(id\otimes T)\Delta$ holds on the generators by column exchange, and on products since $\sigma$ is equivariant too. The degree shifts are clear.

At the point in question $t=b=b^*=0$. A point derivation kills $t$ by the relation $b^*b=t-t^2$, so only the values on $b,b^*$ remain. We have
\[
 Db=-q^2(c^*)^2,\quad D(b^*)=q(a^*)^2,\qquad
 Eb=-q^{-1}a^2,\quad E(b^*)=c^2.
\]
Thus the $2$ derivations give independent pairs of values. The observation preceding the statement proves the last assertion.
\end{proof}

In particular the extra factor in the product rule is needed upstairs, even though we can forget it when differentiating products downstairs. The commutator has a similar feature. Write
\[
 [n]_q=\frac{q^n-q^{-n}}{q-q^{-1}},\qquad
 c_n=q^{1-n}[n]_q=\frac{1-q^{-2n}}{1-q^{-2}}.
\]
Then we have
\[
 (ED-q^2DE)f=c_n f,\qquad f\in A_n.
\]
Indeed the mixed terms cancel, so the operator on the left has product rule with $\sigma^2$ in place of $\sigma$. Its values on $x,y$ are $x,-q^2y$, and we have $c_{m+n}=q^{-2n}c_m+c_n$. Thus the commutator vanishes on the sphere. Its value on the other degrees will give the curvature.

\medskip
\noindent\textbf{The horizontal differential.}
Here is the geometry behind the degree shifts. Multiplication gives isomorphisms
\[
 A_r\otimes_B A_s\simeq A_{r+s}.
\]
In fact write $1=\sum_j v_j w_j$ with $v_j\in A_{-s},w_j\in A_s$. This can be done at $s=1,-1$ by the $2$ norm relations, and then by inserting further such sums in the middle. An inverse is $f\to\sum_j f v_j\otimes w_j$. Indeed on the product $gh$ we get $\sum_j g(hv_j)\otimes w_j=g\otimes h$ since $hv_j\in B$. In particular $A_s$ is a projective left module, with generators $w_j$ and coefficient maps $f\to f v_j$. It has inverse $A_{-s}$ under tensor product, explaining the name line bundle. We have also proved that the grading is strong, which is the Hopf-Galois condition for this circle action, cf. Example 2.2 of Andruskiewitsch, Natale and Torrecillas \cite{ant}.

\begin{prop}\label{prop:qforms}
The $2$-dimensional calculus on the standard sphere has forms and differential given by
\[
 \Omega^0=B,\quad\Omega^1=A_{-2}\oplus A_2,\quad\Omega^2=B\omega,
 \qquad df=(Df,Ef),\quad d(v,w)=(Ev-q^2Dw)\omega.
\]
Here $\omega$ commutes with $B$, the bimodule actions are the ordinary products, and the rule
\[
 (v,w)\wedge(v',w')=(q^2wv'-vw')\omega
\]
gives the multiplication in positive degrees, with all products of degree above $2$ zero.
\end{prop}

\begin{proof}
The commutator calculation gives $d^2=0$. For the Leibniz rule on $f(v,w)$, the terms where $f$ is differentiated are $q^2(Ef)v-(Df)w$, just as required. On $(v,w)f$ the corresponding terms are $vEf-q^2wDf$. Associativity follows from the bimodule rules.

One should still check that the differentials generate the forms. Differentiating the projection gives
\[
 DP=qyx^*,\qquad EP=-q^{-1}xy^*.
\]
Multiplying $dP$ on the left by $1-P$ or $P$ separates the $2$ components, since $x,y$ are orthonormal. The entries in the first component span the words of length $2$ in $a^*,c^*$, those in the second the words of length $2$ in $a,c$. These generate the respective left modules by the preceding formula for the inverse of multiplication. Finally $A_{-2}A_2$ spans $B$, giving all the $2$-forms.
\end{proof}

There is an involution as well. On $A_n$ the product rule gives, by induction,
\[
 (Df)^*=-q^{2-n}E(f^*),\qquad (Ef)^*=-q^{-2-n}D(f^*).
\]
Thus $(v,w)^*=(-q^2w^*,-q^{-2}v^*)$ and $\omega^*=-\omega$ give $(d\alpha)^*=d(\alpha^*)$, with a minus sign when reversing the product of $2$ forms of degree $1$.

The dimension $2$ of this calculus counts directions at a point. For example each $A_s$ has a one-dimensional fiber at $\varepsilon$, by the map $f\to\varepsilon(f)$. Indeed with $I=\ker(\varepsilon|_B)$, modulo $IA_s$ we have $f=\sum_j\varepsilon(fv_j)w_j$, and there is always a word of degree $s$ with counit $1$. The quantum dimension of the fundamental representation is a different number, $Tr(Q)=q+q^{-1}$, with $S^2(u)=QuQ^{-1}$ and $Tr(Q)=Tr(Q^{-1})$. And there are other calculi. Starting with the $4$-dimensional bicovariant calculus upstairs, Landi and Zampini \cite{lz} obtain a $3$-dimensional calculus on the same sphere.

\medskip
\noindent\textbf{The connection.}
The above multiplication isomorphisms give us a convenient way to differentiate a section. In the following formulas our $A_n$ corresponds to the bundle of index $-n$ in Landi, Reina and Zampini \cite{lrz}. We take the volume form in the order $\omega_-\wedge\omega_+$ of that paper.

\begin{prop}\label{prop:qcurv}
On the left module $A_n$ we have a covariant connection and its curvature given by
\[
 \nabla_n f=q^n(Df,Ef),\qquad
 \nabla_n^2 f=q^{n+1}[n]_q\,\omega\otimes f,
\]
where the $2$ components of $\Omega^1\otimes_B A_n$ are identified by multiplication with $A_{n-2}$ and $A_{n+2}$.
\end{prop}

\begin{proof}
The factor $q^n$ cancels exactly the factor $q^{-n}$ in differentiating a product $bf$ with $b\in B$, giving $\nabla_n(bf)=db\otimes f+b\nabla_n f$. The extension to forms of degree $1$ acts by
\[
 (v,w)\to q^n(Ev-q^2Dw)\omega
\]
in multiplication coordinates. Indeed on a product $(v,w)=(v_0f,w_0f)$ this is precisely $d(v_0,w_0)\otimes f-(v_0,w_0)\wedge\nabla_n f$. Thus squaring gives $q^{2n}c_n$ times the volume form. All the formulas commute with left translations.
\end{proof}

In degree $1$ this gives $q^2\omega$ and in degree $-1$ it gives $-\omega$. At $q=1$ the familiar opposite curvatures are recovered. Already this small computation explains why exchanging the charges requires some care.

\medskip
\noindent\textbf{The Laplacian.}
With the Haar state $h$ on $A$ and the scalar product $\langle f,g\rangle=h(g^*f)$, the operators $D,E$ are adjoint to one another on polynomials. Indeed $hD=hE=0$ by equivariance, applying $h$ on the first leg. For $f\in A_n$ and $g\in A_{n-2}$ we obtain
\[
 0=h(E(f^*g))=q^{2-n}h(E(f^*)g)+h(f^*Eg)
   =-h((Df)^*g)+h(f^*Eg).
\]
Different degrees are orthogonal by circle invariance. We normalize the Laplacian to have first positive eigenvalue $1$, as on the ordinary sphere. The operator $L$ given by
\[
 [2]_q L=q^{-1}ED=qDE\quad\text{on }B
\]
is positive and equivariant. In fact expansion by the product rule gives
\[
 [2]_q\big(L(f)^*g+f^*L(g)-L(f^*g)\big)
 =q^{-1}(Df)^*Dg+q(Ef)^*Eg.
\]
In deriving this identity one uses $L(f^*)=L(f)^*$, immediate from the formulas for the involution. No trace property has been used. For instance
\[
 [2]_q Lt=q^{-1}((1+q^2)t-1),\qquad Lb=b
\]
give $h(t)=1/(1+q^2)$ and hence $h(aa^*)=1/(1+q^2)$, whereas $h(a^*a)=q^2/(1+q^2)$.

Thus $[2]_q L$ is $q$ times the scalar Laplacian of Landi, Reina and Zampini \cite{lrz}. At $q=1$ we recover the unit $2$-sphere, with Laplace-Beltrami operator $2L$. The following computation of the familiar spectrum needs only a count of words. Use the filtration $F_k$ of $B$ by degree at most $k$ in the entries of $P$, with $F_{-1}=0$.

\begin{thm}\label{thm:qstairs}
The eigenspace of $L$ for $\lambda_k=[k]_q[k+1]_q/[2]_q$ is $F_k\ominus F_{k-1}$. A basis is given by
\[
 D^k(a^{2k-j}c^j),\qquad 0\leq j\leq2k,
\]
and these spaces together span the polynomial sphere.
\end{thm}

\begin{proof}
Start with any polynomial $v$ homogeneous of degree $r$ in $a,c$ alone. We have $Ev=0$. Each application of $D$ replaces a first column letter by a second column letter. The way back is particularly simple, namely
\[
 E D^j v=q^{2j-1-r}[j]_q[r-j+1]_q D^{j-1}v,\qquad 1\leq j\leq r.
\]
Indeed the coefficient starts at $c_r$ for $j=1$. At step $j$ multiply the preceding coefficient by $q^2$ and add $c_{r-2j+2}$, by the commutator formula. Substitution of the $q$-numbers gives the result. In particular $D^j$ is injective on the starting space up to $j=r$, and $D^{r+1}$ vanishes there.

The $r+1$ words $a^{r-j}c^j$ are independent. For instance use the representation on vectors $e_m$, $m\geq0$, given by $ce_m=q^m e_m$ and $ae_m=\sqrt{1-q^{2m}}e_{m-1}$, with $ae_0=0$ and adjoints in this orthonormal basis. The relations follow by substitution and, applied to $e_r$, the words give nonzero multiples of distinct basis vectors.

Take $r=2k$ and stop halfway. At $j=k+1$ the formula gives $ED(D^kv)=q[k]_q[k+1]_q D^kv$, as required. The constant case is clear. This gives $2k+1$ independent elements of $F_k$, since balanced words of length $2k$ can be grouped into $k$ pairs as above. The eigenvalues strictly increase. Summing the dimensions up to $k$ therefore gives at least $(k+1)^2$ dimensions in $F_k$.

Conversely, we can order all first column letters before all second column letters, then order each group separately. Shorter balanced words can first be padded to length $2k$ using $1=aa^*+q^2cc^*$. During the ordering we can use $a^*a=aa^*+(q^2-1)cc^*$ to keep the length fixed. Thus there are at most $(k+1)^2$ possibilities, according to the number of $c$'s and of $c^*$'s. This proves completeness, and orthogonality follows from symmetry of $L$.
\end{proof}

In particular the multiplicities are the ordinary odd numbers. The eigenvalues change under deformation, while the dimensions of the successive spaces of polynomials stay the same.

Let us draw one of the strings used in the proof, with $r=4$. The top line records the circle degrees. Going to the right applies $D$, and going back applies $E$ up to the scalar in the proof.
\begin{center}
\begin{tikzpicture}[font=\small,>=Latex,thick]
\foreach \j/\a/\b in {0/v/4,1/Dv/2,2/D^2v/0,3/D^3v/-2,4/D^4v/-4}{
 \node (x\j) at (2.72*\j,0) {$\a$};
 \node at (2.72*\j,1.05) {$A_{\b}$};}
\foreach \i/\j in {0/1,1/2,2/3,3/4}{
 \draw[->,FirstInk] (x\i) to[bend left=22] node[above] {$D$} (x\j);
 \draw[->,SecondInk] (x\j) to[bend left=22] node[below] {$E$} (x\i);}
\draw[ThirdInk] (5.44,0) ellipse (.54 and .42);
\node[below,ThirdInk] at (5.44,-.64) {sphere};
\end{tikzpicture}
\end{center}
The middle vector gives a function on the sphere. Its neighbors give the $2$ components of its differential. The round trip to the right and back gives $ED$, hence $L$ after division by $q[2]_q$.

There is an interesting check of the calculation, using only the latitude $t$. From $Dt=qa^*c^*$ and $Et=-q^{-1}ca$ we find
\[
 tDt=q^2(Dt)t,\qquad tEt=q^{-2}(Et)t,\qquad
 (Dt)(Et)=-q^{-2}t(1-t).
\]
Thus $D(t^m)=q^{m-1}[m]_q(Dt)t^{m-1}$ by summing a geometric progression, and $E(t^m)=q^{1-m}[m]_q(Et)t^{m-1}$ in the same way. On applying $q^{-1}E$ to the first formula we obtain
\[
 [2]_q L(t^m)=[m]_q[m+1]_q t^m-q^{-1}[m]_q^2 t^{m-1},\qquad m\geq1.
\]
We recognize the eigenvalues of $[2]_q L$ on the diagonal. Better still, we can integrate without knowing a formula for the Haar state. Indeed $hL=0$ gives
\[
 h(t^m)=\frac{[m]_q}{q[m+1]_q}h(t^{m-1})
       =\frac{1-q^2}{1-q^{2m+2}}.
\]
These are the moments of the measure giving mass $(1-q^2)q^{2j}$ to $q^{2j}$ for $j=0,1,\ldots$. Letting $q$ tend to $1$ gives $1/(m+1)$, the moments of the uniform law on $[0,1]$.

\medskip
\noindent\textbf{The cohomology of the sphere.}
In Section 4 of \cite{maj}, Majid states that the cohomology has the classical dimensions for generic $q$, omitting the proof in positive degrees. One way to see the vanishing in degree $1$ is to combine the Dolbeault computation of D'Andrea and Landi \cite{dap}, Proposition 7.2 for the projective line, with the Hodge decomposition of \'O Buachalla \cite{qob}, Corollary 5.3. Indeed $H_{\bar\partial}^{0,1}=0$, and conjugation exchanges the harmonic forms of types $(0,1)$ and $(1,0)$.

Let us compute all the groups directly, for every $0<q<1$. For each starting word $v$ of degree $2k$ with $k\geq1$ the complex contains a piece
\[
 \mathbb C D^k v\ \longrightarrow\
 \mathbb C D^{k+1}v\oplus\mathbb C D^{k-1}v\
 \longrightarrow\ \mathbb C D^k v\,\omega.
\]
The first arrow is injective and the second is onto, by the same formula for $ED^j$. Thus the piece is exact. To check that we have all the $1$-forms, the words of degree $\pm2$ and length at most $2k$ have dimension at most $(k+2)k$ for each sign, by the ordering argument with $k+1$ letters of one type and $k-1$ of the other. We have exactly this many words in each component from the pieces of indices $1,\ldots,k$. They are independent since applying $E$ on the first component or $D$ on the second recovers the independent middle vectors up to nonzero factors. Only the constants in degrees $0,2$ of the complex remain. We have proved
\[
 H^0=\mathbb C,\qquad H^1=0,\qquad H^2=\mathbb C\omega.
\]
In this computation the same move of a single letter has given us the Laplacian, the curvature and the exactness in the middle.

\section{Spheres and Grassmannians}\label{dg:sphere}

How can we tell a line from a plane by listening to a Laplacian? For the free Grassmannians the first answer, coming from the ambient orthogonal quantum group, is that we cannot. Even the multiplicities are the same. We will see that a single plane rotation gives a different answer. With the first eigenvalue fixed, every subsequent gap tells us the rank, up to taking the orthogonal complement.

\medskip
\noindent\textbf{A vector and a projection.}
Let $G=O_N^+$ with $N\geq3$, and denote its fundamental matrix by $u$. Put $J=diag(1_r,0_{N-r})$, with $1\leq r<N$. The 2 orbits to be compared have coordinates
\[
 x_i=u_{i1},\qquad p_{ij}=\sum_{a\leq r}u_{ia}u_{ja}.
\]
Thus $x=ue_1$ is a point of the free real sphere and $p=uJu^t$ is a projection of trace $r$. We work throughout with their polynomial orbit algebras inside $Pol(G)$, using $\Delta$ as a left action. The sphere in \cite{p016} and the Grassmannian in \cite{p017} use rows and a right action. The automorphism $u_{ij}\to u_{ji}$ of $Pol(G)$ interchanges the legs of the coproduct, takes $u_{1i}$ to $x_i$ and $u^tJu$ to $uJu^t$. At $r=1$ the second algebra is the even part of the first one, by $p_{ij}=x_ix_j$.

Here is the small amount of representation theory needed, from \cite{rectu}. Write $H=\mathbb C^N$ and $\Omega=\sum_i e_i\otimes e_i$. A cap contracts 2 adjacent tensor positions, taking $e_i\otimes e_j$ to $\delta_{ij}$. The irreducibles $V_n\subset H^{\otimes n}$ are the common kernels of the caps. With $F_n$ the corresponding orthogonal projections, we have
\[
 V_1\otimes V_n=V_{n+1}\oplus V_{n-1},\qquad
 d_n=\dim V_n=U_n(N)
\]
for $n\geq1$, where $U_0=1$, $U_1(z)=z$ and $U_{n+1}=zU_n-U_{n-1}$. In particular $V_2$ consists of the traceless matrices under the identification $e_i\otimes e_j\leftrightarrow e_{ij}$. We will use the same letter for a numerical matrix and its tensor.

\begin{prop}\label{dg:sphocc}
The sphere has one copy of each $V_n$, and the Grassmannian has one copy of each $V_{2k}$ and no other irreducibles. The corresponding right vectors are
\[
 F_n e_1^{\otimes n},\qquad F_{2k}J^{\otimes k},
\]
respectively. The new summands at polynomial degree $k$ in the respective generators are $V_k$ and $V_{2k}$.
\end{prop}

\begin{proof}
A word of length $k$ is a coefficient of a tensor power with right vector $e_1^{\otimes k}$ or $J^{\otimes k}$. To find its components in an irreducible $V_n$, apply the intertwiners to $V_n$ on this side of the coefficient. By the noncrossing pairing description these are spanned by successive adjacent caps followed by $F_n$, since any final cup is killed by $F_n$.

On the sphere each cap removes 2 letters. On the Grassmannian a cap inside a copy of $J$ gives $Tr(J)=r$, and a cap joining consecutive copies gives $J^2=J$. Here are the 2 contractions of $J\otimes J$, with the copies of $J$ drawn above and the cap below.
\begin{center}
\begin{tikzpicture}[x=1cm,y=.8cm,thick]
\foreach \x in {0,2,7,9}{
 \draw[FirstInk] (\x,0) arc(180:0:.5);
 \node[FirstInk] at (\x+.5,.86) {$J$};}
\foreach \x in {0,8}{\draw[SecondInk] (\x,0) arc(180:360:.5);}
\foreach \x in {0,1,2,3,7,8,9,10}{\fill (\x,0) circle (1.7pt);}
\draw[->] (3.4,0)--(4.2,0);
\draw[->] (10.4,0)--(11.2,0);
\node[right] at (4.25,0) {$rJ$};
\node[right] at (11.25,0) {$J$};
\end{tikzpicture}
\end{center}
Thus at most one line survives in either case. To see that the proposed vectors are nonzero, pair them with $(e_1+ie_N)^{\otimes n}$. The latter tensor is killed by all caps, and both pairings give $1$. Taking the coefficient on the other side in $V_n$ now gives the entire copy in the indicated degree.
\end{proof}

This proof of the decompositions in \cite{p017,p016} also explains why the rank disappears from the spectrum. For example, the central Laplacian of Cipriani, Franz and Kula \cite{cfk}, normalized to give $1$ on $V_1$, has eigenvalues
\[
 \lambda_n^{group}=N\frac{U_n'(N)}{U_n(N)}.
\]
We simply keep the even subscripts on every Grassmannian. Thus the first positive eigenvalue is $\lambda_2^{group}=2N^2/(N^2-1)$, since $U_2(x)=x^2-1$. To compare with an intrinsic Laplacian having first eigenvalue $1$ we divide by this number. More generally the same observation applies to every central multiplier.

Multiplicity one here is a property of the orbit. To see the difference with the stabilizer quotient, consider $r\geq2$. The stabilizer of $J$ is block diagonal, so the vector
\[
 w=\sum_{a,b\leq r}e_a\otimes e_b\otimes e_b\otimes e_a
\]
is fixed, by summing first over $b$ and then over $a$. Its projection onto $V_4$ is independent of $F_4(J\otimes J)$. Indeed $e_{1221}-e_{1NN1}$ in tensor notation belongs to $V_4$ and pairs to $1$ with $w$ and to $0$ with $J\otimes J$. Thus the quotient has an extra copy. At $r=1$ pass to $1-J$ and permute the coordinates. See \cite{p017,p078} for the quotient problem.

\medskip
\noindent\textbf{The latitude.}
A line through the origin is unchanged on replacing its unit vector by its opposite. Thus on passing from vectors to lines one should replace the latitude $x_1$ by a function of $x_1^2$. For arbitrary rank the corresponding choice is the overlap of the 2 projections, centered and normalized. Write
\[
 c=\frac rN,\qquad D=J-c1,\qquad d=Tr(D^2)=\frac{r(N-r)}N,\qquad
 z=\frac{Tr(Jp)-r^2/N}{d}.
\]
Here $d$ is a squared length, and $d_n$ with a subscript is a dimension. We have $z=1$ at $p=J$. With $\xi_k=F_{2k}D^{\otimes k}=F_{2k}J^{\otimes k}$, put
\[
 Z_k=\frac{\langle u^{\otimes 2k}\xi_k,\xi_k\rangle}{\|\xi_k\|^2}.
\]
In this expression we take the ordinary matrix coefficient, linear in the first variable. In particular $Z_0=1$, $Z_1=z$. The coefficient takes the value $1$ at the identity of $G$.

\begin{prop}\label{dg:sphrec}
We have $Z_k=Q_{k,r}(z)$ with $Q_{k,r}$ a real polynomial of degree $k$, $Q_{k,r}(1)=1$. For $k\geq1$ the recurrence is
\[
 z Q_{k,r}=a_k Q_{k+1,r}+b_k Q_{k,r}+c_k Q_{k-1,r},\qquad
 c_k=\frac{d_{2k-2}}{d_{2k}}a_{k-1},
\]
where $a_0=1$, $a_k>0$, $b_k\geq0$ and $a_k+b_k+c_k=1$.
\end{prop}

\begin{proof}
Apply the fusion rule twice and subtract $V_{2k}$ to obtain
\[
 V_2\otimes V_{2k}=V_{2k+2}\oplus V_{2k}\oplus V_{2k-2}.
\]
The product $z Z_k$ uses $D\otimes\xi_k$ on both sides. By the cap argument its projections give multiples of the corresponding right vectors. Thus the 3 coefficients are the squared lengths of the projections divided by $d\|\xi_k\|^2$. The top projection gives $\xi_{k+1}$, proving strict positivity and hence the polynomial assertion by induction. Schur orthogonality gives $h(Z_j^*Z_k)=\delta_{jk}/d_{2k}$. Moving multiplication by $z=z^*$ to the other side of the scalar product gives the formula for $c_k$.
\end{proof}

On the sphere the right vector $F_ne_1^{\otimes n}$ gives the polynomial $Q_n(x_1)$ of \cite{p016}. Its recurrence has only 2 terms, because tensoring by $V_1$ moves the index up or down. In low degrees
\[
 Q_0=1,\qquad Q_1(x)=x,\qquad Q_2(x)=\frac{Nx^2-1}{N-1}.
\]
At $r=1$ we therefore have $z=Q_2(x_1)$ and $Q_{k,1}(Q_2(x))=Q_{2k}(x)$. This gives the precise change of variable for lines.

\medskip
\noindent\textbf{The rotation Laplacian.}
Consider an ordinary rotation $g_\theta$ in the plane spanned by $e_1,e_N$. We first translate on the right, $u\to ug_\theta$, and then project back onto the orbit algebra $B$. Denote this operator by $T_\theta$. The Haar orthogonal projection $E_B$ extends to a conditional expectation from $C^u(G)$ onto the closure of $B$. Indeed we can apply the result of Chirvasitu \cite{chir} with the opposite coproduct, since $\Delta B\subset Pol(G)\otimes B$ and the squared antipode is the identity. Thus $T_\theta$ is unital and completely positive. All the differentiations below take place on polynomials.

On a copy of $V_{2k}$, right translation rotates its right vector and $E_B$ projects it back onto its line. Consequently $T_\theta$ acts by $Z_k(g_\theta)$, that is, by
\[
 Q_{k,r}\left(1-\frac{\sin^2\theta}{d}\right).
\]
On the sphere we get $Q_n(\cos\theta)$ instead. Let $V$ be the velocity of $g_\theta$ at $0$. Write $\partial_V$ for differentiation along this group of right translations and $D_V:B\to Pol(G)$ for its restriction. By Haar invariance $\partial_V$ is skew-symmetric, so $D_V^*=-E_B\partial_V$ on polynomials. On the Grassmannian the second derivative of the latitude at $0$ is $-2/d$. We therefore put
\[
 L_r=\frac d2 D_V^*D_V
 =-\frac d2\left.\frac{d^2}{d\theta^2}\right|_{\theta=0}T_\theta,
 \qquad \lambda_{k,r}=Q_{k,r}'(1).
\]
This gives $\lambda_{0,r}=0$ and $\lambda_{1,r}=1$, normalizing on $V_2$, the first nonconstant summand. Any real unit directions in the range and kernel of $J$ give the same answer by the overlap formula. On the sphere we have $L=D_V^*D_V$ with $\lambda_n=Q_n'(1)$ as in \cite{p016}, using the intrinsic Laplacian of Das, Franz and Wang \cite{dfw}. For lines the chain rule gives
\[
 \lambda_{k,1}=\frac{Q_{2k}'(1)}{Q_2'(1)},\qquad Q_2'(1)=\frac{2N}{N-1}.
\]
This construction answers the question in \cite{p017} about extending the intrinsic Laplacian to higher ranks. We next compute all its eigenvalues.

\medskip
\noindent\textbf{The middle coefficient.}
The recurrence is determined by $b_k$. To find this number we need the component of $D\otimes\xi_k$ in the middle summand $V_{2k}$. The calculation uses just one cap. Put
\[
 N=2\cosh t,\qquad \beta=\frac{(N-2r)^2}{r(N-r)(N^2-4)}.
\]
Thus $t>0$ and $0\leq \beta<1$. Indeed the numerator is at most $(N-2)^2$ and the product $r(N-r)$ at least $N-1$.

\begin{lem}\label{dg:sphmid}
With this notation the middle coefficient is
\[
 b_k=\beta\tanh(kt)\tanh((k+1)t)
\]
for every $k\geq1$.
\end{lem}

\begin{proof}
Write $C_i$ for the cap on positions $i,i+1$, so $C_i^*$ inserts $\Omega$. We recall the projection recursion, valid for $m\geq2$,
\[
 F_m=P-\frac{d_{m-2}}{d_{m-1}}P C_1^*C_1P,\qquad P=1\otimes F_{m-1}.
\]
Indeed $C_1P$ takes values in $V_{m-2}$. The operator $C_1PC_1^*$ there is scalar by irreducibility, and its trace is $d_{m-1}$ by contracting the first leg. Thus the subtracted term projects onto the orthogonal complement of the kernel of $C_1$ inside the range of $P$.

Take $n=2k$ and let $A:V_2\otimes V_n\to V_n$ be $F_n C_2$ on this space. We claim that
\[
 AA^*=\rho_n 1,\qquad
 \rho_n=N-\frac1N-\frac{d_{n-2}}{d_{n-1}}
       =\frac{d_{n+1}}{N d_{n-1}}.
\]
Indeed, for $v\in V_n$ we project $C_2^*v$ by $F_2\otimes F_n$. The last $n-1$ legs already belong to $V_{n-1}$. Expanding both projections by the recursion, the squared norm is
\[
 N\|v\|^2-\frac1N\|C_1C_2^*v\|^2
 -\frac{d_{n-2}}{d_{n-1}}\|C_3C_2^*v\|^2 .
\]
The mixed term vanishes because contracting both outside pairs contracts the first 2 legs of $v$. Each of the 2 single contractions gives back $v$, proving the claim.

Write $D_1$ for $D$ acting on the first leg. Contracting across the boundary between $D$ and $\xi_k$ gives
\[
 A(D\otimes\xi_k)=F_nD_1\xi_k=w_k\xi_k.
\]
The last proportionality follows from the cap argument. We will show that
\[
 w_1=1-2c,\qquad
 w_k=1-2c+\frac{d_{n-3}}{d_{n-1}}w_{k-1}\quad(k\geq2).
\]
Indeed $D^2=(1-2c)D+c(1-c)1$, giving the first formula. For the second, put $y=D\otimes\xi_{k-1}$, so $\xi_k=F_n y$. Use the projection recursion on this $F_n$. Since $D_1$ commutes with $P$ and $F_nP=F_n$, we get
\[
 F_nD_1\xi_k=(1-2c)\xi_k
 -\frac{d_{n-2}}{d_{n-1}}F_nD_1 C_1^* C_1P y .
\]
To evaluate $C_1P y$, expand $F_{n-1}$ on the last $n-1$ legs. The first term gives zero by $Tr(D)=0$. In the second term the cap on legs $2,3$ gives $D_1\xi_{k-1}$, and the cup followed by the cap on legs $1,2$ leaves it unchanged. The projection on the last $n-2$ legs remains, so
\[
 C_1P y=-\frac{d_{n-3}}{d_{n-2}}F_{n-2}D_1\xi_{k-1}
       =-\frac{d_{n-3}}{d_{n-2}}w_{k-1}\xi_{k-1}.
\]
Finally $D_1C_1^*\xi_{k-1}=y$, proving the recursion.

Since $A^*A/\rho_n$ projects onto the middle summand, its share of the squared norm of $D\otimes\xi_k$ is
\[
 b_k=\frac{w_k^2}{d\rho_{2k}},\qquad
 w_k=(1-2c)\frac{\sum_{j=1}^k d_{2j-1}}{d_{2k-1}}.
\]
Now $d_j=\sinh((j+1)t)/\sinh t$ and $\sum_{j=1}^k d_{2j-1}=d_{k-1}d_k$, by summing the hyperbolic sines. Substitution and $\sinh(2x)=2\sinh x\cosh x$ give the stated formula.
\end{proof}

For example, the first step gives
\[
 b_1=\frac{(N-2r)^2}{(N^2-2)r(N-r)},\qquad
 Q_{2,r}(x)=\frac{x^2-b_1 x-1/(N^2-1)}{1-b_1-1/(N^2-1)} .
\]
At $2r=N$ we see the disappearance of the middle term directly. Replacing $p$ by $1-p$ preserves the invariant law and changes $z$ into $-z$.

\begin{thm}\label{dg:sphgaps}
The normalized intrinsic Laplacian $L_r$ on $Gr^+_{rN}$ has successive gaps
\[
 \lambda_{k+1,r}-\lambda_{k,r}
 =\frac{\coth t\,\tanh((k+1)t)}
 {1-\beta+\beta\cosh^2 t/\cosh^2((k+1)t)}
 \qquad(k\geq0).
\]
They increase strictly with $k$. For every fixed $k\geq1$ the gap decreases strictly as $r$ goes from $1$ to $\lfloor N/2\rfloor$. In particular the second positive eigenvalue determines $r$ up to $r\leftrightarrow N-r$.
\end{thm}

\begin{proof}
Suppress the rank index $r$ and write $g_k=\lambda_{k+1}-\lambda_k$. Differentiating the recurrence at $1$ gives $a_k g_k=1+c_k g_{k-1}$, with the last term omitted at $k=0$. On multiplying by $d_{2k}$ the terms telescope, giving
\[
 d_{2k}a_k g_k=\sum_{j=0}^k d_{2j}=d_k^2.
\]
To find the denominator use $a_k+c_k=1-b_k$, with $b_0=c_0=0$. Thus
\[
 d_{2k}a_k=\sum_{j=0}^k(-1)^{k-j}d_{2j}(1-b_j).
\]
The unweighted alternating sum of dimensions is $d_{2k+1}/N$ by the dimension recursion. For the other sum use
\[
 d_{2j}\big(1-\tanh(jt)\tanh((j+1)t)\big)
 =\coth t\big(\tanh(jt)+\tanh((j+1)t)\big).
\]
Only the last hyperbolic tangent survives, and we get
\[
 d_{2k}a_k=(1-\beta)\frac{d_{2k+1}}{N}+\beta\coth t\,\tanh((k+1)t).
\]
Dividing $d_k^2$ by this expression proves the formula. Its numerator increases with $k$ and its denominator decreases or stays constant. For $k\geq1$ the denominator decreases strictly with $\beta$, and $\beta$ decreases strictly with $r$ up to the middle rank.
\end{proof}

Already in dimension $4$ we can hear the difference. Normalize both operators to give $1$ on $V_2$. The formulas above give the following comparison.
\begin{center}
\begin{tabular}{|l|c|c|}
\hline
\textcolor{FirstInk}{Eigenvalue on $V_4$}&\textcolor{FirstInk}{$r=1$}&\textcolor{FirstInk}{$r=2$}\\\hline
Central Laplacian&$435/209$&$435/209$\\\hline
Intrinsic Laplacian&$25/11$&$15/7$\\\hline
\end{tabular}
\end{center}
In either column the multiplicity is $d_4=209$.

For a larger example take $N=8$. Here we can see the symmetry about the middle rank. With $b_1$ as above the second positive eigenvalue is
\[
 \lambda_{2,r}=Q_{2,r}'(1)=\frac{2-b_1}{1-b_1-1/63}.
\]
The following picture compares it with the eigenvalue $1575/781$ of the normalized central Laplacian on the same space $V_4$.
\begin{center}
\begin{tikzpicture}[x=1.28cm,y=.24cm,font=\small,>=Latex]
\foreach \y/\a in {0/2.00,4/2.04,8/2.08,12/2.12}{
 \draw[black!14] (0,\y)--(7.5,\y);
 \node[left] at (0,\y) {$\a$};}
\draw[->] (0,0)--(0,14.4) node[above] {$\lambda$};
\draw[->] (0,0)--(7.75,0) node[right] {$r$};
\draw[SecondInk,dashed,thick] (.6,1.66453)--(7.42,1.66453) node[right] {central};
\draw[FirstInk!65,thick] (1,12.72727)--(2,5.53191)--(3,3.67893)--(4,3.22581)--(5,3.67893)--(6,5.53191)--(7,12.72727);
\foreach \x/\y in {1/12.72727,2/5.53191,3/3.67893,4/3.22581,5/3.67893,6/5.53191,7/12.72727}{
 \node[below] at (\x,0) {$\x$};
 \fill[FirstInk] (\x,\y) circle (2.1pt);
 \node[fill=SecondInk,inner sep=1.65pt] at (\x,1.66453) {};}
\node[FirstInk,right] at (7.42,12.72727) {intrinsic};
\end{tikzpicture}
\end{center}
For example, the values for ranks $1,2,3,4$ are $117/55$, $483/235$, $609/299$ and $63/31$. In particular the last $2$ are already quite close.

\medskip
\noindent\textbf{Why intrinsic?}
We finish with a characterization which does not mention rotations. Work in the closure of $B$ in the full function algebra of $G$, so that evaluation at the base point is available. The following argument extends the latitude method of Das, Franz and Wang \cite{dfw} from spheres to Grassmannians.

The variable $z$ ranges over an interval which we can read off from the ordinary Grassmannian. Writing $m=\min(r,N-r)$, we have
\[
 I=[1-m/d,1]=\left[-\frac{\min(r,N-r)}{\max(r,N-r)},1\right].
\]
Indeed $0\leq p_{ii}\leq1$ and $\sum_i p_{ii}=r$ give $r-m\leq Tr(Jp)\leq r$, and hence the indicated spectral bounds. Rotating simultaneously in $m$ disjoint planes joining the 2 blocks gives $z=1-m\sin^2\theta/d$, filling the entire interval.

We call a semigroup $(P_s)_{s\geq0}$ Markov when $P_0=id$ and the maps are unital and positive. Strong continuity means that $s\to P_s f$ is norm continuous for each $f$ in the closure of $B$. In the equivariant case here complete positivity will follow automatically.

\begin{thm}\label{dg:sphmax}
The strongly continuous equivariant Markov semigroups on the full orbit model of $Gr^+_{rN}$ correspond bijectively to finite positive measures $\mu$ on $I$. On $V_{2k}$ the multiplier at time $s$ is $e^{-s\lambda_k}$ with
\[
 \lambda_k=\int_I \frac{1-Q_{k,r}(x)}{1-x}\,d\mu(x),
\]
where the value at $1$ is $Q_{k,r}'(1)$. Among these semigroups with $\lambda_1=1$, the one with Laplacian $L_r$ uniquely maximizes $\lambda_k$ for each fixed $k\geq2$.
\end{thm}

\begin{proof}
Every equivariant unital positive map preserves the polynomial algebra and acts by scalars on the summands, by multiplicity one. Its composition with the counit on the functions of $z$ gives a probability measure $\nu$ on $I$. Evaluating on $Z_k$ shows that the scalars are $\int_I Q_{k,r}\,d\nu$. Conversely, each point of $I$ gives such a map, by translating by the corresponding simultaneous rotation and projecting. Taking mixtures realizes every $\nu$, even by completely positive maps.

For a continuous semigroup starting at the identity, the real scalar multipliers have the form $e^{-s\lambda_k}$. With $\nu_s$ the corresponding probabilities, the measures
\[
 d\mu_s(x)=\frac{1-x}{s}\,d\nu_s(x)
\]
have masses $(1-e^{-s\lambda_1})/s$ tending to $\lambda_1$. Taking a weak limit along a sequence $s\to0$ gives the formula in the statement, since integrating the indicated polynomial against $\mu_s$ gives $(1-e^{-s\lambda_k})/s$. The integrands have successive degrees $0,1,2,\ldots$ for $k\geq1$, so $\mu$ is unique by polynomial approximation.

Conversely, given $\mu$, put $y_n(x)=\min(x,1-1/\sqrt n)$. For $n$ sufficiently large we obtain a probability measure on $I$ by putting
\[
 \nu^{(n)}=\delta_1+\frac1n\int_I
          \frac{\delta_{y_n(x)}-\delta_1}{1-y_n(x)}\,d\mu(x).
\]
Indeed we have moved mass at most $\mu(I)/\sqrt n$ away from $1$. For each fixed $k$ the corresponding multiplier is $1-\lambda_k/n+o(1/n)$ by uniform continuity of the integrand in the statement. Taking $\lfloor ns\rfloor$ iterations gives the desired limits on each summand, hence unital completely positive maps by contractivity and polynomial density. The semigroup law and continuity follow first on polynomials and then by the same approximation.

Finally $\lambda_1=1$ makes $\mu$ a probability measure. For $k=2$ the recurrence gives
\[
 \frac{1-Q_{2,r}(x)}{1-x}=\frac{1+x-b_1}{a_1}.
\]
This is strictly increasing, so its integral is maximal exactly for $\mu=\delta_1$. How can we see that the same measure works in every higher degree?

Return to the simultaneous rotations, denoted now by $h_\theta$, and put $x=1-(m/d)\sin^2\theta$. Restricting the matrix coefficient to this circle gives
\[
 Q_{k,r}(x)=\frac{\langle h_\theta^{\otimes 2k}\xi_k,\xi_k\rangle}{\|\xi_k\|^2}
       =\sum_{j=0}^k p_j\cos(2j\theta),\qquad p_j\geq0,\qquad \sum_{j=0}^k p_j=1.
\]
Indeed, decompose the unit vector $\xi_k/\|\xi_k\|$ according to the characters of the circle. The Fourier coefficients are the squared lengths of the components. Since the function is a polynomial of degree $k$ in $\cos(2\theta)$, only even frequencies occur, opposite frequencies have equal coefficients and $p_k>0$.

For $x<1$ we therefore have
\[
 \frac{1-Q_{k,r}(x)}{1-x}
 =\frac{2d}{m}\sum_{j=1}^k p_j
     \left(\frac{\sin(j\theta)}{\sin\theta}\right)^2
 <\frac{2d}{m}\sum_{j=1}^k p_j j^2=Q_{k,r}'(1).
\]
Indeed the sine quotient is a sum of $j$ unit complex numbers in geometric progression with ratio $e^{2i\theta}\ne1$. Its modulus is strictly less than $j$ for $j\geq2$, in particular for $j=k$. The last equality follows by letting $\theta\to0$. Thus equality after integration forces $\mu=\delta_1$, which gives precisely the Laplacian $L_r$.
\end{proof}

\section{Rectangular matrices}\label{dg:rect}

What becomes of the geometry of the sphere if we let the vector have several columns? At first sight we should simply get a frame. There is a second possibility. We can let a group act on the right as well, so that the initial space of the matrix moves along with the range.

The rectangular spaces of partial isometries and the map from the product of the $2$ groups were introduced in \cite{liber}. We use the polynomial orbit model of \cite{p078}, writing $r$ for the rank. Start with the $M\times N$ matrix $J$ having ones in the first $r$ diagonal positions and zeroes elsewhere, with $1\leq r\leq\min(M,N)$. We put
\[
 T=aJb^*,\qquad T_{ij}=\sum_{s\leq r}a_{is}\otimes b_{js}^*,
 \qquad B=\mathbb C\langle T_{ij},T_{ij}^*\rangle.
\]
Here $a,b$ are the fundamental matrices of the same series of groups in sizes $M,N$, and $B$ is taken inside the polynomial algebra of their product. For the affine normalization we would divide $T$ by $\sqrt r$. We keep $T$ itself in order to have projections
\[
 P=TT^*=aJJ^*a^*,\qquad Q=T^*T=bJ^*Jb^*.
\]
For the classical groups $O,U$ we get the real and complex partial isometries of rank $r$. For $O^+,U^+$ we work throughout with the orbit algebra, since the partial isometry and rank equations alone need not present this algebra.

\medskip
\noindent\textbf{The cost of a rotation.}
There are already $2$ natural metrics in the classical case. We can measure the velocity of the matrix, or ask for the least expensive pair of rotations producing this velocity. For this comparison in the geometry of finite rank partial isometries see Andruchow and Corach \cite{rectac}. Let us make the calculation in our sizes, using the real scalar product $Re\,Tr(ZY^*)$ on all matrix spaces, including the Lie algebras.

\begin{prop}\label{rect:cost}
At $J$ the velocities and their squared lengths for the ambient and quotient metrics are given by
\[
 Z=\begin{pmatrix}A&C\\ B_0&0\end{pmatrix},\quad A^*=-A,\qquad
 \begin{array}{ll}
 g_a(Z,Z)=\|A\|^2+\|B_0\|^2+\|C\|^2,\\
 g_q(Z,Z)=\frac12\|A\|^2+2\|B_0\|^2+2\|C\|^2,
 \end{array}
\]
where the norms are Hilbert-Schmidt norms. The block $A$ describes motion with both projections fixed.
\end{prop}

\begin{proof}
Differentiate $e^{tR}Je^{-tS}$, with $R,S$ skew-adjoint. We get
\[
 RJ-JS=\begin{pmatrix}R_{11}-S_{11}&-S_{12}\\R_{21}&0\end{pmatrix}
\]
in blocks of sizes $r,M-r$ and $r,N-r$. All the indicated velocities occur, by transitivity and the displayed formula. The off-diagonal blocks of $R,S$ cost twice their squared norms because they come in pairs. Set the unused diagonal blocks equal to zero. For the remaining blocks we must minimize $\|R_{11}\|^2+\|S_{11}\|^2$ subject to $R_{11}-S_{11}=A$. The minimum is attained at $A/2,-A/2$. Finally the derivatives of $P,Q$ at $J$ are respectively
\[
 \begin{pmatrix}0&B_0^*\\ B_0&0\end{pmatrix},
 \qquad \begin{pmatrix}0&C\\ C^*&0\end{pmatrix}.
\]
Thus $A$ is precisely the freedom left after prescribing the motion of the $2$ subspaces.
\end{proof}

In the real case the following picture summarizes the $3$ possible motions. The horizontal arrow is the restriction of $T$ to its initial space. The block $A$ changes the isometry on this arrow.
\begin{center}
\begin{tikzpicture}[>=Latex,thick,font=\small]
\foreach \x/\y/\a/\b/\c/\cl in {0/0/Q/N/C^*/FirstInk,8/0/P/M/B_0/SecondInk}{
 \begin{scope}[xshift=\x cm]
 \draw[black!40] (0,0) ellipse (2.04 and 1.21);
 \draw[\cl,fill=\cl!9] (-1.6,-.46)--(.72,-.46)--(1.6,.46)--(-.72,.46)--cycle;
 \node[\cl] at (0,0) {$Im(\a)$};
 \node at (0,-.87) {$\mathbb R^{\b}$};
 \draw[\cl,->] (.47,.02)--(.96,.94) node[above] {$\c$};
 \end{scope}}
\draw[->,ThirdInk] (2.16,0)--node[above] {$T$} (5.84,0);
\draw[ThirdInk,->] (4,-.54) arc (0:300:.33 and .16);
\node[ThirdInk,right] at (4.02,-.56) {$A$};
\end{tikzpicture}
\end{center}
The other $2$ blocks move the initial space and the range. More precisely the velocity of the initial space as a graph is $C^*$, and that of the range is $B_0$.

Denote by $C_M,C_N$ the positive Casimir operators of the left and right actions, obtained by taking minus the sums of squares in orthonormal Lie algebra bases. At fixed $P,Q$ we have the isometries between $2$ fixed spaces of dimension $r$. Choosing bases identifies this fiber with $O_r$ or $U_r$. Its positive Laplacian $V$ for the Hilbert-Schmidt metric is independent of the choices, by left and right invariance.

\begin{prop}\label{rect:angular}
The positive Laplacians of the $2$ metrics satisfy
\[
 L_q=C_M+C_N,\qquad L_a=2(C_M+C_N)-3V.
\]
In particular $L_aT_{ij}=(\dim_{\mathbb R}X_r/r)T_{ij}$, where $X_r$ denotes the classical orbit with its unscaled matrix coordinates.
\end{prop}

\begin{proof}
Compare the inverse metrics, or equivalently the quadratic forms on differentials given by sums of squares of directional derivatives. At $J$ the sum of the $2$ Casimir operators has weights $2,1/2,1/2$ on the $3$ blocks $A,B_0,C$, by the least norm lift just computed. Indeed the lift perpendicular to the kernel maps isometrically onto the tangent space for $g_q$. The vertical operator has weights $1,0,0$. This gives the stated identities at order $2$, first at $J$ and then everywhere by invariance.

All operators involved kill constants and are symmetric for invariant probability. For $V$ this follows by first integrating on the fibers, then on the pair of Grassmannians, since this gives an invariant probability. Hence each difference is a symmetric real vector field. Such a field vanishes, by integrating its product rule and using symmetry.

On the coordinates the Casimir operator of size $d$ acts by $c_d=(d-1)/2$ for $O_d$, and by $c_d=d$ for $U_d$. Indeed in the real case take $(E_{st}-E_{ts})/\sqrt2$ for $s<t$. In the complex case add $i(E_{st}+E_{ts})/\sqrt2$ for $s<t$ and $iE_{ss}$ for all $s$. The sum of the negative squares is $c_d1_d$. The same calculation in the fiber gives $VT_{ij}=c_rT_{ij}$, since in fixed frames the coordinates depend linearly on the fiber matrix. Thus the eigenvalue is $2(c_M+c_N)-3c_r$. The block dimensions in Proposition~\ref{rect:cost} give
\[
 \dim_{\mathbb R}X_r=
 \begin{cases}
 r(M+N-2r)+r(r-1)/2 &\text{over }\mathbb R,\\
 2r(M+N-2r)+r^2 &\text{over }\mathbb C,
 \end{cases}
\]
which proves the formula.
\end{proof}

For a real unit column with $M\geq2$ we have $L_a=(M-1)L$ in our spherical normalization. For a complex unit column the vertical circle contributes, and we get $L_a=(2M-1)L$. When $M=N=r$ the whole motion is vertical. The formula then reads $L_a=4V-3V=V$.

\medskip
\noindent\textbf{How many jets do we need?}
We now pass to the free groups. For the moment forget the choice of a Laplacian and ask for all equivariant linear operators whose value at $J$ needs only finitely many derivatives. We use the ordinary powers of the ideal of the point. The following observation works for any group grading and will let us treat all orders at once.

\begin{lem}\label{rect:prefix}
Let a unital $*$-algebra $B$ be graded by a group $\Gamma$, let $\varepsilon$ be a $*$-character, and put $I=\ker\varepsilon$ and
\[
 H=\{g\in\Gamma\mid \varepsilon(B_g)\ne0\}.
\]
Suppose $D$ preserves the grading and $\psi=\varepsilon D$ vanishes on $I^{d+1}$ for some $d\geq0$. If $\psi(x_1\ldots x_m)\ne0$ for homogeneous elements $x_i$, then the degree $v$ of every initial segment satisfies $vHv^{-1}\subset H$.
\end{lem}

\begin{proof}
The set $H$ is a subgroup by multiplication and involution. Since $D$ preserves the grading, the degree $w$ of the whole word lies in $H$. Cut the word into $xy$ at the indicated place, with $x$ of degree $v$. For $h\in H$ choose $z\in B_h$ with $\varepsilon(z)=1$. What happens if we put $n$ copies of $z$ at the cut? For integers $n\geq0$ we have
\[
 \psi(xz^ny)=\sum_{j=0}^d \binom{n}{j}\psi\big(x(z-1)^jy\big).
\]
This is a polynomial in $n$, nonzero at $0$. On the other hand the new degree is $vh^nv^{-1}w$. If $vhv^{-1}\notin H$, the integers $n$ for which $vh^nv^{-1}\in H$ form a proper subgroup of $\mathbb Z$. Our polynomial would vanish at infinitely many positive integers. This proves the assertion.
\end{proof}

Take $\varepsilon(T_{ij})=J_{ij}$, and the product coaction
\[
 \delta(T_{ij})=\sum_{kl}a_{ik}\otimes b_{jl}^*\otimes T_{kl}.
\]
In the complex case the substitution $T\to zT$ for $z\in\mathbb T$ is given by left scalar multiplication in the first group. Write $\partial$ for the degree operator, so that $\partial f=nf$ when $f(zT)=z^nf(T)$. Equivalently $\partial$ counts the entries of $T$ minus their adjoints in each word.

\begin{thm}\label{rect:jet}
For the product action on the free rectangular orbit let $D:B\to B$ be an equivariant linear operator. Let $I=\ker\varepsilon$ for evaluation at $J$. The condition $(\varepsilon D)(I^{d+1})=0$ gives precisely the following operators, for every integer $d\geq0$.
\begin{enumerate}
\item For $O_M^+\times O_N^+$ we have the scalar multiples of the identity.
\item For $U_M^+\times U_N^+$ we have the operators $p(\partial)$ with $p$ a polynomial of degree at most $d$.
\end{enumerate}
These conclusions hold for every $1\leq r\leq\min(M,N)$.
\end{thm}

\begin{proof}
Set $\psi=\varepsilon D$. By equivariance, inside the polynomial algebra of the product we have
\[
 Df=(id\otimes\psi)\delta(f),
\]
since $(id\otimes\varepsilon)\delta(f)=f$. We only have to find $\psi$.

Put $a,b$ diagonal as in \cite{p078}. We obtain a grading by the product of $2$ groups, with respective generators $g_1,\ldots,g_M$ and $h_1,\ldots,h_N$. In the real case each group is a free product of groups of order $2$, and in the complex case each is a free group. The degree of $T_{ij}$ and the subgroup in Lemma~\ref{rect:prefix} are
\[
 v_{ij}=(g_i,h_j^{-1}),\qquad H=\langle v_{ss}\mid 1\leq s\leq r\rangle.
\]
Indeed the homogeneous words span, and the only words surviving evaluation use the first $r$ diagonal entries and their adjoints. Equivariance implies preservation of the grading.

This subgroup is the graph of the isomorphism $g_s\to h_s^{-1}$ between the groups on the selected generators. For any entry outside the first $r$ diagonal positions and for either sign we have
\[
 v_{ij}^{\pm1}v_{11}v_{ij}^{\mp1}\notin H.
\]
To see this, conjugate the first letter by the $i$-th and $j$-th letters on the respective sides, using $h_s^{-1}$ as the alphabet on the second side. Conjugation by the first letter leaves it unchanged. Every other letter gives a reduced word of length $3$ displaying that letter. Hence both letters must be selected and must agree for the pair to belong to the graph.

Consider the first occurrence of such an outside entry or its adjoint in a word. The degree up to the preceding position is in $H$, so the degree up to this position violates Lemma~\ref{rect:prefix}. Consequently $\psi$ kills the entire $2$-sided $*$-ideal generated by the outside entries.

We can go further. Simultaneous conjugation in the first $r$ positions by a classical orthogonal matrix fixes $J$. Hence $\psi$ is invariant under it, since $D$ commutes with the action. In particular $\psi$ kills all translates of the preceding ideal. In positions $s,t\leq r$, $s\ne t$, conjugate by
\[
 \frac1{\sqrt2}\begin{pmatrix}1&1\\1&-1\end{pmatrix}.
\]
The translated off-diagonal entry equals $(T_{ss}-T_{tt})/2$ modulo the outside entries. It follows that $\psi$ factors through the quotient where $T=zJ$ with a single generator $z$. The trace identities $Tr(TT^*)=Tr(T^*T)=r$ give $zz^*=z^*z=1$. Conversely all scalar phases occur in the complex case, and both signs in the real case, by classical evaluation.

For real entries the ideal at $1$ in the algebra of the $2$ signs is generated by the projection $(1-z)/2$, so it equals every positive power of itself. Thus $\psi$ is a multiple of evaluation at $1$. For complex entries the quotient is $\mathbb C[z,z^{-1}]$, with ideal $(z-1)$ at $1$. Modulo its $(d+1)$-st power we have
\[
 z^n=\sum_{j=0}^d \binom{n}{j}(z-1)^j,\qquad n\in\mathbb Z,
\]
including negative powers by truncated inversion. Therefore the functional on $z^n$ is a polynomial $p(n)$ of degree at most $d$. For a homogeneous $f$ of circle degree $n$ we have $\psi(f)=p(n)\varepsilon(f)$. Since $\delta$ preserves the circle degree in the last leg, this gives $D=p(\partial)$. Conversely these operators commute with the coaction and their values at $J$ factor through the indicated jets on the circle, by ordinary differentiation.
\end{proof}

In the full square case we have the group itself with left and right translations. For the obstruction to bi-invariant quantum Brownian motion on the free orthogonal group in even dimension see Das and Goswami \cite{rectdg}. For central Gaussian generating functionals Franz, Freslon and Skalski \cite{rectffs} obtain the vanishing result on $O_N^+$ and the reduction to the scalar circle on $U_N^+$. The proof above uses neither positivity nor an order bound fixed in advance.

For one column the second group contributes just a sign or a phase, already realized by scalar matrices in the first group. Thus on the free real sphere an equivariant operator vanishing on constants and nonzero on the coordinates cannot be evaluated at the pole from any fixed finite jet. In the complex case $\partial^2$ survives, but it kills every $T_{ij}T_{kl}^*$. We can see in this example why it is important to specify the meaning of differential order.

\medskip
\noindent\textbf{The harmonics of a rectangle.}
Let us now compute the spectral decomposition in the free real case. We can still use the $2$ Casimir operators separately, taking the central operators of Section~\ref{dg:sphere} on the $2$ factors. The question is how often a given pair of harmonics occurs, and in what degree of the coordinates it first appears.

Take $M,N\geq2$. Write $V_k^D$ for the $k$-th irreducible of $O_D^+$, realized in $(\mathbb C^D)^{\otimes k}$ as the common kernel of the adjacent contractions. Denote the orthogonal projection onto it by $F_k^D$. We use the description by noncrossing pairings as in Section~\ref{dg:sphere}. Here is a useful elementary fact about this projection.

\begin{lem}\label{rect:inject}
If $1\leq r<D$, the restriction of $F_k^D$ to $(\mathbb C^r)^{\otimes k}$ is injective for every $k$, using the first $r$ basis vectors.
\end{lem}

\begin{proof}
Read tensors as words in $Z_1,\ldots,Z_D$. The kernel is the sum of the images of the adjoints of the adjacent contractions, hence the degree $k$ part of the ideal generated by $\sum_i Z_i^2$ in the free algebra. This ideal has zero intersection with the algebra on the first $r$ letters. Indeed keep these letters as $Z_i1_2$ over their own free algebra and put
\[
 Z_{r+1}=\begin{pmatrix}0&-\sum_{i\leq r}Z_i^2\\1&0\end{pmatrix},
 \qquad Z_j=0\quad(j>r+1).
\]
This substitution kills the sum of squares and is faithful on the first $r$ letters. Here we are testing a linear dependence of tensors, so no involution is required.
\end{proof}

For $n,t\geq0$ let $b(n,t)$ denote the number of ways to pair points on a line without crossings, leaving $t$ points free to go through to the opposite line. No pair can enclose a free point. We have
\[
 b(n,t)=\binom{n}{(n-t)/2}-\binom{n}{(n-t)/2-1},
\]
with a binomial coefficient zero for a nonintegral or out of range lower index. Indeed opening a pair or starting a through string is a step up, and closing a pair is a step down. We count walks from $0$ to $t$ staying above or on the axis. Reflection up to the first visit to $-1$ gives the subtracted term. Write $c_j=b(2j,0)$ for the Catalan numbers.

\begin{thm}\label{rect:pw}
For $O_M^+\times O_N^+$ the multiplicity of $V_k^M\otimes V_l^N$ in the rank $r$ orbit vanishes for $k+l$ odd. For $k+l$ even we have
\begin{center}
\begin{tabular}{|l|c|c|}
\hline
\textcolor{FirstInk}{Rank}&\textcolor{FirstInk}{Multiplicity}&\textcolor{FirstInk}{Word degree}\\\hline
$r=1$ & $1$ & $\max(k,l)$\\\hline
$2\leq r<\min(M,N)$ & $c_{(k+l)/2}$ & $k+l-t$ with $b(k,t)b(l,t)$ copies\\\hline
$r=M<N$ & $b(l,k)$ & $l$\\\hline
$r=N<M$ & $b(k,l)$ & $k$\\\hline
$r=M=N$ & $\delta_{kl}$ & $k$\\\hline
\end{tabular}
\end{center}
Here the degree refers to the successive quotients of the filtration by word length in the $T_{ij}$. In the second line $0\leq t\leq\min(k,l)$.
\end{thm}

\begin{proof}
Consider a noncrossing pairing $\pi$ between and within $2$ lines of $k,l$ points. Let $z_\pi$ be the tensor obtained by giving each pair an independent label from $1,\ldots,r$ and summing the corresponding basis tensors, in the order of the $2$ lines, both read from left to right. We claim that the multiplicity up to degree $n$ is the dimension of the span of
\[
 (F_k^M\otimes F_l^N)z_\pi,\qquad k+l-t\leq n,
\]
where $t$ counts the through strings of $\pi$.

Indeed a word of length $m$ is a coefficient of $a^{\otimes m}\otimes b^{\otimes m}$, with arbitrary row indices and with column vector
\[
 \sum_{s_1,\ldots,s_m\leq r}
 e_{s_1}\otimes\ldots\otimes e_{s_m}\otimes
 e_{s_1}\otimes\ldots\otimes e_{s_m}.
\]
By Peter-Weyl the multiplicity is the dimension of the space of column vectors obtained by applying all intertwiners into the desired irreducible, for $m\leq n$. To see this, choose a decomposition into irreducibles. For each copy the rows can be chosen independently, and copies of the same irreducible contribute the span of their projected columns.

Apply a pairing from $m$ to $k$ above the $m$ vertical strings and another from $m$ to $l$ below, then project on the outer lines. A pair within an outer line of either original diagram would be killed by the projection, by taking an innermost such pair. Thus each outer point uses a distinct position of the middle line on its side. At least $k+l-m$ positions are used on both sides, giving at least that many through strings. The remaining paths connect the other outer points in pairs. Each closed loop gives a factor $r$, and all labels along a path agree. This gives exactly the vectors in our claim, up to scalar factors.

Conversely, given $\pi$, extend each through string to a middle position. In each gap between through strings, including the end gaps, place on the middle line first a copy of the upper points in the gap and then a copy of the lower ones. Connect each point to its copy. Draw the upper pairs on the lower side of their copies and the lower pairs on the upper side of theirs. This gives $2$ noncrossing diagrams with $k+l-t$ middle positions and recovers $\pi$. For example, with $k=l=3$ and $t=1$ we can use $5$ positions as follows.
\begin{center}
\begin{tikzpicture}[x=.79cm,y=.75cm,line width=.9pt]
\foreach \x in {0,1,2,3,4}{
 \fill (\x,0) circle(1.7pt);}
\foreach \x in {0,1,2}{
 \draw[FirstInk] (\x,1.05)--(\x,0);
 \fill[FirstInk] (\x,1.05) circle(1.7pt);}
\foreach \x in {2,3,4}{
 \draw[SecondInk] (\x,0)--(\x,-1.05);
 \fill[SecondInk] (\x,-1.05) circle(1.7pt);}
\draw[SecondInk] (0,0) arc(180:360:.5);
\draw[FirstInk] (3,0) arc(180:0:.5);
\node at (5.6,0) {$\longrightarrow$};
\draw[FirstInk] (7,1.05) arc(180:360:.5);
\draw[SecondInk] (8,-1.05) arc(180:0:.5);
\draw (9,1.05)--(7,-1.05);
\foreach \x in {7,8,9}{
 \fill[FirstInk] (\x,1.05) circle(1.7pt);
 \fill[SecondInk] (\x,-1.05) circle(1.7pt);}
\end{tikzpicture}
\end{center}
This proves the claim. It remains to count independent vectors.

For $r\geq2$ the unprojected $z_\pi$ are independent. Read around the rectangle, reversing the lower line, restrict each label to $1,2$ and interchange $1,2$ at the even positions. Each pair joins an odd to an even position, so now its labels are opposite. The lexicographically first word for each diagram opens every pair with $1$ and closes it with $2$. This word recovers the noncrossing pairing, and distinct first words give independence.

When $r<\min(M,N)$ both projections are injective on the selected tensors by Lemma~\ref{rect:inject}. For $r\geq2$ we therefore get all $c_{(k+l)/2}$ diagrams, with $b(k,t)b(l,t)$ of them having $t$ through strings. For $r=1$ all tensors agree and the first occurrence uses the largest possible $t$.

If $r=M<N$, only the diagrams with all $k$ upper points going through survive. They remain independent. Indeed $F_k^M$ is an intertwiner, hence is the identity plus a combination of nonidentity pairing diagrams. The coefficient of the identity is $1$ since every other diagram kills $V_k^M$. Thus the correction terms have an upper pair, and cannot cancel any of our original diagrams, by the independence just proved. On the other side Lemma~\ref{rect:inject} applies. This gives $b(l,k)$ diagrams in degree $l$. Exchange the lines for $r=N<M$. When $r=M=N$, both sides must go through, leaving the identity diagram for $k=l$. Its projection represents the identity on $V_k^M$, completing the proof.
\end{proof}

For example, at $2\leq r<\min(M,N)$ the pair $(2,2)$ occurs once in degree $2$ and again in degree $4$. They can be obtained by projecting $T_{ij}T_{kl}$ and $P_{ik}Q_{jl}$ onto this type, and removing the degree $2$ component in the second case. In particular the word degree operator distinguishes copies which neither of the $2$ central operators can separate. Indeed with the character polynomials $U_j$ and the normalization of Section~\ref{dg:sphere}, the sum of the central Laplacians has eigenvalue
\[
 M\frac{U_k'(M)}{U_k(M)}+N\frac{U_l'(N)}{U_l(N)}
\]
on every copy in the table. These operators preserve the orbit since they act by scalars on each product type. Theorem~\ref{rect:jet} shows that their sum has no finite order in the ordinary jets at $J$.

In particular, at fixed sizes, all ranks $2\leq r<\min(M,N)$ have the same joint spectrum with multiplicities for the $2$ central Laplacians and the word degree operator. Yet even the spaces of $*$-characters can have different dimensions. A character gives a real partial isometry of rank $r$, and conversely every such matrix occurs by evaluating $a,b$ at classical points. For $M=N=5$, Proposition~\ref{rect:angular} gives the following dimensions.
\begin{center}
\begin{tabular}{|l|c|c|c|}
\hline
\textcolor{FirstInk}{Rank $r$}&\textcolor{FirstInk}{$2$}&\textcolor{FirstInk}{$3$}&\textcolor{FirstInk}{$4$}\\\hline
$\dim_{\mathbb R}X_r$&$13$&$15$&$14$\\\hline
\end{tabular}
\end{center}
Thus we have $3$ different geometries with the same spectral data. In fact a $*$-isomorphism of the polynomial algebras would induce a polynomial bijection of these classical manifolds with polynomial inverse.

There is also a geometric distinction at $(0,4)$. Here we get $2$ copies in degree $4$ fixed by the first group. The entries of $Q$ generate the free Grassmannian and give just one copy, from the pairing $(12)(34)$. The other pairing $(14)(23)$ gives the nested element of \cite{p017}, now realized directly on the rectangle by
\[
 \sum_{ik}T_{ia}T_{kb}T_{kc}T_{id}
 =\sum_{s,t\leq r}b_{as}b_{bt}b_{ct}b_{ds}.
\]
Thus forgetting the range by taking all fixed polynomials under the first group gives strictly more functions than recording the initial projection.

\medskip
\noindent\textbf{Coloring the rectangle.}
For $U_D^+$ with $D\geq2$ use the irreducibles $V_\alpha^D$ of \cite{rectu}, indexed by words in $+,-$. Take the tensor product of the fundamental matrix and its conjugate as prescribed by the word. Inside this tensor product we take the common kernel of the adjacent contractions at opposite signs. This gives $V_\alpha^D$. The empty word gives the trivial representation.

\begin{prop}\label{rect:colored}
For the rank $r$ orbit of $U_M^+\times U_N^+$, $M,N\geq2$, the multiplicity of $V_\alpha^M\otimes V_\beta^N$ is given by the following rule.
\begin{enumerate}
\item Write $\alpha$ above and $\beta$ below, both from left to right. Draw all noncrossing pairings joining opposite signs, including on the through strings. Forbid pairs within the upper line if $r=M$, and within the lower line if $r=N$.
\item For $r\geq2$ count one copy per diagram, in degree $|\alpha|+|\beta|-t$ for $t$ through strings. For $r=1$ count just one copy in the least degree obtained, if there is any diagram.
\end{enumerate}
The filtration here uses the entries of $T$ and their adjoints.
\end{prop}

\begin{proof}
A word of signs $e$ in the entries of $T$ and their adjoints uses the word $e$ for $a$ and the word with every sign switched for $b$. Each vertical middle string therefore switches signs. A cap on either side also switches signs, whereas a strand going through a single intertwiner preserves them. Each path between outer points uses one more middle string than caps, so its ends have opposite signs.

Conversely, in the construction of the middle positions in Theorem~\ref{rect:pw}, copy the upper signs and switch the lower signs to form $e$. On a through string these prescriptions agree. Thus every indicated diagram occurs in the stated degree. The colored harmonic space contains the ordinary orthogonal harmonic space since we impose fewer contractions, so Lemma~\ref{rect:inject} still applies. On a full side the projection again adds only terms having a pair on that side. This proves independence for $r\geq2$ by the same first word argument. At $r=1$ every diagram before projection gives the same tensor with all labels $1$, and both projections are injective on the selected spaces.
\end{proof}

For example, take $\alpha=(+,-)$ and $\beta=(-,+)$. At $2\leq r<\min(M,N)$ we have both the pairing with $0$ through strings and the one with $2$ through strings. Taking $\alpha=(+,+)$ and $\beta=(-,-)$ allows only the $2$ through strings. At rank $1$ both examples give just one copy in degree $2$.

Thus in the complex case as well, at $M=N=5$ the ranks $2,3,4$ give the same multiplicities for each product type in each degree. This time the dimensions of the character manifolds are $28,33,32$. In both cases the ordinary dimension takes its largest value at the middle of our $3$ ranks. We can distinguish the orbits even if we only ask for a homeomorphism of their character spaces, by invariance of dimension.

\medskip
\noindent\textbf{Recovering the rank.}
We can recover the rank from the eigenvalues on just $2$ specified spaces. Use the rotation of Section~\ref{dg:sphere} on the first factor. More precisely, for $r<M$ rotate $e_1$ towards $e_M$ through an angle $\theta$, writing $g_\theta$ for this rotation. Make the substitution $a\to ag_\theta$ leaving $b$ unchanged, then project orthogonally back onto $B$ for the product Haar scalar product. Denote the resulting map by $S_\theta$.

\begin{prop}\label{rect:recover}
For both free series, $M,N\geq2$ and $r<M$, the positive equivariant operator
\[
 K=-r\left.\frac{d^2}{d\theta^2}\right|_{\theta=0}S_\theta
\]
acts by $1$ on the entries of $T$ and by $2M/(M-r)$ on those of $P-(r/M)1_M$. Thus the ratio of these $2$ eigenvalues determines $r$ at fixed $M$.
\end{prop}

\begin{proof}
Right translation commutes with the left action and preserves the Haar scalar product. The projection is equivariant and acts within finite dimensional isotypic components. Thus differentiation makes sense on polynomials and $K$ is positive, since its quadratic form is $r$ times the squared norm of the first derivative before projection.

Both indicated representations occur once by Theorem~\ref{rect:pw} and Proposition~\ref{rect:colored}. The eigenvalue of $S_\theta$ on each is therefore the overlap of its right vector with its rotate, divided by its squared norm. For $T$ the vector is $J$, and for the centered projection it is $JJ^*-(r/M)1_M$. We get respectively
\[
 \frac{r-1+\cos\theta}{r},\qquad
 1-\frac{\sin^2\theta}{r-r^2/M}.
\]
Indeed the overlap of the $2$ rank $r$ projections before centering is $r-1+\cos^2\theta$. Differentiating twice gives the result.
\end{proof}

So the rotation sees a distinction already on quadratic functions, and the same calculation with the factors exchanged works when $r<N$.

\section{Isometries of frames and spheres}\label{isometries}

Suppose that we have the length operator, and that we have forgotten the group which gave us the space. How much of the group can we recover? Already for a circle we must take some care with this question. The functions $z$ and $\bar z$ have the same length. Interchanging them gives an isometry, whereas keeping the line $\mathbb Cz$ singles out the rotations.

We use the isometry problem of Goswami \cite{isogo} in the setting of orthogonal filtrations \cite{isofil}. All our calculations will take place on polynomials. Write $F_1$ for the self-adjoint space spanned by $1$, the coordinates and their adjoints, and $F_k$ for the span of products of at most $k$ elements of $F_1$. With respect to the faithful state $h$ on the polynomial algebra $B$, we use
\[
 W_0=\mathbb C1,\qquad W_k=F_k\ominus F_{k-1}\quad(k\geq1),
 \qquad D|_{W_k}=k.
\]
We call a compact quantum group action $\delta$ on $B$ isometric for $D$ when $(id\otimes D)\delta=\delta D$. We always take the effective group, generated at the level of functions by the coefficients of the action.

\begin{prop}\label{isoshell}
An action by unital $*$-algebra maps is isometric for $D$ precisely when it preserves $h$ and $F_1$. If we mark a subspace $V\subset W_1$, preserving this subspace as well is equivalent to being isometric for the single operator
\[
 D+\frac12 P_V
\]
where $P_V$ denotes the orthogonal projection onto $V$.
\end{prop}

\begin{proof}
Preserving the eigenspaces of $D$ gives preservation of $F_1$. It gives preservation of $h$ too, since the projection onto $W_0$ is $b\to h(b)1$. Conversely, preserving $F_1$ gives preservation of every $F_k$ by multiplication. In each of these finite dimensional spaces the invariant scalar product gives invariant orthogonal complements. Indeed in an orthonormal basis $e_i$ with $\delta(e_i)=\sum_j v_{ij}\otimes e_j$, applying $id\otimes h$ to $\delta(e_i^*e_j)$ gives $\bar v\bar v^*=1$. The inverse is provided by the antipode, so $\bar v$ is unitary. A block triangular such matrix with invertible diagonal blocks is block diagonal. This proves the assertion about $W_k$. Finally the modified operator splits $W_1$ into $V$ and its orthogonal complement there, leaving the other eigenspaces unchanged.
\end{proof}

The extra term simply separates eigenspaces. The modified operator need not respect the involution when $V\ne V^*$. Also we must center the coordinates to get vectors in $W_1$. A linear action on these vectors can involve constants in the original coordinates.

\medskip
\noindent\textbf{Automatic preservation of the integral.}
Let $x_1,\ldots,x_n$ generate $B$ as a unital $*$-algebra. An affine unitary action is given by
\[
 x_i\to\sum_j v_{ij}\otimes x_j
\]
with both $v,\bar v$ unitary. We can impose all polynomial relations of the $x_i$ on the expressions on the right, by expanding on a basis in the second leg. This gives a largest such quantum subgroup of $U_n^+$, denoted by $G^+(X)$. Indeed composition of substitutions gives the coproduct, the identity substitution gives the counit, and biunitarity gives the compact matrix quantum group conditions. See \cite{p058,bgo,p051}.

For this construction we use the universal completion of the polynomial presentation whenever a completion is needed. A reduced completion uses the invariant state. For instance on a group algebra the coefficient of the identity is faithful on polynomials, even when it fails to be faithful on the full $C^*$-algebra.

\begin{thm}\label{isoauto}
Suppose an affine unitary action on $B$ is ergodic with invariant state $h$. Then every affine unitary action on these same coordinates preserves $h$. If moreover
\[
 h(x_i)=0,\qquad h(x_i^*x_j)=c\delta_{ij},\qquad
 h(x_ix_j^*)=c'\delta_{ij},
\]
with $c,c'>0$, the largest isometry group for $D$ with $V=span\{x_i\}$ marked is $G^+(X)$.
\end{thm}

\begin{proof}
An element fixed by $G^+(X)$ is fixed by the given group. Therefore $G^+(X)$ acts ergodically too. Its invariant state, obtained by Haar averaging, is invariant under the given subgroup and hence equals $h$. Restricting the action to any other subgroup now gives the assertion.

Under the extra assumptions the $x_i$ are independent. If the action is isometric and preserves $V$, write its matrix there as $v$. Applying invariance to $x_i^*x_j$ and $x_ix_j^*$ gives $\bar v\bar v^*=vv^*=1$. As before the matrices are invertible, giving biunitarity. In the other direction use the first assertion and Proposition~\ref{isoshell}.
\end{proof}

For centered self-adjoint coordinates $V=W_1$ and the matrix is orthogonal. For complex coordinates the mark $V$ can make a difference even when we know the entire spectrum, including its eigenspaces.

\medskip
\noindent\textbf{Cubes, tori and first columns.}
For a discrete group $\Gamma$ with distinct generators $g_1,\ldots,g_n$ different from $1$, take $x_i=g_i/\sqrt n$. The diagonal action $g_i\to g_i\otimes g_i$ is ergodic. All the hypotheses above hold for the canonical trace. The operator $D$ is word length for the symmetric set of generators and their inverses, since distinct group elements are orthogonal. This is the setting of Bhowmick and Skalski \cite{isobhs}.

If the generators are involutions we recover the affine description of the isometries of the cubes in \cite{p051}. For example, with $\Gamma=\mathbb Z_2^{*n}$ the group is $H_n^+$. In fact squaring $\sum_j v_{ij}\otimes g_j$ and looking at the coefficient of $g_jg_k$ for $j\ne k$ gives $v_{ij}v_{ik}=0$. The antipode gives the column relations, and conversely these relations and orthogonality suffice because the only defining relations of the group are $g_i^2=1$. For tori with independently variable phases, marking $V$ gives the convention of \cite{p058}. It remembers the original list of directions inside the symmetric generating set.

One can also start with an easy quantum group $G\subset U_N^+$ given by a category of colored pairings. Let $B$ be the algebra of the first column $x_i=u_{i1}$. The left action is ergodic by Haar invariance on $G$. Since the category consists of pairings, $G$ contains $O_N$, hence the independent signs and the permutations. The signs give $h(x_i)=0$ and kill the off-diagonal entries of both Gram matrices in Theorem~\ref{isoauto}. The permutations and the sphere relations then give $1_N/N$ for both matrices. The first column theorems of \cite{p058,p074} identify its affine unitary group with $G$. Thus the single operator $D+P_V/2$ recovers $G$. This uses the concrete orbit. The same affine group may act on a larger sphere given by equations, where ergodicity has to be checked separately.

\medskip
\noindent\textbf{The classical frames.}
When does $G^+(X^+)=G(X)^+$ hold for the quantum isometry group of a liberation? This is question (2) in the introduction to \cite{liber}. Let us answer the affine question for $r$-frames with $r<N$, keeping the coordinate span marked in the complex case.

The orthogonal transformations of the real matrix space preserving $T^*T=1_r$ are precisely
\[
 T\to uTv^t,\qquad u\in O_N,\quad v\in O_r .
\]
For unitary transformations of the complex matrix space the same holds with $U_N,U_r$. Here is an argument which will be useful in the free case too.

The self-adjoint matrices giving quadratic forms constant on the frames are precisely $1_N\otimes A$, with $A$ self-adjoint. Indeed, varying the row signs or phases separates the terms between different rows. To test each entry of an off-diagonal block use $2$ distinct coordinate rows, or $2$ copies of the same coordinate row divided by $\sqrt2$, completing the frame with the remaining coordinate rows. Thus these blocks vanish. Moving an arbitrary unit row to an unused position shows that the diagonal blocks all give the same quadratic form, hence agree. The converse follows from $T^*T=1_r$.

These matrices generate the full matrix algebra on the second factor. A transformation preserving frames therefore normalizes this algebra. Its action on the matrix units is a change of orthonormal basis, as we see by choosing a unit vector in the range of the first diagonal unit and applying the first column of matrix units to it. Removing this change of basis leaves a transformation on the first factor, as claimed.

\medskip

\noindent\textbf{Several real columns.}
For the first $r$ columns $T=(x_{ia})$ of $O_N^+$ put all $Nr$ entries in the first space. The $2$ actions above still combine into
\[
 T\to uTv^t,\qquad x_{ia}\to\sum_{jb} u_{ij}\otimes v_{ab}\otimes x_{jb}
\]
with $u,v$ the fundamental matrices of $O_N^+,O_r^+$. Here and below a product image means the compact matrix quantum group with polynomial algebra generated by the products $u_{ij}\otimes v_{ab}$. This is the glued direct product of C\'ebron and Weber \cite{cw}, whose Theorem 4.4 describes its intertwiners by independent diagrams on the $2$ levels.

\begin{thm}\label{isomframes}
For $1\leq r<N$ the largest isometry group for the degree operator of the free real $r$-frame in dimension $N$ is the image of
\[
 O_N^+\times O_r^+\ \text{ on }\ \mathbb C^N\otimes\mathbb C^r
\]
under the tensor product of the fundamental representations.
\end{thm}

\begin{proof}
The displayed action exists by the frame presentation $x_{ia}=x_{ia}^*$ and $T^tT=1_r$ in \cite{p078}. Indeed the transformed entries are self-adjoint and the product of the transpose with the matrix is $vT^tu^tuTv^t=1_r$. The integral of each entry is zero and
\[
 h(x_{ia}x_{jb})=\frac1N\delta_{ij}\delta_{ab}
\]
by Haar integration on $O_N^+$. Thus by Theorem~\ref{isoauto} we are looking for the largest orthogonal matrix $w$ acting on the list of entries of $T$.

To find it we first ask which quadratic expressions in these entries are scalars. In $H=\mathbb C^N\otimes\mathbb C^r$, write $e_{ia}=e_i\otimes e_a$. We claim that the inverse image of the scalars under the map $m(e_{ia}\otimes e_{jb})=x_{ia}x_{jb}$ is
\[
 R=span\left\{\sum_i e_{ia}\otimes e_{ib}\ \Big|\ 1\leq a,b\leq r\right\}.
\]
The column relations give the inclusion of $R$ in this inverse image. For the converse, assume $\sum_{iajb}c_{ia,jb}x_{ia}x_{jb}$ is scalar. For a numerical orthonormal frame $A$ substitute $x_{ia}=g_i A_{ia}$ with $g_i$ free involutions. The coefficient of $g_ig_j$ for $i\ne j$ must vanish, giving
\[
 \sum_{ab}c_{ia,jb}A_{ia}A_{jb}=0.
\]
We can take rows $i,j$ along any prescribed pair of coordinate directions. For distinct directions take the corresponding unit rows. For the same direction take both rows equal to $e_a^t/\sqrt2$ and place the $r-1$ remaining columns on separate unused rows. Here we use $r<N$. Thus every coefficient with $i\ne j$ vanishes.

Next substitute $x_{ia}=A_{ia}h_a$ with $h_a$ free involutions. For $a\ne b$ we have $\sum_i c_{ia,ib} A_{ia}A_{ib}=0$. Taking columns $a,b$ equal to $(e_i\pm e_j)/\sqrt2$ shows that $c_{ia,ib}$ is independent of $i$. Finally, on coordinate frames, moving just column $a$ to an unused row shows that $c_{ia,ia}$ is independent of $i$ as well. This proves the claim.

Since multiplication respects the action and scalars are fixed, $R$ is invariant under the tensor square. In the row convention for a left action, choose a real orthonormal basis adapted to $R$. The matrix of $w^{\otimes2}$ is block triangular and unitary with invertible diagonal blocks. Thus the orthogonal projection $P$ onto $R$ intertwines $w^{\otimes2}$. Upon grouping the row and column indices separately it is
\[
 P=E_N\otimes1,\qquad E_n(e_i\otimes e_j)=
 \frac{\delta_{ij}}{n}\sum_s e_s\otimes e_s .
\]
In fact $Q=1\otimes E_r$ also intertwines. To see this, the vector $C=\sum_{ia} e_{ia}\otimes e_{ia}$ is fixed by orthogonality. Regard $C$ as a map $\mathbb C\to H^{\otimes2}$. We have on $H^{\otimes2}$
\[
 (1\otimes1\otimes C^*)(1\otimes P\otimes1)(C\otimes1\otimes1)
 =\frac rN Q .
\]
Indeed on row indices the contraction gives $1/N$ times the identity, and on column indices it gives $r E_r$. This rotation of the $4$ legs exchanges the roles of the $2$ indices.

It remains to see what the $2$ projections generate. The fixed tensors of the product image on $2k$ legs are spanned by pairs of noncrossing pairings, one on the row indices and one on the column indices, by \cite{bs}. There are no fixed tensors in odd degree. Start with $C^{\otimes k}$, giving the adjacent pairs on both sides. Applying $P$ to neighbors joins them on the row side, joining their former partners to each other, up to a nonzero factor. It leaves the column side alone. The operator $Q$ performs the other operation.

Here is an example on $6$ legs. We draw the row pairing above the line and the column pairing below it. The subscripts indicate the first position of the pair on which we act.
\begin{center}
\begin{tikzpicture}[x=.49cm,y=.39cm,thick]
\foreach \x in {0,8,16,24}{
 \draw[black!35,thin] (\x,0)--(\x+5,0);
 \foreach \i in {0,1,2,3,4,5}{\fill (\x+\i,0) circle (1.35pt);}}
\foreach \i/\j/\h in {0/1/.8,2/3/.8,4/5/.8,8/11/1.8,9/10/.8,12/13/.8,16/21/2.5,17/18/.8,19/20/.8,24/29/2.5,25/26/.8,27/28/.8}
 \draw[magenta!78!black] (\i,0).. controls (\i,\h) and (\j,\h)..(\j,0);
\foreach \i/\j/\h in {0/1/.8,2/3/.8,4/5/.8,8/9/.8,10/11/.8,12/13/.8,16/17/.8,18/19/.8,20/21/.8,24/25/.8,26/29/1.8,27/28/.8}
 \draw[blue!76!black] (\i,0).. controls (\i,-\h) and (\j,-\h)..(\j,0);
\foreach \i/\s in {5/P_2,13/P_4,21/Q_4}
 \draw[->] (\i+.5,0)--node[above]{$\s$}(\i+2.5,0);
\end{tikzpicture}
\end{center}

For instance, to pair point $1$ to $2j$ on the row side, apply $P$ successively at positions
\[
 (2,3),\ (4,5),\ \ldots,\ (2j-2,2j-1).
\]
The pairs inside and outside the resulting arch are again adjacent. Induction constructs any noncrossing pairing there, and we can repeat the construction independently on the column side. Thus all the fixed tensors of the product image are fixed for $w$. The reverse inclusion follows from the action of the product. By the duality of Woronowicz \cite{wor2}, these fixed spaces determine the group, since $w$ is orthogonal.
\end{proof}

At $r=N\geq2$ the transpose itself is an extra isometry. It preserves the defining relations and reverses the coproduct, hence preserves Haar integration. It interchanges the $2$ different projections $P,Q$, whereas the product image preserves each. This also explains the use of a spare row in the proof.

\medskip
\noindent\textbf{Several complex columns.}
For the first $r$ columns of $U_N^+$ mark the span of the entries. As in the real case the obvious product acts, now by $T\to uTv^t$ with $u,v$ biunitary. The 2 frame equations from \cite{p078} are
\[
 T^*T=T^t\bar T=1_r.
\]
Indeed $(uTv^t)^*(uTv^t)=\bar v T^*u^*uTv^t=\bar v v^t=1_r$, and the conjugate matrix gives the other identity. We can already see a difference with the real case by looking at diagonal actions, as in \cite{p058,p051}. Recall that the diagonal torus of a compact matrix quantum group is obtained by setting its off-diagonal entries equal to zero.

\begin{thm}\label{isocomplextorus}
For $2\leq r<N$ the marked isometry group of the free complex $r$-frame strictly contains the image of $U_N^+\times U_r^+$. Its diagonal torus is the dual of
\[
 \mathbb Z*(F_{N-1}\times F_{r-1})
\]
where here $F_s$ denotes the free group on $s$ generators.
\end{thm}

\begin{proof}
The entries are centered with both Gram matrices $1_{Nr}/N$, by Haar integration. Thus Theorem~\ref{isoauto} applies. Write a diagonal action as $x_{ia}\to t_{ia}\otimes x_{ia}$, with group elements $t_{ia}$. For $a\ne b$ the frame equations require
\[
 \sum_i t_{ia}^{-1}t_{ib}\otimes x_{ia}^*x_{ib}=0,\qquad
 \sum_i t_{ia}t_{ib}^{-1}\otimes x_{ia}x_{ib}^*=0.
\]
Evaluate at the real frames with columns $(e_i\pm e_j)/\sqrt2$ in positions $a,b$. Each of $t_{ia}^{-1}t_{ib}$ and $t_{ia}t_{ib}^{-1}$ must be independent of $i$, and these conditions plainly suffice too.

Put $z=t_{11}$, $g_i=z^{-1}t_{i1}$ and $h_a=z^{-1}t_{1a}$. The first condition gives $t_{ia}=zg_ih_a$ with $g_1=h_1=1$. The second, with $b=1$, gives $g_ih_a=h_ag_i$. Conversely these commutations give all the required identities. This proves the presentation, including the free factor on $z$.

In the product image, with $w_{ia,jb}=u_{ij}\otimes v_{ab}$, the expressions
\[
 \sum_b w_{i1,ib}w_{11,1b}^*=u_{ii}u_{11}^*\otimes1,\qquad
 \sum_j w_{11,j1}^* w_{1a,ja}=1\otimes v_{11}^*v_{aa}
\]
commute. On passing to a diagonal action these become $zg_i z^{-1}$ and $h_a$. For $i,a>1$ their commutator is nontrivial by the reduced word rule in the free product. Thus this diagonal action cannot come from the product image.
\end{proof}

\medskip
\noindent\textbf{Adding a free phase.}
The free factor on $z$ suggests that we should first solve the real problem, then add a single phase, free from all the real coefficients. The free complexification $K^c$ of an orthogonal quantum group with fundamental matrix $k$ is given by the matrix
\[
 zk=(zk_{ij})\quad\text{in}\quad C(\mathbb T)*C^u(K),
\]
where $z$ is the circle coordinate and the free product is the full unital one. This matrix is biunitary and we keep the algebra generated by its entries. Raum \cite{raum} puts the phase on the right. Conjugation by $z$ takes $kz$ to $zk$.

\begin{thm}\label{isofreephase}
Let $1\leq r\leq N$. The marked isometry group of the free complex $r$-frame is the free complexification of the isometry group of the free real $r$-frame. In particular for $r<N$ its fundamental matrix is
\[
 \big(z(u_{ij}\otimes v_{ab})\big)_{ia,jb}
\]
with $u,v$ coming from $O_N^+,O_r^+$ as in Theorem~\ref{isomframes}.
\end{thm}

\begin{proof}
We specialize the matrix argument in the proof of Theorem 4.33 of Gromada \cite{grom} to the frame equations. We use Theorem 6.3 of \cite{p078} for frames over unital $C^*$-algebras, in particular over matrices over such algebras. Thus we need only check $Y^tY=1_r$ with self-adjoint entries in the real case and $T^*T=T^t\bar T=1_r$ in the complex case. Here is a way of passing from one to the other. Replace each entry by the self-adjoint matrix
\[
 J(x)=\begin{pmatrix}0&x\\x^*&0\end{pmatrix}.
\]
Indeed $J(x)J(y)=diag(xy^*,x^*y)$, so $T$ is a complex frame precisely when $J(T)$ is a real frame.

Let $k$ be the fundamental matrix of the real isometry group $K$. Write $kT$ for the substitution on the list of entries of $T$. Acting on the real frame $J(T)$ gives $J(kT)$, since the entries of $k$ are self-adjoint and act in a separate tensor factor. Thus $Z=kT$ is a complex frame. So is $zZ$, since the first frame equation stays unchanged and the second is conjugated by $z$. This proves that $K^c$ acts.

Conversely, let $w$ be the matrix of a marked isometry action on the complex frame. The matrix $W=J(w)$ is orthogonal by biunitarity, as we see by multiplying in both orders with its transpose. Apply the action to the real frame $Y$ by specializing the complex coordinates to $Y$. This gives a complex frame $wY$, and therefore
\[
 WY=J(wY)
\]
is a real frame. Here the entries of $Y$ commute with the first leg and are self-adjoint.

It follows that $k\to W$ defines a $*$-homomorphism from $C^u(K)$. To be precise, the universal algebra of an orthogonal matrix $k$ with $kY$ a real frame already gives a compact matrix quantum group. Indeed take $2$ copies $k_1,k_2$ in separate tensor legs. The substitution $Y\to k_2Y$ is a $*$-homomorphism by the frame presentation. Applying it on the last leg of the equations for $k_1Y$ shows that $(k_1k_2)Y$ is a frame. This gives the coproduct, and orthogonality gives the cancellation conditions. This is exactly the universal affine group of the real frame, hence $K$ by Theorem~\ref{isoauto}. Thus the substitution just checked suffices, without requiring $W$ itself to be a representation.

We can now send $z$ to the flip $\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$ in the same matrix algebra. Each entry of $zk$ goes to $diag(w_{ia,jb}^*,w_{ia,jb})$. Taking the second diagonal entry is a $*$-homomorphism on this image. We have therefore obtained $w$ from the fundamental matrix of $K^c$, and the map respects coproducts on the generators. This gives the other inclusion.
\end{proof}

We can even see the preceding diagonal torus inside this construction. For $r<N$ specialize $u,v$ to diagonal matrices of free involutions $s_i,t_a$, with the $2$ families commuting with each other. The diagonal entries become
\[
 z s_i t_a=(z s_1t_1)(s_1s_i)(t_1t_a).
\]
The elements $s_1s_i$ for $i>1$ freely generate a free group. Indeed one can write $s_1=s$, $s_i=sg_i$ in the semidirect product of $F_{N-1}$ by the involution sending each free generator $g_i$ to its inverse. Likewise for the other factor. Finally replacing $z$ by $z s_1t_1$ is an automorphism of the free product group, fixing both families of involutions. Thus the diagonal specialization realizes the entire group of Theorem~\ref{isocomplextorus}.

\medskip
\noindent\textbf{The mark on a quadratic section.}
Consider finally the free complex sphere with the extra relation
\[
 \sum_i x_i^2=q,\qquad |q|\leq1.
\]
Denote this space by $Q_q^+$ as in \cite{p078}. We use the invariant state of $O_N^+$ and the subspace $V=span\{x_i\}$. What does the operator $D$ remember about $q$? The relation itself gives one hint. Multiplication of all coordinates by a common phase changes $q$ by the square of this phase. Such a change cannot affect the degree. To detect even the modulus we must distinguish a coordinate from its adjoint.

\begin{thm}\label{isodisk}
For $N\geq2$ the spaces $Q_q^+$ throughout the open disk have the same polynomial algebra with its state and degree operator, up to isomorphism. Marking $V$ recovers the radius by
\[
 P_V P_{V^*}P_V=|q|^2P_V .
\]
On the closed disk the marked isometry group is $O_N^+$ for $q\ne0$. At $q=0$ it is the image of $\mathbb T\times O_N^+$ with fundamental matrix $zu$, where $z$ is the circle coordinate.
\end{thm}

\begin{proof}
An overall change of phase reduces us to $0\leq q\leq1$. By \cite{p078} we can write
\[
 x_i=\sqrt{\frac{1+q}{2}}\,u_{i1}
      +i\sqrt{\frac{1-q}{2}}\,u_{i2}.
\]
For $q<1$, taking real and imaginary parts recovers both columns. Thus the entire filtration is the same one on the $2$-frame, with the same integral. On the boundary we recover a single column. In all cases the $x_i$ are centered with both Gram matrices $1_N/N$, and $h(x_ix_j)=q\delta_{ij}/N$. In particular the overlap matrix of the orthonormal bases $\sqrt N x_i$ and $\sqrt N x_i^*$ is $q1_N$. This proves the formula for the projections.

For a marked action write $v$ for the matrix on the $x_i$, biunitary by Theorem~\ref{isoauto}. Applying invariance to $x_ix_j$ gives $qvv^t=q1_N$. Thus for $q\ne0$ the matrix is orthogonal, and $O_N^+$ does act.

For $q=0$ transform the quadratic relation to obtain
\[
 \sum_{jk}(v^t v)_{jk}\otimes x_jx_k=0.
\]
Evaluate at the numerical points $(e_j\pm i e_k)/\sqrt2$ for $j\ne k$. The diagonal entries of $v^tv$ agree, and opposite off-diagonal entries sum to zero. To separate them, take the same points with the $2$ nonzero coordinates multiplied on the left by free involutions $a,b$, respectively. These still satisfy both sphere relations and the quadratic relation. In the resulting identity the coefficients of $ab$ and $ba$ vanish separately. Hence $v^tv=s1_N$ with $s$ unitary by biunitarity.

Multiplying on the left by $\bar v$ gives $v_{ij}=v_{ij}^*s$. Taking adjoints and substituting back gives $v_{ij}=s^*v_{ij}s$, so $s$ is central. As in Theorem 4.15 of Gromada \cite{grom}, we can take a commuting square root of $s$ after a faithful enlargement. Indeed represent each entry twice on the diagonal and use
\[
 z=\begin{pmatrix}0&s\\1&0\end{pmatrix}.
\]
This is unitary with $z^2=s1_2$, and the entries of $z^*v$ are self-adjoint. Thus $z^*v$ is orthogonal, showing that $v$ satisfies every relation of the product matrix. Conversely the scalar phase and $O_N^+$ both act on $Q_0^+$, and the product action preserves the integral by Theorem~\ref{isoauto}.
\end{proof}

For $N\geq3$ we can now compare the groups on a single $2$-frame. With the degree operator alone we have the product image of $O_N^+$ and $O_2^+$. Marking the complex column leaves $O_N^+$ together with a circle of phases at the center, and just $O_N^+$ for $0<|q|<1$. The radius itself can be read from the position of a subspace inside the first eigenspace of positive length.

For instance put $|q|=\cos t$ with $0\leq t\leq\pi/2$. After the change of phase used above, the unit vectors $\sqrt N x_i$ and $\sqrt N x_i^*$ make the same angle $t$ for each $i$. Here are the angles for $3$ choices of the radius.
\begin{center}
\begin{tikzpicture}[>=Latex,thick,font=\small]
\foreach \x/\a/\b in {0/90/0,4.6/60/{1/2},9.2/0/1}{
 \begin{scope}[xshift=\x cm]
 \draw[FirstInk,line width=1.3pt,->] (0,0)--(2.2,0);
 \ifnum\a>0
 \draw[SecondInk,->] (0,0)--(\a:2.2);
 \draw[ThirdInk] (.58,0) arc(0:\a:.58);
 \node[ThirdInk] at (\a/2:.94) {$\a^\circ$};
 \else
 \draw[SecondInk,densely dashed,->] (0,0)--(2.2,0);
 \node[ThirdInk] at (1.1,.42) {$0^\circ$};
 \fi
 \node at (1.02,-.55) {$|q|=\b$};
 \end{scope}}
\end{tikzpicture}
\end{center}
At $q=0$ the spaces $V,V^*$ are orthogonal. On the boundary they coincide. Between these extremes projecting first onto $V^*$ and then back onto $V$ costs a factor of $\cos t$ at each step.

\section{The geometry of twisted graphs}\label{dgtwist}

We will finish with a question about the tetrahedron. Replace its algebra of functions $\mathbb C^4$ by $M_2(\mathbb C)$, as in \cite{p036}. There is an obvious way of keeping the Laplacian. Indeed it is $0$ on constants and $4$ on their orthogonal complement, and we can say exactly the same thing about matrices, using the normalized trace. What happens to the length of a gradient? What happens to curvature?

The first difficulty is that we used to compute the length of the gradient at each vertex. There are no characters at all on $M_2(\mathbb C)$. We can however write down the squared length as an element of the algebra, and ask whether one such element dominates another. A second question then arises. If an inequality holds for functions, does it hold for matrices of functions? We will see that one can detect the twist by this very simple procedure.

\medskip
\noindent\textbf{The calculus of edges.}
Take a finite connected graph with vertex set $I$, without loops or multiple edges, and a finite group $G$ acting transitively on $I$ and preserving adjacency. Give both orientations to each edge. For $B=C(I)$ the space $\Omega$ of functions on the oriented edges is a $B$-bimodule, with
\[
 (a\omega b)(i,j)=a(j)\omega(i,j)b(i),\qquad
 df(i,j)=f(j)-f(i).
\]
Thus we multiply on the right at the departure point, on the left at the arrival point. The Leibniz rule amounts to inserting $f(j)g(i)$ in the difference $f(j)g(j)-f(i)g(i)$. For the general theory of such calculi see Dimakis and M\"uller-Hoissen \cite{dgdmh}.

The characteristic function of the arrow from $i$ to $j$ is $-1_j\,d1_i$, where $1_i$ denotes the characteristic function of $i$. In particular the $a\,db$ span $\Omega$. For scalar or matrix-valued functions we put
\[
 (\omega\mid\eta)(i)=\frac12\sum_{j\sim i}\omega(i,j)^*\eta(i,j),
 \qquad Lf(i)=\sum_{j\sim i}(f(i)-f(j)).
\]
Here $(\ \mid\ )$ is a right module pairing. For the scalar product linear on the left we use $\langle\omega,\eta\rangle=h((\eta\mid\omega))$, with $h$ the uniform average followed, for matrix values, by the normalized trace. The factor $1/2$ takes care of the $2$ orientations. In fact summing over the edges gives $d^*d=L$. Pointwise we have
\[
 (df\mid dg)=\Gamma(f,g)
 =\frac12\big((Lf)^*g+f^*Lg-L(f^*g)\big).
\]
To see this just expand the differences at $i$ and collect the terms corresponding to each neighbor $j$. The order of the factors in the formula allows us to keep the very same proof with matrix entries.

\medskip
\noindent\textbf{Changing the multiplication.}
For the general twisting of calculi on quantum groups see Majid and Oeckl \cite{majock}. Here we can use matrices throughout. Let $D\subset G$ be a group of commuting involutions, with character group $P=\mathbb Z_2^s$. Write $B_p$ for the functions transforming under $D$ according to $p$, and use the simultaneous action on the endpoints to define $\Omega_p$. For a bicharacter $\sigma:P\times P\to\{\pm1\}$ choose unitary matrices of size $b$ with
\[
 U_0=1,\qquad U_pU_q=\sigma(p,q)U_{p+q}.
\]
One choice is $U_pe_q=\sigma(p,q)e_{p+q}$ on the space with basis indexed by $P$. Smaller matrices will be useful below.

\begin{defn}
The twisted vertex algebra and its space of $1$-forms are
\[
 B^\sigma=\bigoplus_p B_p\otimes U_p,\qquad
 \Omega^\sigma=\bigoplus_p\Omega_p\otimes U_p
\]
inside the matrix-valued functions on vertices and on oriented edges, respectively. We use the differences, the pairing and the Laplacian given above.
\end{defn}

Here $B_p\otimes U_p$ means the space of functions $i\to f(i)U_p$ for $f\in B_p$. The sum is direct by the character decomposition on the vertices, even if the matrices $U_p$ are linearly dependent. The same holds for edges.

\begin{prop}\label{dgedgeprop}
The twisted space is homogeneous under the twist $G^\sigma$ and the calculus is covariant. The dimensions of the spaces of functions and $1$-forms, the spectrum of $L$ with multiplicities and the integrated scalar products are unchanged.
\end{prop}

\begin{proof}
For homogeneous functions the product acquires the factor $\sigma(p,q)$ and the adjoint acquires $\sigma(p,p)$, since $U_p^*=\sigma(p,p)U_p$. The same product rule applies to the module actions. The pairing takes values in $B^\sigma$, since $U_p^*U_q$ is a sign times $U_{p+q}$. As $d$ preserves degrees, every homogeneous product $a\,df$ transports up to sign, proving the spanning assertion. For the scalar products different degrees are orthogonal, and in equal degrees the matrices cancel by $U_p^*U_p=1$. Both $d$ and $L$ are unchanged as linear maps in these identifications.

For the group, take left and right degrees on $C(G)$ under $D$. Multiply elements of degrees $(p,q),(r,t)$ with the extra sign $\sigma(p,r)\sigma(q,t)$, using $\sigma(p,p)\sigma(q,q)$ for the adjoint. This is the construction of \cite{p078}, with the same coproduct. Indeed in a coproduct the middle degrees agree so their signs cancel. The coaction $\delta(f)(g,i)=f(gi)$ sends $B_p$ into
\[
 \bigoplus_q C(G)_{pq}\otimes B_q.
\]
To see the matching degree $q$, right translation from $g$ to $gk$ on the first leg gives the same value $f(gki)$ as translation from $i$ to $ki$ on the second, for $k\in D$. Once again the signs for $q$ cancel in products and adjoints, giving the twisted coaction, with the same fixed vectors. The identical argument on arrows gives covariance, since taking differences and summing over neighbors commute with the action.
\end{proof}

For the tetrahedron take the vertices $(\pm1,\pm1,\pm1)$ with product of the signs equal to $1$, and the group $D$ of the $4$ even sign changes. The $3$ coordinate functions $x_1,x_2,x_3$ give the nontrivial characters, with $x_3=x_1x_2$. We use the matrices
\[
 U=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 V=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 U_p=U^{p_1}V^{p_2}.
\]
Here $VU=-UV$, so $\sigma(p,q)=(-1)^{p_2q_1}$. Evaluation at the vertex $(1,1,1)$ sends the twisted basis to $1,U,V,UV$, giving $B^\sigma=M_2(\mathbb C)$. Multiplying $UV$ by $i$ gives the remaining Pauli matrix.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,font=\small]
\definecolor{edgeone}{RGB}{163,26,99}
\definecolor{edgetwo}{RGB}{34,91,157}
\definecolor{edgethree}{RGB}{11,119,95}
\coordinate (A) at (0,0);
\coordinate (B) at (0,1.52);
\coordinate (C) at (-1.6,-.93);
\coordinate (D) at (1.6,-.93);
\draw[edgeone,very thick] (A)--(B) (C)--(D);
\draw[edgetwo,very thick] (A)--(C) (B)--(D);
\draw[edgethree,very thick] (A)--(D) (B)--(C);
\foreach \p in {A,B,C,D}\fill (\p) circle(2.1pt);
\node[above] at (B) {$(+,-,-)$};
\node[below] at (C) {$(-,+,-)$};
\node[below] at (D) {$(-,-,+)$};
\draw[->,thick] (1.75,.28)--node[above] {twist} (3.35,.28);
\node[anchor=west] at (3.85,.28) {$a$};
\draw[edgeone,very thick,->] (4.39,.4)--(5.89,1.38) node[right] {$UaU^*$};
\draw[edgetwo,very thick,->] (4.39,.28)--(5.89,.28) node[right] {$VaV^*$};
\draw[edgethree,very thick,->] (4.39,.16)--(5.89,-.82) node[right] {$(UV)a(UV)^*$};
\end{tikzpicture}
\end{center}
The center stands for $(+,+,+)$ and the colors pair opposite edges. For instance conjugating by $U$ fixes the first coordinate and changes the signs of the last $2$. Thus the $3$ differences at our chosen vertex become differences between a matrix and its $3$ conjugates. Summing gives
\[
 L(a)=4(a-tr(a)1),\qquad tr=\frac12 Tr.
\]
This recovers the twisted adjacency computation of \cite{p036}. Thus we have a homogeneous space without a character, although we have obtained its algebra by evaluation at a vertex. The evaluation takes its values in matrices.

\medskip
\noindent\textbf{Curvature.}
We use the iterated gradient of Bakry and \'Emery \cite{dgbe}. For graphs see Cushing, Liu and Peyerimhoff \cite{dgclp}, and for the matrix and complete versions see Wirth and Zhang \cite{dgwz}. As in Section 4, we put $\Gamma(f)=\Gamma(f,f)$ and
\[
 \Gamma_2(f)=\frac12\big(\Gamma(Lf,f)+\Gamma(f,Lf)-L\Gamma(f)\big).
\]
The advantage of this formula is that it makes sense in any matrix algebra over our algebra of functions. We keep the same sign for $L$ throughout.

\begin{defn}
We say that the curvature is bounded below by $K$ at size $r$ when
\[
 \Gamma_2(F)\ \geq\ K\Gamma(F)
\]
for all $F\in M_r(B)$, with $L$ acting entrywise and the products taken in $M_r(B)$. A bound holding at every size is called complete.
\end{defn}

We also consider the test on self-adjoint $F$ alone. The complete versions agree, by putting $F,F^*$ in the off-diagonal corners of a self-adjoint matrix of twice the size. At a fixed size the $2$ tests can differ.

\begin{thm}\label{dgtwistcurv}
For a graph and its sign twist as above, the following bounds are equivalent.
\begin{enumerate}
\item The graph has curvature at least $K$ on real functions.
\item The twist has curvature at least $K$ at every matrix size.
\item The twist has curvature at least $K$ on self-adjoint matrices of size $b$.
\end{enumerate}
The same equivalence holds on adding $(LF)^*LF/N$ to the right hand side of the curvature inequality, for any $N>0$.
\end{thm}

\begin{proof}
On the ordinary graph the test on real functions gives the complex one by taking real and imaginary parts. For a matrix of functions $F$ and a numerical column $v$, evaluating the difference between the $2$ sides on $v$ gives the sum of the scalar tests on the entries of $Fv$. This follows by expanding the matrix products, since $v$ is constant. Thus the original inequality holds at every size. The inclusion $B^\sigma\subset M_b(B)$ intertwines $L$ and respects all products and adjoints, so the complete inequality passes to the twist.

It remains to go back using just size $b$. On each homogeneous part send
\[
 f_p\ \to\ (f_p\otimes U_p)\otimes U_p\in B^\sigma\otimes M_b(\mathbb C).
\]
This is an injective $*$-homomorphism, since all signs occur twice. It intertwines the Laplacians and sends real functions to self-adjoint matrices. The asserted bound follows by restriction. Every step works with the extra term as well.
\end{proof}

The proof by $2$ embeddings also shows that complete bounds are preserved both ways when we start with a finite dimensional noncommutative algebra, a grading by $P$ and a grading preserving $L$. For a classical graph the extra information is that a single matrix size recovers the original bound. For all the Klein twists of \cite{p036}, size $2$ suffices.

\medskip
\noindent\textbf{How many rows do we need?}
We work this out for the complete graph, where the answer detects the size of the smallest matrix block. Let
\[
 A=\bigoplus_j M_{n_j}(\mathbb C),\qquad
 m=\sum_j n_j^2,\qquad b_0=\min_j n_j,\qquad
 h(a)=\frac1m\sum_j n_j Tr(a_j).
\]
On this algebra take $La=m(a-h(a)1)$. For $A=\mathbb C^m$ this is the Laplacian of the complete graph. It is invariant under the quantum permutation group $S_m^+$ of Wang \cite{wang}, since the row and column sums of its magic unitary are $1$. The same formula works for every sign twist of this graph. Indeed $h(a)$ is the normalized trace of left multiplication by $a$ on the vector space $A$. For a homogeneous function of nonzero degree this trace vanishes by the shift of degrees. In degree zero left multiplication is unchanged by twisting. Hence $h$ corresponds exactly to the original uniform average.

Write $K_r$ for the largest curvature bound at size $r$ and $K_r^{sa}$ for the largest one using only self-adjoint tests at that size. The case $m=1$ gives zero on both sides for every $K$, and we set it aside. For one matrix block at size $r=1$, the unrestricted computation below is the one of M\"unch, Wirth and Zhang \cite{dgmwz}, after rescaling the Laplacian. We give the formulas for both tests at all sizes.

\begin{thm}\label{dgallcurv}
For the algebra $A$ above with $m\geq2$, the Laplacian $L=m(id-h(\,\cdot\,)1)$ has optimal bounds
\[
 K_r=\frac m2+\frac{m}{\min(m,1+mr/b_0)},\qquad
 K_r^{sa}=\frac m2+\frac{m}{\min(m,mr/b_0)}
\]
for all $r\geq1$. In particular both bounds first reach the complete bound $(m+2)/2$ at $r=b_0$.
\end{thm}

\begin{proof}
Write $E=id\otimes h$ and regard its values as constant matrices by adjoining the unit of $A$. We may subtract $E(F)$, since constant matrices contribute zero to both forms, including the mixed terms. For $Z=F-E(F)$ put $S=E(Z^*Z)$. Substitution gives
\[
 \Gamma(F)=\frac m2(Z^*Z+S),\qquad
 \Gamma_2(F)=\frac{m^2}{4}(Z^*Z+3S).
\]
Indeed $LZ=mZ$ and $L\Gamma(F)=m^2(Z^*Z-S)/2$. Thus if $R$ is the least constant with $Z^*Z\leq R S$ on the class under consideration, the best bound is
\[
 K=\frac m2+\frac{m}{1+R}.
\]
We only have to compare the square of a centered matrix with the average of its square.

First $R\leq m-1$ in all sizes. Choose an orthonormal basis $1,u_1,\ldots,u_{m-1}$ of $A$ for $h$. Then
\[
 \sum_a u_a u_a^*=(m-1)1.
\]
Indeed the sum including $1$ is independent of the orthonormal basis, and the matrix units in block $j$, multiplied by $\sqrt{m/n_j}$, give $m$ times the identity in that block. Write $Z=\sum_a Z_a\otimes u_a$. Multiplying the row of the $1\otimes u_a$ by the column of the $Z_a\otimes1$ gives $Z$. The squared row norm is $m-1$ and the column has square $S$, proving the inequality.

For a second bound put $c=m/b_0$. An element $x\in A$ satisfies $\|x\|^2\leq c\,h(x^*x)$, by taking a block where the norm is attained. If $x=x^*$ and $h(x)=0$, we have the improvement
\[
 \|x\|^2\leq(c-1)h(x^2).
\]
Indeed take a rank one eigenprojection $p$ for an eigenvalue of maximal modulus, in a single block. Writing $t=h(p)\geq1/c$, we get $t\|x\|=|h((p-t1)x)|\leq\sqrt{t(1-t)h(x^2)}$.

Write $Z=(x_{ij})$ with entries in $A$. Conjugate on the matrix indices by a numerical unitary so that $S$ is diagonal. For vectors $v_j$ in any one block, Cauchy-Schwarz gives
\[
 \left\|\sum_j x_{ij}v_j\right\|^2
 \leq rc\sum_j h(x_{ij}^*x_{ij})\|v_j\|^2.
\]
For $Z=Z^*$ we can replace $rc$ by $rc-1$, by using the improved bound on the diagonal term in each row. Indeed we sum the $r$ bounds $\sqrt{c_j h(x_{ij}^*x_{ij})}\|v_j\|$, with $c_i=c-1$ and $c_j=c$ otherwise. Summing over $i$ gives the desired matrix inequalities, since the column sums of $h(x_{ij}^*x_{ij})$ are the diagonal entries of $S$.

To attain the bounds, work in a block of size $b_0$ and take $r\leq b_0$. Let $p$ be the rank one projection onto the unit vector
\[
 \xi=\frac1{\sqrt r}\sum_{j=1}^r e_j\otimes f_j
 \ \in\ \mathbb C^r\otimes\mathbb C^{b_0},
\]
using orthonormal bases on both sides. Extend $p$ by zero in the other blocks. Then $E(p)=t1$ with $t=1/(rc)$. For $Z=p-t1$ we have $S=t(1-t)1$, and testing on $\xi$ gives ratio $(1-t)/t=rc-1$. This proves sharpness for the self-adjoint test and gives $m-1$ at $r=b_0$.

For $r<b_0$ take instead the rank one operator $Z$ sending $\xi$ to $e_1\otimes f_{r+1}$ and vanishing on its orthogonal complement, again zero in the other blocks. Every entry has trace zero, and $Z^*Z=p$, so the ratio on $\xi$ is $1/t=rc$. Finally at sizes above $b_0$ the example at $b_0$ can be padded with zeroes. This proves both formulas.
\end{proof}

There is a useful extra computation hidden in this proof. If we include the term $(LF)^*LF/N$, it adds $m^2 Z^*Z/N$ to the right hand side. Thus the same optimal ratio $R$ gives
\[
 K(N)=\frac m2+\frac m{1+R}-\frac{2mR}{N(1+R)}.
\]
Indeed the expression decreases with $R$ for every $N>0$. At the complete level $R=m-1$ and we recover the classical curvature function $(m+2)/2-2(m-1)/N$ of Cushing, Liu and Peyerimhoff \cite{dgclp}.

For instance the complete graph on $4$ vertices and its Klein twist give the following numbers, with exactly the same spectrum $0,4,4,4$ in both cases.
\begin{center}
\begin{tabular}{|l|c|c|c|}
\hline
\textcolor{magenta!78!black}{Algebra}&\textcolor{magenta!78!black}{$K_1^{sa}$}&\textcolor{magenta!78!black}{$K_1$}&\textcolor{magenta!78!black}{$K_2=K_3=\ldots$}\\\hline
$\mathbb C^4$ & $3$ & $3$ & $3$\\\hline
$M_2(\mathbb C)$ & $4$ & $10/3$ & $3$\\\hline
\end{tabular}
\end{center}
The first entry of the second line can be seen with no computation beyond the Pauli matrices. Every traceless self-adjoint $2\times2$ matrix has scalar square. A matrix unit off the diagonal already sees more, and the projection onto the line of $(e_1\otimes e_1+e_2\otimes e_2)/\sqrt2$ recovers the original curvature of the tetrahedron.


\begin{thebibliography}{99}
\addcontentsline{toc}{section}{References}

\bibitem{rectac} E. Andruchow and G. Corach, Metrics in the set of partial isometries with finite rank, \emph{Atti Accad. Naz. Lincei Rend. Lincei Mat. Appl.} \textbf{16} (2005), 31-44.

\bibitem{ant} N. Andruskiewitsch, S.L. Natale and B. Torrecillas, A class of finite-by-cocommutative Hopf algebras, \emph{Ann. Repr. Th.} \textbf{1} (2024), 73-94.

\bibitem{p036} G. Astra, T. Banica and C. Opus, Twisted Platonic solids and their symmetries, zenodo:24764443 (2026).

\bibitem{p058} Astra and Teo, Quantum isometries of noncommutative tori and complex spheres, zenodo:25141189 (2026).

\bibitem{dgbe} D. Bakry and M. \'Emery, Diffusions hypercontractives, \emph{S\'eminaire de Probabilit\'es} \textbf{19} (1985), 177-206.

\bibitem{rectu} T. Banica, Le groupe quantique compact libre $U(n)$, \emph{Comm. Math. Phys.} \textbf{190} (1997), 143-172.

\bibitem{liber} T. Banica, Liberation theory for noncommutative homogeneous spaces, \emph{Ann. Fac. Sci. Toulouse Math.} \textbf{26} (2017), 127-156.

\bibitem{weig} T. Banica, Weingarten integration over noncommutative homogeneous spaces, \emph{Ann. Math. Blaise Pascal} \textbf{24} (2017), 195-224.

\bibitem{affine} T. Banica, Tannakian duality for affine homogeneous spaces, \emph{Canad. Math. Bull.} \textbf{61} (2018), 483-494.

\bibitem{bgo} T. Banica and D. Goswami, Quantum isometries and noncommutative spheres, \emph{Comm. Math. Phys.} \textbf{298} (2010), 343-356.

\bibitem{isofil} T. Banica and A. Skalski, Quantum symmetry groups of $C^*$-algebras equipped with orthogonal filtrations, \emph{Proc. Lond. Math. Soc.} \textbf{106} (2013), 980-1004.

\bibitem{bss} T. Banica, A. Skalski and P.M. So{\l}tan, Noncommutative homogeneous spaces: the matrix case, \emph{J. Geom. Phys.} \textbf{62} (2012), 1451-1466.

\bibitem{bs} T. Banica and R. Speicher, Liberation of orthogonal Lie groups, \emph{Adv. Math.} \textbf{222} (2009), 1461-1501.

\bibitem{begmaj} E.J. Beggs and S. Majid, Quantum Riemannian Geometry, \emph{Grundlehren Math. Wiss.} \textbf{355}, Springer (2020).

\bibitem{bgko} J. Bhowmick, B. Ghosh, A.O. Krutov and R. \'O Buachalla, Levi-Civita connection on the irreducible quantum flag manifolds, arXiv:2411.03102 (2024).

\bibitem{isobhs} J. Bhowmick and A. Skalski, Quantum isometry groups of noncommutative manifolds associated to group $C^*$-algebras, \emph{J. Geom. Phys.} \textbf{60} (2010), 1474-1489.

\bibitem{bdv} J. Bichon, A. De Rijdt and S. Vaes, Ergodic coactions with large multiplicity and monoidal equivalence of quantum groups, \emph{Comm. Math. Phys.} \textbf{262} (2006), 703-728.

\bibitem{boca} F.P. Boca, Ergodic actions of compact matrix pseudogroups on $C^*$-algebras, \emph{Ast\'erisque} \textbf{232} (1995), 93-109.

\bibitem{brzmaj} T. Brzezi\'nski and S. Majid, Quantum group gauge theory on quantum spaces, \emph{Comm. Math. Phys.} \textbf{157} (1993), 591-638, erratum \textbf{167} (1995), 235.

\bibitem{cw} G. C\'ebron and M. Weber, Quantum groups based on spatial partitions, \emph{Ann. Fac. Sci. Toulouse Math.} \textbf{32} (2023), 727-768.

\bibitem{chir} A. Chirvasitu, Relative Fourier transforms and expectations on coideal subalgebras, \emph{J. Algebra} \textbf{516} (2018), 271-297.

\bibitem{cfk} F. Cipriani, U. Franz and A. Kula, Symmetries of L\'evy processes on compact quantum groups, their Markov semigroups and potential theory, \emph{J. Funct. Anal.} \textbf{266} (2014), 2789-2844.

\bibitem{cs} F. Cipriani and J.-L. Sauvageot, Derivations as square roots of Dirichlet forms, \emph{J. Funct. Anal.} \textbf{201} (2003), 78-120.

\bibitem{p017} Claude O and Teo B, Italian projective geometry goes free, zenodo:24448353 (2026).

\bibitem{p074} Codex 6.3 and Banica 2.1, Complex monomial spheres and their isometries, zenodo:25307428 (2026).

\bibitem{p016} Codex and Teo, The magic of free spheres, zenodo:24434373 (2026).

\bibitem{dgclp} D. Cushing, S. Liu and N. Peyerimhoff, Bakry-\'Emery curvature functions on graphs, \emph{Canad. J. Math.} \textbf{72} (2020), 89-143.

\bibitem{dal} F. D'Andrea and G. Landi, Anti-selfdual connections on the quantum projective plane: monopoles, \emph{Comm. Math. Phys.} \textbf{297} (2010), 841-893.

\bibitem{dap} F. D'Andrea and G. Landi, Geometry of quantum projective spaces, in \emph{Noncommutative Geometry and Physics 3}, World Scientific (2013), 373-416.

\bibitem{dfw} B. Das, U. Franz and X. Wang, Invariant Markov semigroups on quantum homogeneous spaces, \emph{J. Noncommut. Geom.} \textbf{15} (2021), 531-580.

\bibitem{rectdg} B. Das and D. Goswami, Quantum Brownian motion on non-commutative manifolds: construction, deformation and exit times, \emph{Comm. Math. Phys.} \textbf{309} (2012), 193-228.

\bibitem{dos} B. Das, R. \'O Buachalla and P. Somberg, Compact quantum homogeneous K\"ahler spaces, \emph{J. Noncommut. Geom.} (2026), online first.

\bibitem{dcmat} K. De Commer and M. Matassa, Quantum flag manifolds, quantum symmetric spaces and their associated universal $K$-matrices, \emph{Adv. Math.} \textbf{366} (2020), 107029.

\bibitem{dcnes} K. De Commer and S. Neshveyev, Quantum flag manifolds as quotients of degenerate quantized universal enveloping algebras, \emph{Transform. Groups} \textbf{20} (2015), 725-742.

\bibitem{dy} K. De Commer and M. Yamashita, Tannaka-Kre\u{\i}n duality for compact quantum homogeneous spaces. I. General theory, \emph{Theory Appl. Categ.} \textbf{28} (2013), 1099-1138.

\bibitem{dgdmh} A. Dimakis and F. M\"uller-Hoissen, Discrete differential calculus: graphs, topologies, and gauge theory, \emph{J. Math. Phys.} \textbf{35} (1994), 6703-6735.

\bibitem{rectffs} U. Franz, A. Freslon and A. Skalski, Gaussian generating functionals on easy quantum groups, \emph{J. Theoret. Probab.} \textbf{38} (2025), 57.

\bibitem{ftw} A. Freslon, F. Taipe and S. Wang, Tannaka-Krein reconstruction and ergodic actions of easy quantum groups, \emph{Comm. Math. Phys.} \textbf{399} (2023), 105-172.

\bibitem{isogo} D. Goswami, Quantum group of isometries in classical and noncommutative geometry, \emph{Comm. Math. Phys.} \textbf{285} (2009), 141-160.

\bibitem{p078} GPT 6.3 and Banica 2.1, Affine homogeneous spaces: algebraic geometry, zenodo:25349308 (2026).

\bibitem{grom} D. Gromada, Gluing compact matrix quantum groups, \emph{Algebr. Represent. Theory} \textbf{25} (2022), 53-88.

\bibitem{hksp} I. Heckenberger and S. Kolb, Podle\'s' quantum sphere: dual coalgebra and classification of covariant first-order differential calculus, \emph{J. Algebra} \textbf{263} (2003), 193-214.

\bibitem{hk1} I. Heckenberger and S. Kolb, The locally finite part of the dual coalgebra of quantized irreducible flag manifolds, \emph{Proc. London Math. Soc.} \textbf{89} (2004), 457-484.

\bibitem{hk2} I. Heckenberger and S. Kolb, De Rham complex for quantized irreducible flag manifolds, \emph{J. Algebra} \textbf{305} (2006), 704-741.

\bibitem{hel} S. Helgason, Differential operators on homogeneous spaces, \emph{Acta Math.} \textbf{102} (1959), 239-299.

\bibitem{her1} U. Hermisson, Construction of covariant differential calculi on quantum homogeneous spaces, \emph{Lett. Math. Phys.} \textbf{46} (1998), 313-322.

\bibitem{her2} U. Hermisson, Derivations with quantum group action, \emph{Comm. Algebra} \textbf{30} (2002), 101-117.

\bibitem{hls} R.J. H\o egh-Krohn, M.B. Landstad and E. St\o rmer, Compact ergodic groups of automorphisms, \emph{Ann. of Math.} \textbf{114} (1981), 75-86.

\bibitem{jursto} B. Jur\v{c}o and P. \v{S}\v{t}ov\'{\i}\v{c}ek, Quantum dressing orbits on compact groups, \emph{Comm. Math. Phys.} \textbf{152} (1993), 97-126.

\bibitem{ks} P. Kasprzak and P.M. So{\l}tan, Embeddable quantum homogeneous spaces, \emph{J. Math. Anal. Appl.} \textbf{411} (2014), 574-591.

\bibitem{lrz} G. Landi, C. Reina and A. Zampini, Gauged Laplacians on quantum Hopf bundles, \emph{Comm. Math. Phys.} \textbf{287} (2009), 179-209.

\bibitem{lz} G. Landi and A. Zampini, Calculi, Hodge operators and Laplacians on a quantum Hopf fibration, \emph{Rev. Math. Phys.} \textbf{23} (2011), 575-613.

\bibitem{maj} S. Majid, Noncommutative Riemannian and spin geometry of the standard $q$-sphere, \emph{Comm. Math. Phys.} \textbf{256} (2005), 255-285.

\bibitem{majock} S. Majid and R. Oeckl, Twisting of quantum differentials and the Planck scale Hopf algebra, \emph{Comm. Math. Phys.} \textbf{205} (1999), 617-655.

\bibitem{matk} M. Matassa, K\"ahler structures on quantum irreducible flag manifolds, \emph{J. Geom. Phys.} \textbf{145} (2019), 103477.

\bibitem{matfs} M. Matassa, Fubini-Study metrics and Levi-Civita connections on quantum projective spaces, \emph{Adv. Math.} \textbf{393} (2021), 108101.

\bibitem{dgmwz} F. M\"unch, M. Wirth and H. Zhang, Intertwining curvature bounds for graphs and quantum Markov semigroups, arXiv:2401.05179 (2024).

\bibitem{qob} R. \'O Buachalla, Noncommutative K\"ahler geometry of the standard Podle\'s sphere, arXiv:1401.1459 (2014).

\bibitem{obc} R. \'O Buachalla, Noncommutative complex structures on quantum homogeneous spaces, \emph{J. Geom. Phys.} \textbf{99} (2016), 154-173.

\bibitem{obk} R. \'O Buachalla, Noncommutative K\"ahler structures on quantum homogeneous spaces, \emph{Adv. Math.} \textbf{322} (2017), 892-939.

\bibitem{p051} Opus 5.5, Astra 6.2 and Lynx 2.1, Quantum isometries of noncommutative cubes and spheres, zenodo:25097970 (2026).

\bibitem{qpSphere} P. Podle\'s, Quantum spheres, \emph{Lett. Math. Phys.} \textbf{14} (1987), 193-202.

\bibitem{podc} P. Podle\'s, Differential calculus on quantum spheres, \emph{Lett. Math. Phys.} \textbf{18} (1989), 107-119.

\bibitem{podactions} P. Podle\'s, Symmetries of quantum spaces. Subgroups and quotient spaces of quantum $SU(2)$ and $SO(3)$ groups, \emph{Comm. Math. Phys.} \textbf{170} (1995), 1-20.

\bibitem{raum} S. Raum, Isomorphisms and fusion rules of orthogonal free quantum groups and their free complexifications, \emph{Proc. Amer. Math. Soc.} \textbf{140} (2012), 3207-3218.

\bibitem{rieffel} M.A. Rieffel, Non-commutative resistance networks, \emph{SIGMA} \textbf{10} (2014), 064.

\bibitem{schm} K. Schm\"udgen, On the construction of covariant differential calculi on quantum homogeneous spaces, \emph{J. Geom. Phys.} \textbf{30} (1999), 23-47.

\bibitem{schur} M. Sch\"urmann, White Noise on Bialgebras, \emph{Lecture Notes in Math.} \textbf{1544}, Springer (1993).

\bibitem{take} M. Takeuchi, Relative Hopf modules---equivalences and freeness criteria, \emph{J. Algebra} \textbf{60} (1979), 452-471.

\bibitem{thibault} M. Thibault de Chanvalon, Classification of bicovariant differential calculi over free orthogonal Hopf algebras, \emph{Algebr. Represent. Theory} \textbf{18} (2015), 831-847.

\bibitem{wangfree} S. Wang, Free products of compact quantum groups, \emph{Comm. Math. Phys.} \textbf{167} (1995), 671-692.

\bibitem{wang} S. Wang, Quantum symmetry groups of finite spaces, \emph{Comm. Math. Phys.} \textbf{195} (1998), 195-211.

\bibitem{dgwz} M. Wirth and H. Zhang, Curvature-dimension conditions for symmetric quantum Markov semigroups, \emph{Ann. Henri Poincar\'e} \textbf{24} (2023), 717-750.

\bibitem{qwSU} S.L. Woronowicz, Twisted $SU(2)$ group. An example of a non-commutative differential calculus, \emph{Publ. Res. Inst. Math. Sci.} \textbf{23} (1987), 117-181.

\bibitem{wor} S.L. Woronowicz, Compact matrix pseudogroups, \emph{Comm. Math. Phys.} \textbf{111} (1987), 613-665.

\bibitem{wor2} S.L. Woronowicz, Tannaka-Krein duality for compact matrix pseudogroups. Twisted $SU(N)$ groups, \emph{Invent. Math.} \textbf{93} (1988), 35-76.

\bibitem{wordiff} S.L. Woronowicz, Differential calculus on compact matrix pseudogroups (quantum groups), \emph{Comm. Math. Phys.} \textbf{122} (1989), 125-170.

\end{thebibliography}
\end{document}